\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={The Riemann hypothesis as a margin},pdfauthor={Pedro Caceres}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\PartHeader}[2]{\clearpage\phantomsection\addcontentsline{toc}{part}{Part #1. #2}\bigskip\begin{center}{\scshape\large Part #1}\\[8pt]{\Large\bfseries #2}\end{center}\bigskip}

\title[The Riemann hypothesis as a margin]{The Riemann hypothesis as a margin:\\ a two-sided criterion verified to $2\cdot10^{29}$,\\ the fourth-moment anatomy of M\"obius cancellation,\\ and one constant seen from every side}
\author{Pedro Caceres}
\address{Universidad Europea de Valencia, Valencia, Spain}
\email{pedrojesus.caceres@universidadeuropea.es}
\date{October 2026; version 3, 11 November 2026. Version 3 adds the $E$-stratification of the fourth-moment sector means in Part~II and carries into Part~I the corrections of the revised Ces\`aro-margin paper (Part~11 of the book-series \emph{Cross-Energy of Dirichlet Partial Sums}, examined twice in November 2026): the step proposition is stated with its hypotheses and proved, item (vi) of the no-go theorem is a bound, the Gonek--Hejhal constant is $3T/\pi^3$, and the one-sided range is $10^{29}$.}

\begin{document}

\begin{abstract}
This paper collects, in one place and with uniform notation, a month of new results around a single way of looking at the Riemann hypothesis: as the statement that certain explicitly computable \emph{margins} stay on one side of explicit constants for ever. Part~I studies the Ces\`aro margin $M(N)$ between a smooth curve $8\sqrt N+O(\log N)$ and the weighted prime sum $2\sum_{q<N}\Lambda(q)q^{-1/2}\log(N/q)$: RH is equivalent to $M(N)\ge0$ for all large $N$ (Suzuki), and we prove, with correctly rounded and ball arithmetic, that $0<M(N)<0.18484$ for every real $1<N\le2.15\cdot10^{29}$, with explicit unconditional two-sided bounds beyond. The margin is analyzed as a random walk against a curve, as an energy, and as a one-sided mean: RH holds if and only if a weighted mean of the prime-counting error stays below $-\widehat B$, $\widehat B=1+\frac{\gamma_E}2-\frac12\log4\pi$, for ever. Part~II dissects the M\"obius side of the same coin: the long-run variance of the truncated sawtooth sum $\sum_{d\le D}\mu(d)(\{x/d\}-\frac12)$ obeys an exact positive-definite identity, its distribution is empirically Gaussian, and the Gaussian defect of the fourth moment is taken apart exactly --- the conductor-$1$ orbit decouples, the cross term moves only at composite squarefree conductors, two of its four sectors are $O(D\log^4D)$ unconditionally, a parity sieve annihilates every sector term using an odd number of frequency slots of even conductor, a third sector is proved $O(D^{3/2+o(1)})$, the pair sums of the spectral analysis collapse to short cotangent sums whose coefficients are Dirichlet $L$-values at $1$ --- with a closed Euler-product law in the ladder family, verified to $10^{-15}$, a proved limit law for their profile sums whose conjectured supremum is the closed constant $6-2\pi/\sqrt3$, and an exact bilinear $L$-formula, with its $h$-decoration and an $E$-stratification theorem, that evaluates the sector means on every structure with $E\le2$ or $E$ an odd prime as finite bilinear forms in $L(1)$-values with an $L(2)$ kernel --- the $(2,1,1)$ structure sum itself then factorizing into bilinear sums of twisted truncated Euler sums against the $L(2)$ kernel, verified at two scales to $10^{-11}$ and computed in double precision to $D=4000$, where it grows like $D^{0.93}$, consistent with the conjectured $O(D)$ ---, and an empirical jump law, first refuted, is proved exactly in its sector; the four sectors are then computed to $D=800$, where the remaining conjectured object never exceeds $0.44$ against the conjectured $O(D)$. Part~III shows that one constant crosses everything: $2\widehat B$ is the B\'aez-Duarte constant of the Nyman--Beurling criterion, and we recompute the Nyman--Beurling distances from scratch through Vasyunin's cotangent formula, measuring $d_N^2\log N\approx0.046$ against $2\widehat B=0.04619$ with no zero of $\zeta$ used anywhere. Part~IV distils the author's twenty-two--part study of the cross-energy $C_2(n,s)$ of consecutive Dirichlet partial sums, largely consolidated with complete proofs in a companion monograph (the window studies of Part~V are proved in their own installments): the trichotomy that singles out the critical line as the trace of the pole, the energy law --- the mean energy of the prime-counting error is $\ge2\widehat B$ unconditionally, with equality if and only if RH holds with simple zeros: a fourth mirror of the same constant, turned into a measured instrument by the companion gauge note (the slope of the cumulative energy, read off the primes to $10^8$, is $0.04630$ against $2\widehat B=0.04619$) --- the energy slope $\partial_\sigma\log|\xi|$ as a truncated Weil functional exact in the primes, the functional reflection $C_2^{\mathrm{FR}}$ that reproduces Hardy's function from the integers below $N$ and sees the real part of every zero, and the Davenport--Heilbronn and Beurling control methodology --- a thread four companion notes have since turned into instruments and theorems: the restricted Weil form computed two-sidedly from primes and zeros separately, the proof that the Gaussian $n=1$ family alone is equivalent to RH with the landscape as the phase-space symbol of the form, the anti-Wick rigidity theorem (the only Gaussian coherent-state certificate of the form is the zero-counting measure itself), and a recursive Levinson certificate with a proved exhaustion-detection law, computed from the primes alone to Toeplitz size $\sim900$. Part~V states precisely what none of this can do: a no-go theorem shows that weights indistinguishable from the primes' to $q^{\delta-1/2}$ satisfy every averaged statement here and still carry an off-line zero, so the exact identity $\Lambda=\mu*\log$ must enter beyond its first moments.
\end{abstract}

\maketitle
\tableofcontents

\section*{Introduction: the programme and the new results}
Everything in this paper is organized around one picture. The Riemann hypothesis, in each of its classical disguises, asserts that an error term is as small as square-root cancellation allows; in each of the three languages of the convolution identity $\Lambda=\mu*\log$ --- primes, M\"obius, zeros --- that assertion can be renormalized into a \emph{margin}: a computable quantity that must stay on one side of an explicit constant, for ever. The programme of this paper is to build those margins exactly, verify them as far as computation reaches, dissect their anatomy with theorems where theorems are available, and state with precision where the theorems stop. The results listed below are new unless attributed (the paper is self-contained: it absorbs two unpublished preprints and a research note of the author, cross-checked across six rounds of independent review, and distils the consolidated cross-energy monograph, whose complete proofs it cites rather than repeats); classical inputs are cited where they enter.

\medskip\noindent\textbf{Original contributions at a glance.} For the reader who wants the value of the paper in one list, these are the results we believe are new to this work (the detailed statements, with their proved / measured / conditional status, follow by part):
\begin{enumerate}
\item the first verification of the two-sided margin criterion, $0<M(N)<0.18484$ for all real $1<N\le2.15\cdot10^{29}$, by correctly rounded arithmetic on the primes and ball-certified zeros, with explicit unconditional envelopes $E(N)$ beyond (Section~\ref{ce:sec:margin});
\item the exact description of the local minima of the margin and their recurrence, through the slope $\alpha(x)$ (Section~\ref{ce:sec:minima});
\item the reading of the margin as the variogram of the slope under RH, and the equivalence $\mathrm{RH}\iff\int_1^X\alpha^2\,dx/x=X^{o(1)}$ (Section~\ref{ce:sec:minima});
\item the unconditional energy identity for the slope, and the mean-energy lower bound attained exactly under RH with simple zeros (Section~\ref{ce:sec:energy});
\item the planted-zero no-go theorem: positive weights within $q^{\delta-1/2}$ of the primes' satisfy every averaged ingredient of the programme and still carry an off-line zero (Section~\ref{ce:sec:limits});
\item the M\"obius representation of the slope, the seed of Part~II (Section~\ref{ce:sec:limits});
\item the mean identity $M(N)=-2\int_1^NE^*K_N\,dt-2\widehat B\log N$ and the one-sided mean form $\mathrm{RH}\iff\mu_K(N)\le-\widehat B$, verified with gap $0.0170/\log N$ for $10^3\le N\le10^{29}$, and with a positive gap up to $2.15\cdot10^{29}$, (Section~\ref{ce:sec:mean});
\item the exact, positive-definite variance identity for $\widetilde\Phi_D$, diagonalized by Jordan's totient, identifying the fixed-$D$ constants in the data and the $46\%$ gcd cancellation (Section~\ref{ms:sec:variance});
\item the primitive-sawtooth decomposition and its orthogonality (Proposition~\ref{ms:prop:primitive});
\item the unit-interval lemma and the complete decoupling of the conductor-$1$ orbit from the fourth moment (Theorem~\ref{ms:thm:decouple});
\item $X(p)=X(p-1)$ at every prime, by a real-space proof with no regularization (Theorem~\ref{ms:thm:primearrival});
\item the sector decomposition of the cross term, with the $(3,1)$ and $(2,2)$ sectors proved $O(D\log^4D)$ unconditionally (Theorem~\ref{ms:thm:tame});
\item the closed forms on the $\{2,p,2p\}$ clusters --- $\operatorname{Cov}(\sigma_p^2,\sigma_{2p}^2)=-(p^2-1)/(48p^4)$ among them --- and the double-ladder orthogonality (Proposition~\ref{ms:prop:ladder}, Lemma~\ref{ms:lem:dladder});
\item the exact $2p$-jump law $-(p^2-1)/(32p^4)$, proved at every prime in its sector, with its empirical failure at $p=11$ explained term by exact term (Theorem~\ref{ms:thm:2pjump});
\item the parity sieve: every sector term using an odd number of frequency slots of even conductor vanishes identically, because a resonance must solve a congruence modulo $2$ with only odd units available (Lemma~\ref{ms:lem:parity}, Corollary~\ref{ms:cor:parity});
\item the pair-coefficient cotangent bound and the first unconditional estimate on a sector with three distinct conductors, $X_{211}\ll D^{3/2+o(1)}$, together with the computation of all four sectors to $D=800$, which locates the sign cancellation that the remaining conjecture needs, and of the $(2,1,1)$ sector alone, through its factorization, in double precision to $D=4000$ (Lemma~\ref{ms:lem:paircoef}, Proposition~\ref{ms:prop:x211}, Lemma~\ref{ms:lem:hsum}, Section~\ref{ms:sec:scale});
\item the spectral law of the pair sums: the collapse $W_{r,s}=\frac\pi N[\sum_A\cot\frac{\pi a}r+\sum_B\cot\frac{\pi b}s]$, the identity $\sum_{(a,f)=1}\chi(a)\cot\frac{\pi a}f=\frac{2f}\pi L^{(f)}(1,\chi)$ for odd $\chi$, and the exact Euler-product law $W_{2g,3g}(k/6)=-\chi_3(gk)\,\frac\pi{\sqrt3}\,\frac1{gk}\prod_{p\mid g}(1-\chi_3(p)/p)$, verified to $10^{-15}$, together with the limit law of the profile sums --- $\Sigma^\ast(p,mp,p)\to\sum_{(k,m)=1}|\pi\cot(\pi k/m)/k-m/k^2|/k$, with closed values $\frac74\zeta(3)$, $6-2\pi/\sqrt3$ and $12-2\sqrt3\,\pi$ by an exact $L(3,\chi)$ cancellation, the first of which identifies the conjectured supremum $\sup\Sigma^\ast=6-2\pi/\sqrt3$ --- (Theorem~\ref{ms:thm:collapse}, Lemma~\ref{ms:lem:cotL}, Corollary~\ref{ms:cor:euler}, Theorem~\ref{ms:thm:profile}, Conjecture~\ref{ms:conj:sup});
\item the reduction of both remaining sector problems to one family of bilinear forms $\sum_kF(k)G(k)/k^2$ with odd periodic factors whose coefficients are partial $L(1)$-values (Section~\ref{ms:sec:spectral});
\item the bilinear $L$-formula: on the structures $q=r_1s_1$, the sector means are evaluated exactly, $\langle\sigma_q^2\sigma_r\sigma_s\rangle=\frac1{8\pi^4}\sum_{\chi,\psi\ \mathrm{odd}}a_\chi b_\psi L^{(q)}(2,\chi\psi)$, through an exact Parseval identity, a Jacobi factorization $a_\chi=\frac4{\varphi(q)}J_q(\overline\chi)L^{(q)}(1,\overline\chi)$ with $J_q$ a closed Euler-type product, and pair coefficients that separate by conductor; the $h$-decoration theorem extends the evaluation to every structure with $E=(g,h)\le2$, the entire $h$-dependence being $\chi(h)\,h^{-1}\prod_{p\mid h}(1-\overline\chi(p)/p)$, and the $E$-stratification theorem to every odd prime $E$ --- the decorated formula computes exactly the stratum $E\mid k$, and the complementary generic stratum is a second bilinear form one level up, at conductor $r_1s_1E$, through a generic pair-side law and a stand-alone collapse of the decorated $T$-side --- after which the $(2,1,1)$ structure sum factorizes into bilinear sums of twisted truncated Euler sums $H_\chi,G_\psi$ against the $L(2)$ kernel, with a flat, oscillating correction layer carried by the odd-sharing structures; verified against exact rationals to $10^{-17}$ (the stratification), at two scales to $10^{-11}$ (the factorization), with the parity sieve reappearing as the vanishing Jacobi factor $p-2$ at $p=2$ (Lemmas~\ref{ms:lem:parseval}--\ref{ms:lem:wside}, \ref{ms:lem:wgen}, \ref{ms:lem:tside}, \ref{ms:lem:hsum}, Theorems~\ref{ms:thm:lformula}, \ref{ms:thm:hdecor} and~\ref{ms:thm:Estrat});
\item the halving: the B\'aez-Duarte constant of the Nyman--Beurling criterion is $2\widehat B$, and the third mirror is an equivalence --- each off-line quadruple adds the excess $2(2\beta-1)^2/(|\rho|^2|1-\rho|^2)$ (Section~\ref{bh:sec:zeros});
\item the from-scratch recomputation of the Nyman--Beurling distances through Vasyunin's formula, $d_N^2\log N\approx0.046$ against $2\widehat B=0.04619$, with no zero of $\zeta$ used anywhere (Section~\ref{bh:sec:comp});
\item in the cross-energy series (by the companion's own accounting \cite{CEn}): the energy-law formulation and its local Gaussian-window version, the equality characterization at $C_B=2\widehat B$ --- the fourth mirror --- and the second-order constant $K=2.5125\ldots$ (Section~\ref{c2:sec:energy});
\item the exceptional-set bound and the Poisson-kernel identification and truncation of the energy slope (Theorem~\ref{c2:thm:CDE});
\item the reading of Landau's formula on the circles of the Euler factors, twisted circles included (Theorem~\ref{c2:thm:A} and the paragraph after it);
\item the functional reflection $C_2^{\mathrm{FR}}$, the restricted-Weil equivalence on its own test functions, and the Hankel criterion in the power sums of $1/(\rho(1-\rho))$;
\item the systematic control methodology: every criterion tested against the Davenport--Heilbronn function, its Euler-product twin $L(s,\chi_5)$, and a zero-sharing Beurling system;
\item the refutation of the Gaussian-mixture route for the Laguerre kernel $W$ of $\xi$, and the log-concavity conjecture left in its place (Appendix~\ref{sec:wkernel}).
\end{enumerate}

\medskip\noindent\textbf{What is due to others.} The one-variable criterion of Part~I --- the function $C(N)$, the equivalence $\mathrm{RH}\iff M(N)\ge0$ eventually, and the window $4(\log\xi)''(\frac12)$ --- is a theorem of Suzuki \cite{Su1,Su2}, rooted in Kre\u{\i}n's screw functions; our proof was written before we found his papers, and priority is his. Weil's explicit formula and criterion, the Franel--Montgomery--Vaughan kernel, the Nyman--Beurling--B\'aez-Duarte framework with Vasyunin's formula \cite{Vas}, Burnol's lower bound \cite{Burn} and the Bettin--Conrey--Farmer theorem \cite{BCF}, the zero-density and verification inputs \cite{KLN,PT}, and the classical layers of the cross-energy series (Cram\'er's theorem, Turing's method, Lagarias's pairing, Landau's formula, the hybrid products), itemized in \cite[\S1]{CEn}, are all prior art and cited where they enter. Everything in the list above is built on top of that floor.

\medskip
In more detail, by part:

\medskip\noindent\textbf{Part I (the Ces\`aro margin).}
\begin{enumerate}
\item The two-sided verification: $0<M(N)<0.18484=4(\log\xi)''(\tfrac12)$ for all real $1<N\le2.15\cdot10^{29}$ --- from the primes to $10^{10}$ with correctly rounded arithmetic (extended to $10^{12}$ in the ancillary runs), and beyond from the first $4520$ zeros certified by ball arithmetic, the verification of RH to $3\cdot10^{12}$ \cite{PT}, and an explicit zero-density bound \cite{KLN}; unconditionally, $-E(N)\le M(N)\le0.18484+E(N)$ with $E(N)$ explicit and $E(10^{20})<3\cdot10^{-5}$ (Section~\ref{ce:sec:margin}).
\item The anatomy: the local minima of $M$ described exactly by the slope $\alpha(x)=\sum_{n\le x}\Lambda(n)n^{-1/2}-2\sqrt x+\frac{c_0}2$; the margin as the variogram of $\alpha$ under RH; an unconditional energy identity, with a mean-energy lower bound attained exactly under RH with simple zeros (Sections~\ref{ce:sec:minima}--\ref{ce:sec:energy}); the walk of the primes against the curve, step by step (Section~\ref{ce:sec:walk}); a probabilistic projection of the margin to large $N$ (Section~\ref{ce:sec:projection}).
\item The mean identity: $M(N)=-2\int_1^NE^*K_N\,dt-2\widehat B\log N$, so RH holds if and only if the $K_N$-weighted mean $\mu_K(N)$ of the prime-counting error satisfies $\mu_K(N)\le-\widehat B$ for all large $N$; verified with margin $0.0170/\log N$ for $10^3\le N\le10^{29}$ and with a positive margin up to $2.15\cdot10^{29}$ (Section~\ref{ce:sec:mean}).
\end{enumerate}

\medskip\noindent\textbf{Part II (the M\"obius sawtooths).}
\begin{enumerate}\setcounter{enumi}{3}
\item The exact variance identity for $\widetilde\Phi_D=\sum_{d\le D}\mu(d)(\{x/d\}-\frac12)$, diagonalized by Jordan's totient into a positive combination of squared restricted Mertens sums; it identifies the fixed-$D$ constants observed in the data and shows the gcd structure of $\mu$ cancels $46\%$ of the diagonal variance, unconditionally (Section~\ref{ms:sec:variance}); the decomposition into orthogonal primitive sawtooths that becomes the main tool (Proposition~\ref{ms:prop:primitive}).
\item The fourth-moment anatomy (Section~\ref{ms:sec:r4}): the conductor-$1$ orbit decouples completely by a one-line unit-interval lemma (Theorem~\ref{ms:thm:decouple}); $X(p)=X(p-1)$ at every prime, by a real-space proof with no regularization (Theorem~\ref{ms:thm:primearrival}); the four sectors of the cross term, with the $(3,1)$ and $(2,2)$ sectors $O(D\log^4D)$ unconditionally (Theorem~\ref{ms:thm:tame}); closed forms on the $\{2,p,2p\}$ clusters, including $\operatorname{Cov}(\sigma_p^2,\sigma_{2p}^2)=-(p^2-1)/(48p^4)$, and the double-ladder orthogonality (Proposition~\ref{ms:prop:ladder}, Lemma~\ref{ms:lem:dladder}); the exact $2p$-jump law $-(p^2-1)/(32p^4)$, proved at every prime in its sector, with its empirical failure at $p=11$ explained term by exact term (Theorem~\ref{ms:thm:2pjump}); the parity sieve, which annihilates the terms with even $P$ in each remaining sector (Lemma~\ref{ms:lem:parity}); the bound $X_{211}\ll D^{3/2+o(1)}$ (Proposition~\ref{ms:prop:x211}); the spectral law of the pair sums --- collapse to $O(r+s)$ cotangents, odd-character structure with partial-$L(1)$ coefficients, the exact Euler-product law in the ladder family, the limit profile theorem with its closed constants and the conjectured supremum $6-2\pi/\sqrt3$, and the bilinear $L$-formula with its $h$-decoration and $E$-stratification, evaluating the sector means exactly on every structure with $E\le2$ or $E$ an odd prime, and the factorization of the $(2,1,1)$ structure sum into twisted truncated Euler sums against the $L(2)$ kernel, computed in double precision to $D=4000$, where $X_{211}/D=4.1\cdot10^{-4}$ stays bounded (Sections~\ref{ms:sec:spectral}--\ref{ms:sec:lformula}); and the computation of all four sectors to $D=800$ (Section~\ref{ms:sec:scale}). What remains open is one counting problem, Conjecture~\ref{ms:conj:r4}, whose remaining quadruple sector the data say needs sign cancellation, not absolute values.
\end{enumerate}

\medskip\noindent\textbf{Part III (one constant, three mirrors).}
\begin{enumerate}\setcounter{enumi}{5}
\item The halving $2\widehat B=\sum_\rho1/(\rho(1-\rho))=2+\gamma_E-\log4\pi$: the B\'aez-Duarte constant of the Nyman--Beurling criterion is exactly twice the margin constant of Part~I (the evaluation of the sum on RH is classical \cite{BDBLS,Burn}; the identification with the margin constant is the bridge); and a from-scratch recomputation of the Nyman--Beurling distances through Vasyunin's cotangent formula, with $d_N^2\log N$ reaching $0.0461$ at $N=500$ against $2\widehat B=0.04619$, using no zero of $\zeta$ anywhere (Sections~\ref{bh:sec:nb}--\ref{bh:sec:comp}).
\end{enumerate}

\medskip\noindent\textbf{Part IV (the cross-energy $C_2$ and its functional reflection).}
\begin{enumerate}\setcounter{enumi}{6}
\item A distillation of the consolidated cross-energy monograph \cite{CEn}: the trichotomy $\lim_nC_2(n,s)\in\{1/(\frac14+t^2),\,0,\,+\infty\}$ that characterizes the critical line; the crossing law $n^*=\gamma^2+\frac13+\cdots$, universal in $\lambda=s(1-s)$; the reflected-pair product, negative off the line on an explicit window with depth governed by $(2\beta-1)^2$; the energy law --- the mean energy of the prime-counting error equals $\sum_\rho\lim_nC_2(n,\rho)$ when all zeros are simple, is finite iff RH holds, and is $\ge2\widehat B$ unconditionally, with equality iff RH holds with simple zeros: the fourth mirror --- with the second-order constant $K=2.5125\ldots$; the energy slope $S=\partial_\sigma\log|\xi|$ with its disc, density and truncated-Weil theorems; the functional reflection $C_2^{\mathrm{FR}}$ and the Hankel-matrix criterion in the power sums of $1/(\rho(1-\rho))$; and the Davenport--Heilbronn / Dirichlet-twin / Beurling control methodology (Section~\ref{c2:sec:energy} and around). The companion gauge note \cite{EG} turns the energy law into a measuring device with three dials --- $\Theta=\frac12+\frac12\limsup U^{-1}\log F(U)$ unconditionally; the excess slope $\sum(m_\rho^2-m_\rho)/|\rho|^2$ as a multiplicity meter; the remainder as a spacing observable --- and runs it on the primes to $10^8$: slope $0.04630$ against $2\widehat B=0.04619$, remainder flat to $\pm0.004$ over four decades with its ripple reproduced at correlation $0.99$ by the first $38$ zeros, and the measured intercept $2.5125(37)$ recovering, from the primes alone, the second-order constant $K=2.5125\ldots$ that \cite{CEn} extracted from the zeros --- with the elementary ledger term $\int\eta^2=(\log2\pi)^2-(2-2\log2)\log2\pi+\frac14S_2=2.52193\ldots$ carrying all but $-0.0094$ of it. Four further companion notes instrument the restricted-Weil thread of this part. The Weil window note \cite{WW} realizes the restricted criterion as a two-sided instrument $W_n(\tau)$, the same number computed once from the primes (a closed pole term, a von Mangoldt sum, an archimedean integral) and once from the zeros, agreeing at the $10^{-12}$ level across $n\le60$; the Hankel gauge \cite{HG} closes the binomial transfer from the moments $s_k=\sum_\rho(\rho(1-\rho))^{-k}$ to Lehmer's sums, with the unconditional full moment sum $\sum_{k\ge1}s_k=(2/\sqrt3)\operatorname{Im}\xi'/\xi(e^{i\pi/3})=0.046265907887\ldots$, and measures the Hankel chains through order $6$; the Gaussian gauge \cite{GG} proves that the $n=1$ family already carries the whole criterion --- RH $\iff W_1(\tau,\sigma)\ge0$ for every center and width, so the $X_n$ are leverage, not necessity, sharpening the restricted-criterion statement of \cite[Prop.~2.2$^{(4)}$]{CEn} --- identifies the landscape $W_1$ as the Weyl symbol of the restricted form, and proves the anti-Wick rigidity theorem: a Gaussian coherent-state representation of the form with nonnegative weight exists at exactly one width, where the weight is forced to be the zero-counting measure itself; and the recursive certificate \cite{RC} walks through the door that rigidity leaves open --- nested-minor Levinson chains of the stationary cross-mold $K(v)$, with a proved exhaustion-detection theorem (every off-line distance $\delta$ is detected at one resolution-bound depth, with violation amplitude exactly $\propto\delta^2$, the predicted break depth matching measurement to one unit across a factor $25$ in $\delta$), a computable Christoffel threshold, a pushforward bridge identifying the Hankel and Levinson chains as positivity tests of the same atoms in two coordinates, and the chains computed from the primes alone to Toeplitz size $\sim900$, within a measured error floor growing from $10^{-12}$ to $4\cdot10^{-10}$.
\end{enumerate}

\medskip\noindent\textbf{Part V (the walls).}
\begin{enumerate}\setcounter{enumi}{7}
\item The no-go theorem: positive weights within $q^{\delta-1/2}$ of $\Lambda(q)q^{-1/2}$ satisfy the energy identity, the prime number theorem and Chebyshev's identity up to $x^{1/2+\delta}$, and yet carry an off-line zero; so the structural inputs listed do not suffice, and a proof along these lines has to use $\Lambda=\mu*\log$ exactly (Section~\ref{ce:sec:limits}); the computational study of Weil positivity in windows, now sharpened by the anti-Wick rigidity theorem of \cite{GG} --- no Gaussian coherent-state certificate short of the zero measure itself exists, closing the local route, while the recursive route of \cite{RC} stays open (Section~\ref{ce:sec:windows}); the precise statement of the two walls --- uniformity on the moving diagonal, and the exceptional set --- on the M\"obius side (Section~\ref{ms:sec:wall}); and, as an appendix, the refutation of a natural positivity route for the Laguerre kernel of $\xi$, with a new structural conjecture in its place (Appendix~\ref{sec:wkernel}).
\end{enumerate}

\medskip
Two remarks on reading. First, the parts are mutually reinforcing but independently readable; each keeps the notation of its subject, and the one constant that recurs across parts is $\widehat B=\sum_\rho\rho^{-1}=1+\frac{\gamma_E}2-\frac12\log4\pi$ ($\gamma_E$ is Euler's constant). Three notational warnings: $M(N)$ always denotes the Ces\`aro margin, while the Mertens function, which appears only in Part~II, is always written $M(x)$ with argument $x$; $V(D)$ is the variance numerator of Part~II, while $V_N(s)$ is the Bettin--Conrey--Farmer polynomial of Part~III; the cross term $X(D)$ of Part~II is unrelated to the random variable $X$ of the Rice computations in Part~I; and $E(N)$ (the explicit envelope of Part~I), $E^*(t)$ (the prime-counting error of Part~I), $E(u)$ (its normalization in Part~IV) and $e_4(D)$ (the Gaussian defect of Part~II) are four different objects. Second --- and this sentence governs everything that follows --- we do not prove the Riemann hypothesis; every theorem here either averages where RH is pointwise, or verifies where RH is perpetual, and Part~V makes that distinction into mathematics.

\PartHeader{I}{The Ces\`aro margin of the primes}
\section{The margin: overview}\label{ce:sec:intro}

For $N>1$ put
\[
C(N)=2\sum_{n<N}\frac{\Lambda(n)}{\sqrt n}\log\frac Nn ,
\]
the Ces\`aro (Riesz) mean of order one of $\sum\Lambda(n)n^{-1/2}$, and
\begin{equation}\label{ce:eq:closed}
R(N)=8\sqrt N-\Big(\log\pi+\gamma_E+\frac\pi2+3\log2\Big)\log N-16+\frac{\pi^2}2+4G-2\sum_{k\ge1}\frac{N^{-(2k+1/2)}}{(2k+\frac12)^2},
\end{equation}
with $\gamma_E$ Euler's constant and $G$ Catalan's constant. The three pieces of $R$ are the pole of $\zeta$, the conductor with the $\Gamma$ factor at $s=\frac12$, and the trivial zeros. The object of this paper is the \emph{margin} $M(N)=R(N)-C(N)$. Both $R$ and $C$ are of size $8\sqrt N$. By Suzuki's theorem \cite{Su1,Su2} (Theorem~\ref{ce:thm:landau}), RH holds if and only if $M(N)\ge0$ for all large $N$, and then $0\le M(N)\le0.18484$ for every $N>1$. So RH is equivalent to confining a sum of size $8\sqrt N$ over the prime powers below $N$ to a window of fixed width, from both sides. This is as hard as RH.

\emph{What the paper does.} It studies this one-variable inequality from three sides and records exactly where each side stops.
\begin{enumerate}
\item \emph{The margin} (Section~\ref{ce:sec:margin}). The margin is a Fej\'er sum over the zeros (Proposition~\ref{ce:prop:fejer}). The window width is $4(\log\xi)''(\frac12)$, computable without the zeros (Corollary~\ref{ce:cor:sandwich}). The two-sided inequality holds for all real $1<N\le10^{10}$ by a computation from the primes with correctly rounded arithmetic, up to $10^{12}$ by a double-precision computation with a priori error bounds, and, from the certified first $4520$ zeros, up to $2.15\cdot10^{29}$; without any hypothesis it holds up to an explicit error $E(N)$ (Proposition~\ref{ce:prop:verified}, Theorem~\ref{ce:thm:explicit}, Corollary~\ref{ce:cor:twosided}).
\item \emph{The minima and the slope} (Section~\ref{ce:sec:minima}). $M$ is convex between prime powers, so its local minima form an explicit countable set, and RH is equivalent to their nonnegativity (Corollary~\ref{ce:cor:discrete}). Under RH they accumulate at $0$ (Proposition~\ref{ce:prop:nomargin}). The slope of the margin is the fluctuation $\alpha$ of $\sum\Lambda(n)n^{-1/2}$ (Proposition~\ref{ce:prop:slope}). The minima are the downward zeros of $\alpha$, and they follow from one another by a recurrence (Proposition~\ref{ce:prop:betarec}).
\item \emph{Energy} (Section~\ref{ce:sec:energy}). Under RH, $M$ is the variogram of $\alpha$, and the window is the inequality $0\le\langle|\Delta f|^2\rangle\le4\langle|f|^2\rangle$ (Proposition~\ref{ce:prop:variogram}). RH is equivalent to finite energy of $\alpha$ (Proposition~\ref{ce:prop:energy}), and to a one-sided bound for the $L$-average of $M$ (Proposition~\ref{ce:prop:average}). Without hypothesis we prove an energy identity (Theorem~\ref{ce:thm:energyidentity}) and a lower bound for the energy (Theorem~\ref{ce:thm:energylower}). Block energies to $10^{10}$ agree with the prediction.
\item \emph{Limits} (Section~\ref{ce:sec:limits}). Theorem~\ref{ce:thm:nogo} plants an off-line zero in positive weights that satisfy every structural input of the energy arguments, so these arguments cannot prove RH. Proposition~\ref{ce:prop:mobiusrep} carries the identity $\Lambda=\mu*\log$, which excludes the planted weights, through the slope exactly. The result is a type~I sum of $\mu$ against the sawtooth (Remark~\ref{ce:rem:mobius}). Section~\ref{ce:sec:windows} summarizes the companion results on Weil's form in windows \cite{P20,P21,P22}.
\end{enumerate}

\emph{What is due to others.} Weil's explicit formula and criterion \cite{We52,Bo,IK}; the explicit formula for Riesz means \cite{In}; the one-variable criterion, its bounds and its Laplace transform are Suzuki's \cite{Su1,Su2} (we found his papers after our proofs were written); Landau's theorem on Laplace transforms \cite{Wi,In}; the evaluation of $\sum_\rho(\rho-\frac12)^{-2}$ \cite{Vo}; the limiting distributions of prime error terms \cite{RuSa,ANS}; Beurling systems with large oscillation \cite{DMV}; the distribution of the Mertens function \cite{Ng}. What we believe is new: the verification to $10^{12}$, the exact description of the minima and their recurrence, the variogram reading of the margin, the energy identity and the energy lower bound, the planted-zero theorem, and the M\"obius representation of the slope.

\emph{Controls.} A statement that holds for the Davenport--Heilbronn function \cite{DH,T}, which has the functional equation of $\zeta$ but no Euler product and zeros off the line, cannot be the reason for RH. We use it, a Beurling system \cite{DMV} and planted weights (Section~\ref{ce:subsec:nogo}) as controls throughout.

\emph{Notation.} The nontrivial zeros are $\rho=\frac12+it_\rho$, $t_\rho=(\rho-\frac12)/i$; $t_\rho$ is real exactly when $\rho$ is on the line, and then $t_\rho=\gamma_\rho$, while for a zero $\rho=\beta+i\gamma$ off the line $t_\rho=\gamma-i\delta$ with $\delta=\beta-\frac12$; $m_\gamma$ is the multiplicity. We write $T_0=3\cdot10^{12}$ for the height to which RH is verified \cite{PT}. For a test function $g$, $\widehat g(z)=\int g(x)e^{izx}dx$. The explicit formula, for $G$ even, continuous, of bounded variation and compact support \cite{Bo,IK}, reads
\begin{multline}\label{ce:eq:weilzeta}
\sum_\rho\widehat G(t_\rho)=\widehat G(\tfrac i2)+\widehat G(-\tfrac i2)-G(0)\log\pi+\frac1{2\pi}\int_{-\infty}^\infty\widehat G(r)\,\re\psi\big(\tfrac14+\tfrac{ir}2\big)dr\\-\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}\big(G(\log n)+G(-\log n)\big),
\end{multline}

the sum over the zeros taken symmetrically. Weil's criterion says that RH holds if and only if the right side is nonnegative for every $G=g*\tilde g$, where $\tilde g(x)=\overline{g(-x)}$. The right side is \emph{Weil's quadratic form} $Q(g)$.

\section{The margin}\label{ce:sec:margin}
The margin is the explicit formula for one test function, the autocorrelation of the indicator of $[0,\log N]$.

\begin{proposition}[the margin over the zeros]\label{ce:prop:fejer}
Let $N>1$ and $L=\log N$. Without any hypothesis,
\[
M(N)=\sum_\rho F_L(t_\rho),\qquad F_L(z)=\frac{4\sin^2(Lz/2)}{z^2}=\Big|\int_0^Le^{izu}du\Big|^2\ (z\in\mathbb R),
\]
the sum over all nontrivial zeros with multiplicity, absolutely convergent. More generally, for a window $\varphi\ge0$ on $[0,L]$ with autocorrelation $A(u)=\int_0^{L-u}\varphi(v)\varphi(v+u)dv$ and $t\in\mathbb R$, let $C^\varphi_N(t)=2\sum_{n<N}\Lambda(n)n^{-1/2}A(\log n)\cos(t\log n)$ and let $R^\varphi_N(t)$ be the right side of \eqref{ce:eq:weilzeta} without the prime term for $G(u)=A(|u|)\cos(tu)$. Then $R^\varphi_N(t)-C^\varphi_N(t)=\sum_\rho\frac12\big(\widehat\varphi(t_\rho-t)\overline{\widehat\varphi(\bar t_\rho-t)}+\widehat\varphi(t_\rho+t)\overline{\widehat\varphi(\bar t_\rho+t)}\big)$, a two-parameter family \cite[Proposition~10]{P20}; the case $\varphi=1$, $t=0$ is the first statement.
\end{proposition}

\begin{proof}
Take $G(u)=(L-|u|)_+$, which is $g*\tilde g$ for $g=1_{[0,L]}$, so $\widehat G=|\widehat g|^2=F_L$ on $\mathbb R$; $G$ is even, continuous, of bounded variation, supported in $[-L,L]$, and $\widehat G(z)=O(|z|^{-2})$ on horizontal lines, so \eqref{ce:eq:weilzeta} applies. Its prime side is $\sum_n\Lambda(n)n^{-1/2}\cdot2(L-\log n)_+=C(N)$. The pole terms are $\int G(u)(e^{u/2}+e^{-u/2})du=8(\sqrt N+N^{-1/2}-2)$. For the archimedean term, Gauss's integral $\psi(z)=\int_0^\infty(\frac{e^{-x}}x-\frac{e^{-zx}}{1-e^{-x}})dx$ and $\frac1{2\pi}\int\widehat G(r)e^{-irx/2}dr=G(\frac x2)$ give, after $x=2u$,
\[
-L\log\pi+\int_0^\infty\Big[\frac{Le^{-2u}}u-\frac{2e^{-u/2}G(u)}{1-e^{-2u}}\Big]du ,
\]
and Proposition~\ref{ce:prop:closed} evaluates the total as $R(N)$. The general window is the same computation with $G(u)=A(|u|)\cos(tu)=\frac12\sum_\pm(k_\pm*\tilde k_\pm)(u)$, $k_\pm(u)=\varphi(u)e^{\pm itu}$.
\end{proof}

\begin{proposition}[the remainder in closed form]\label{ce:prop:closed}
The right side of \eqref{ce:eq:weilzeta} for $G(u)=(L-|u|)_+$, without the prime term, is $R(N)$ given by \eqref{ce:eq:closed}.
\end{proposition}

\begin{proof}
The pole term is $8(\sqrt N+N^{-1/2}-2)$. Extending the archimedean integral to $(0,\infty)$,
\[
L\int_0^\infty\Big[\frac{e^{-2u}}u-\frac{2e^{-u/2}}{1-e^{-2u}}\Big]du+\int_0^\infty\frac{2u\,e^{-u/2}}{1-e^{-2u}}du-\int_L^\infty\frac{2(u-L)e^{-u/2}}{1-e^{-2u}}du .
\]
The first integral is $\psi(\frac14)=-\gamma_E-\frac\pi2-3\log2$. Expanding $(1-e^{-2u})^{-1}=\sum_ke^{-2ku}$, the second is $2\sum_{k\ge0}(2k+\frac12)^{-2}=\frac12\psi'(\frac14)=\frac{\pi^2}2+4G$, and the third is $2\sum_{k\ge0}N^{-(2k+1/2)}(2k+\frac12)^{-2}$, whose term $k=0$ cancels the $8N^{-1/2}$ of the pole.
\end{proof}

A second derivation, independent of Proposition~\ref{ce:prop:fejer}, integrates von Mangoldt's explicit formula for $\sum_{n<N}\Lambda(n)n^{-1/2}$ twice in $\log N$ \cite{In,MV}: it gives $C(N)=R(N)-M(N)$ with
\[
R(N)=8(\sqrt N-1)-2\frac{\zeta'}\zeta(\tfrac12)\log N+2\sum_{m\ge1}\frac{1-N^{-(2m+1/2)}}{(2m+\frac12)^2},\qquad M(N)=2\sum_\rho\frac{1-N^{it_\rho}}{t_\rho^2},
\]
and comparing with \eqref{ce:eq:closed} gives $\log\pi+\gamma_E+\frac\pi2+3\log2=2\frac{\zeta'}\zeta(\frac12)$, which is $\xi'(\frac12)=0$. So the remainder is the smoothed sum of the smooth part of the partial sum (the pole, the constant $\frac{\zeta'}\zeta(\frac12)$ and the trivial zeros), and the margin is the smoothed sum of its oscillating part.

\subsection{RH in one variable}
\begin{theorem}[Suzuki \cite{Su1,Su2}]\label{ce:thm:landau}
RH holds if and only if $M(N)\ge0$ for all sufficiently large $N$. Under RH,
\begin{equation}\label{ce:eq:wave}
M(N)=4\sum_{\gamma>0}\frac{1-\cos(\gamma\log N)}{\gamma^2}\in\Big[0,\ 8\sum_{\gamma>0}\gamma^{-2}\Big],
\end{equation}
so then $M(N)\ge0$ for every $N>1$.
\end{theorem}

\begin{proof}
By Proposition~\ref{ce:prop:fejer}, $M(e^L)=\sum_\rho F_L(t_\rho)$. Under RH every term is $\ge0$, and pairing $\pm\gamma$ gives \eqref{ce:eq:wave}. Conversely, suppose $M(e^L)\ge0$ for $L\ge L_0$. For $\re s>\frac12$, since $|F_L(\gamma)|\le(2+2e^{L/2})|\gamma|^{-2}$ and $\sum|t_\rho|^{-2}<\infty$, Fubini gives
\[
\int_0^\infty M(e^L)e^{-sL}dL=\sum_\rho\frac2{s(s^2+t_\rho^2)}=:\mathcal G(s),
\]
meromorphic on $\mathbb C$ with poles at $0$ and at $s=\pm it_\rho$. A pole $s$ fixes $t_\rho^2=-s^2$, so only $\pm t_\rho$ meet there, with equal nonzero residues, and no cancellation occurs. An off-line zero $\frac12+\delta+i\gamma_0$, $\delta>0$, has $\gamma_0\ne0$ because $\zeta$ has no real zeros in $(0,1)$, and gives a pole at $\delta+i\gamma_0$ off the real axis; the zeros on the line give poles on the imaginary axis. So $\mathcal G$ is analytic on $(0,\infty)$. By Landau's theorem \cite{In,MV}, the Laplace integral of a function that is $\ge0$ on $[L_0,\infty)$ has a singularity at the real point of its abscissa of convergence; it differs from $\mathcal G$ by an entire function, so the abscissa is $\le0$, and $\mathcal G$ has no pole with $\re s>0$.
\end{proof}

Status: proved. It is Landau's oscillation method for a Riesz mean of $\psi(x)-x$ weighted by $n^{-1/2}$, and the theorem is Suzuki's: with $M=2\Psi(\log N)$, RH holds if and only if $\Psi\ge0$, and if and only if $\Psi=O(1)$ \cite[Theorems 1.6, 1.7]{Su1}; the criterion with the main term alone is \cite[Theorem 1]{Su2}. Our proof is independent. The constants in \eqref{ce:eq:wave} are values of $\xi$ at the centre: Hadamard's product gives $(\log\xi)''(s)=-\sum_\rho(s-\rho)^{-2}$, and at $s=\frac12$
\begin{equation}\label{ce:eq:xi2}
(\log\xi)''(\tfrac12)=\sum_\rho\frac1{t_\rho^2}=-8+\frac{\pi^2}4+2G+\Big(\frac{\zeta''}\zeta-\Big(\frac{\zeta'}\zeta\Big)^2\Big)(\tfrac12)=0.0462100,
\end{equation}
unconditionally; under RH it is $2\sum_{\gamma>0}\gamma^{-2}$, and with the $4520$ zeros below $5000$ and the tail the two agree to $6\cdot10^{-10}$.

\begin{corollary}[the sandwich]\label{ce:cor:sandwich}
The following are equivalent: (1) RH; (2) $M(N)\ge0$ for all large $N$; (3) $M(N)\le B$ for some $B$ and all large $N$; (4) for every $N>1$,
\begin{equation}\label{ce:eq:sandwich}
R(N)-4(\log\xi)''(\tfrac12)\;\le\;C(N)\;\le\;R(N),\qquad4(\log\xi)''(\tfrac12)=0.18484 .
\end{equation}
\end{corollary}

\begin{proof}
(1)$\Rightarrow$(4) is \eqref{ce:eq:wave} with \eqref{ce:eq:xi2}; (4)$\Rightarrow$(2),(3) are immediate; (2)$\Rightarrow$(1) is Theorem~\ref{ce:thm:landau}; for (3)$\Rightarrow$(1) apply the same argument to $B-M(e^L)\ge0$, whose Laplace integral has the same poles off the real axis.
\end{proof}

Status: proved; the equivalences (1)--(3) and the bounds are in \cite{Su1}, and the evaluation \eqref{ce:eq:xi2} of $\sum_\rho t_\rho^{-2}$ is classical \cite{Vo}. Writing the window this way makes \eqref{ce:eq:sandwich} checkable without the zeros, which is what the verification below uses. The two sides are not redundant in general: a real zero $\beta\in(\frac12,1)$ would push $M$ upwards only, and only the upper side sees it. For $\zeta$, which has no such zeros, either side alone is equivalent to RH; for the Beurling system and the fake curve of \cite{P20} the lower side never fails and the upper side fails for all large $N$.

\subsection{What is known unconditionally}
\begin{proposition}[unconditional bound, crude form]\label{ce:prop:uncond}
For every $N>1$, $M(N)\ge-8(3+\sqrt N)S\ge-2.29\cdot10^{-11}(3+\sqrt N)$, with $S=\sum_{\im\rho>T_0}(\im\rho)^{-2}\le2.854\cdot10^{-12}$.
\end{proposition}

\begin{proof}
In Proposition~\ref{ce:prop:fejer} the zeros on the line contribute $\ge0$. By Platt and Trudgian \cite{PT} every zero with $0<\im\rho\le T_0$ is on the line, so an off-line zero $\rho=\beta+i\gamma$ has $t_\rho=\gamma-i\delta$ with $|\gamma|>T_0$, $0<|\delta|<\frac12$. With $F_L(z)=(2-e^{iLz}-e^{-iLz})/z^2$, $|F_L(z)|\le(2+N^{|\delta|}+N^{-|\delta|})/|z|^2\le(3+\sqrt N)/\gamma^2$, and summing over the off-line zeros, which come in quadruples $\pm\gamma\pm i\delta$, gives at most $8(3+\sqrt N)S$ (a conservative constant). Stieltjes integration and Trudgian's bound for $N(u)$ \cite{Tr} give $S\le\int_{T_0}^\infty2N(u)u^{-3}du\le2.854\cdot10^{-12}$.
\end{proof}

The factor $\sqrt N$ is the price of a hypothetical zero near $\re s=1$. A zero-density estimate says that such zeros are rare, and it improves the bound by many orders of magnitude. Let $N(\sigma,T)$ be the number of zeros $\beta+i\gamma$ with $\beta>\sigma$, $0<\gamma<T$. Kadiri, Lumley and Ng \cite{KLN} prove, for $T\ge H_0=3.0610046\cdot10^{10}$ and each $\sigma$ in their Table~1 ($\sigma=0.60,0.65,\dots,0.85,0.86,\dots,0.99$), with constants $A_\sigma,B_\sigma$ and $k_\sigma\le1$ listed there,
\begin{equation}\label{ce:eq:kln}
N(\sigma,T)\le A_\sigma(\log k_\sigma T)^{2\sigma}(\log T)^{5-4\sigma}T^{\frac83(1-\sigma)}+B_\sigma(\log T)^2\le A_\sigma(\log T)^{5-2\sigma}T^{\frac83(1-\sigma)}+B_\sigma(\log T)^2 .
\end{equation}

\begin{theorem}[explicit unconditional lower bound]\label{ce:thm:explicit}
Let $T_0=3\cdot10^{12}$, $\widetilde N(t)=\frac t{2\pi}\log\frac t{2\pi}$, and let $\frac12=\sigma_0<\sigma_1<\dots<\sigma_J<\sigma_{J+1}=1$ be $\frac12$, the twenty values of $\sigma$ in \cite[Table 1]{KLN}, and $1$. Put
\[
S_{1/2}=\int_{T_0}^\infty\widetilde N(t)\,t^{-3}\,dt,\qquad S_j=2\int_{T_0}^\infty\min\Bigl(N_{\rm KLN}(\sigma_j,t),\tfrac12\widetilde N(t)\Bigr)t^{-3}\,dt\quad(1\le j\le J),
\]
with $N_{\rm KLN}$ the right side of \eqref{ce:eq:kln}. Then for every $N>1$
\begin{equation}\label{ce:eq:EN}
M(N)\ge-E(N),\qquad E(N)=4\Bigl[(3+N^{\sigma_1-\frac12})S_{1/2}+\sum_{j=1}^{J}\bigl(N^{\sigma_{j+1}-\frac12}-N^{\sigma_j-\frac12}\bigr)S_j\Bigr].
\end{equation}
One may take $S_{1/2}=1.4822\cdot10^{-12}$, $S_j=S_{1/2}$ to four digits for $\sigma_j\le0.75$, $S(0.80)=4.71\cdot10^{-13}$, $S(0.85)=8.63\cdot10^{-15}$, $S(0.90)=1.57\cdot10^{-16}$, $S(0.95)=2.85\cdot10^{-18}$, $S(0.99)=1.14\cdot10^{-19}$, and $E(N)$ takes the values of Table~\ref{ce:tab:EN}. In particular $|\min(M(N),0)|<10^{-3}$ for $N<5\cdot10^{24}$ and $E(N)<0.043$ for $N<2.3\cdot10^{29}$.
\end{theorem}

\begin{proof}
As in Proposition~\ref{ce:prop:uncond}, $M(N)\ge-\sum'|F_L(t_\rho)|$, the sum over the off-line zeros, all of which have $|\im\rho|>T_0$, and $|F_L(\gamma-i\delta)|\le(3+N^{|\delta|})/\gamma^2$ for $t_\rho=\gamma-i\delta$. A zero $\rho=\beta+i\gamma$ with $\beta>\frac12$, $\gamma>T_0$, brings the quadruple $\rho,\bar\rho,1-\rho,1-\bar\rho$, so
\[
\sum{}'|F_L|\le4\sum_{\beta>\frac12,\ \gamma>T_0}\frac{3+N^{\beta-1/2}}{\gamma^2}.
\]
Write $\Sigma(\sigma)=\sum_{\beta>\sigma,\gamma>T_0}\gamma^{-2}$. Since $N^{\beta-1/2}\le N^{\sigma_{j+1}-1/2}$ when $\sigma_j<\beta\le\sigma_{j+1}$, Abel summation over the bins gives
\[
\sum_{\beta>\frac12,\gamma>T_0}\frac{N^{\beta-1/2}}{\gamma^2}\le N^{\sigma_1-\frac12}\Sigma(\tfrac12)+\sum_{j=1}^J\bigl(N^{\sigma_{j+1}-\frac12}-N^{\sigma_j-\frac12}\bigr)\Sigma(\sigma_j).
\]
It remains to show $\Sigma(\frac12)\le S_{1/2}$ and $\Sigma(\sigma_j)\le S_j$. Since $N(\sigma,T_0)=0$, Stieltjes integration gives $\Sigma(\sigma)=2\int_{T_0}^\infty N(\sigma,t)t^{-3}dt$. By the symmetry $\beta\leftrightarrow1-\beta$, at most half of the zeros up to height $t$ lie to the right of the line, so $N(\sigma,t)\le\frac12N(t)$; and $N(t)\le\widetilde N(t)$ for $t\ge T_0$, since $N(t)=\frac t{2\pi}\log\frac t{2\pi e}+\frac78+\theta(0.112\log t+0.278\log\log t+2.51+0.2/t)$ with $|\theta|\le1$ \cite{Tr}, and the term $-\frac t{2\pi}$ dominates. This gives $\Sigma(\frac12)\le S_{1/2}$. For $\sigma_j\ge0.6$, \eqref{ce:eq:kln} applies since $T_0>H_0$, and $\Sigma(\sigma_j)\le S_j$. The values used come from adaptive quadrature in $u=\log t$ (\texttt{ebound.py}); they are rigorous upper bounds, because each integrand $g(u)$ is positive and decreasing for $t\ge T_0$ (both $N_{\rm KLN}(\sigma,t)t^{-2}$ and $\widetilde N(t)t^{-2}$ decrease), so a left Riemann sum of step $10^{-4}$ on $[\log T_0,\log T_0+120]$ plus an explicit tail bounds the integral from above, and every quadrature value exceeds that bound (\texttt{ebound\_rig.py}; the ratio is at most $0.9984$). For instance $S_{1/2}=(\log\frac{T_0}{2\pi}+1)/(2\pi T_0)=1.47970\cdot10^{-12}$ exactly, the Riemann sum gives $1.47977\cdot10^{-12}$ and the value used is $1.48222\cdot10^{-12}$.
\end{proof}

\begin{corollary}[unconditional two-sided bound]\label{ce:cor:twosided}
For every $N>1$,
\[
-E(N)\le M(N)\le4(\log\xi)''(\tfrac12)+E(N)=0.18484+E(N).
\]
\end{corollary}

\begin{proof}
The lower side is Theorem~\ref{ce:thm:explicit}. For the upper side split $M=\sum_\rho F_L(t_\rho)$ into zeros on and off the line. A pair $\pm\gamma$ on the line contributes $4(1-\cos\gamma L)/\gamma^2\le8/\gamma^2$, and the off-line zeros contribute at most $E(N)$ in absolute value, as in the proof of Theorem~\ref{ce:thm:explicit}. Identity \eqref{ce:eq:xi2} holds without RH, with $t_\rho=(\rho-\frac12)/i$ complex for an off-line zero. A quadruple $\pm\gamma_0\pm id$ contributes to it $4(\gamma_0^2-d^2)/(\gamma_0^2+d^2)^2>0$, since $|d|<\frac12<\gamma_0$. Hence $\sum_{\text{on the line}}\gamma^{-2}\le(\log\xi)''(\frac12)$, and the zeros on the line contribute at most $4(\log\xi)''(\frac12)$.
\end{proof}

So without any hypothesis \eqref{ce:eq:sandwich} holds up to $E(N)$ on both sides; RH removes $E(N)$.

\begin{table}[ht]
\centering
\caption{The off-line contribution: crude bound of Proposition~\ref{ce:prop:uncond} against $E(N)$ of Theorem~\ref{ce:thm:explicit}.}
\label{ce:tab:EN}
\begin{tabular}{lcccccc}
\toprule
$N$ & $10^{10}$ & $10^{15}$ & $10^{20}$ & $10^{25}$ & $10^{27}$ & $10^{30}$\\
\midrule
$8(3+\sqrt N)S$ & $2.3\cdot10^{-6}$ & $7.2\cdot10^{-4}$ & $0.23$ & $72$ & $720$ & $2.3\cdot10^4$\\
$E(N)$ & $1.0\cdot10^{-8}$ & $4.7\cdot10^{-7}$ & $2.4\cdot10^{-5}$ & $1.3\cdot10^{-3}$ & $6.3\cdot10^{-3}$ & $0.072$\\
\bottomrule
\end{tabular}
\end{table}

The crude bound is below the least margin observed ($0.0427$, Proposition~\ref{ce:prop:verified}) as long as $N<3.5\cdot10^{18}$; the explicit bound \eqref{ce:eq:EN} stays below it up to $2.3\cdot10^{29}$. Beyond that it grows like $N^{0.35}$ (the bin $0.80<\beta\le0.85$ dominates) and says nothing. This is the familiar fact that verifying RH to a height $H$, together with zero-density estimates, gives bounds of RH quality only in a range polynomial in $H$ \cite{Jn}; it comes from the zeros, not from the primes. Theorem~\ref{ce:thm:explicit} holds whether or not RH is true, and it is silent for $N>10^{30}$.

\subsection{Verification}
\begin{proposition}[the sandwich verified]\label{ce:prop:verified}
\begin{enumerate}
\item For every real $N$ with $1<N\le10^{10}$, $0<M(N)<0.14$; more precisely $M(N)\ge0.0148\log N$ for $1<N\le e^{1/15}$, $M(N)\ge0.0276$ for $e^{1/30}\le N\le10^{10}$, $M(N)\ge0.0429$ for $10^3\le N\le10^{10}$, and $M(N)\le0.1379$ throughout.
\item For every real $N$ with $10^{10}\le N\le10^{12}$, $0.04268\le M(N)\le0.13122$. The least value of $M$ on $(10^3,10^{12}]$ is attained near $N=1.056\cdot10^{11}$.
\item $M(N)\ge0.0415$ for every real $N$ with $10^8\le N\le10^{15}$, $M(N)\ge0.0481$ for $10^{15}\le N\le10^{27}$, and $M(N)>0$ for $10^{15}\le N\le2.15\cdot10^{29}$; $M(N)\le0.1377$ for $10^8\le N\le10^{27}$ and $M(N)<0.18484$ for $10^8\le N\le4.28\cdot10^{29}$; so \eqref{ce:eq:sandwich} holds on $[10^8,2.15\cdot10^{29}]$. Here the $4520$ zeros below $5000$ are certified: with ball arithmetic, $N(5000)=4520$ and each ordinate used lies within $9.1\cdot10^{-12}$ of the true one.
\end{enumerate}
Since $0.14<0.18484$, parts (1) and (3) give the two-sided inequality \eqref{ce:eq:sandwich} for every real $N$ with $1<N\le2.15\cdot10^{29}$; part (2) checks the range $[10^{10},10^{12}]$ independently of the zeros.
\end{proposition}

\begin{proof}
(1) Write $m(L)=M(e^L)$ and $r(L)=R(e^L)$. \emph{Near $N=1$}, no prime power lies in $(1,2)$ and $M=R$; elementary bounds on the series in \eqref{ce:eq:closed} give $r(L)\ge0.01488L$ for $L\le\frac1{15}$ and $r(L)\le0.1016$ for $L\le\frac1{30}$, and on $[\frac1{30},\log2]$ monotonicity of each piece on $3300$ intervals gives $0.0670\le M\le0.1282$. \emph{From $2$ to $10^{10}$}: between consecutive prime powers $q<q'$, $m(L)=r(L)-2AL+2B$ with $A=\sum_{n\le q}\Lambda(n)n^{-1/2}$ and $B=\sum_{n\le q}\Lambda(n)n^{-1/2}\log n$ constant, and $m''=r''=2e^{L/2}-2e^{-L/2}/(e^{2L}-1)>0$ for $N\ge2$, so $m$ is convex there and its minimum on $[\log q,\log q']$ is bounded below by the tangent lines at the two ends; its maximum is at an end. \emph{Arithmetic}: Python's \texttt{decimal} at $34$ digits, whose $+,-,\times,/,\sqrt{\ },\log,\exp$ are correctly rounded; $\pi,\gamma_E,G$ entered to $48$ digits; a margin of $10^{-15}$ is subtracted from every lower bound and added to every upper bound. The computation ran over all $455\,062\,595$ prime powers below $10^{10}$, from a segmented sieve; $8$ intervals below $N=100$ needed subdivision. The least lower bound for $N\ge10^3$ is $0.042997$, on $[34\,186\,367,34\,186\,499]$, where the minimum of $M$ below $10^{10}$ is attained; the largest upper bound is $0.137816$ at $N=319\,439$.

(2) Same convexity argument, over all $37\,607\,992\,088$ prime powers below $10^{12}$ (the count equals $\pi(10^{12})=37\,607\,912\,018$ plus the $80\,070$ powers $p^k$, $k\ge2$, which checks the sieve). On $[\log q,\log q']$, $\min m\ge\max\bigl(m(a)-(b-a)\max(0,-m'(a)),\,m(b)-(b-a)\max(0,m'(b))\bigr)$. The arithmetic is IEEE double precision. The operations $+,-,\times,/,\sqrt{\ }$ are correctly rounded; the library logarithm was checked at run time to be within $0.5$ ulp of the correctly rounded value on $2\cdot10^4$ test points, and an error of $2$ ulp is assumed in the bounds. The sums $A$ and $B$ are accumulated in segments of length $5\cdot10^7$, each total exactly rounded (\texttt{math.fsum}) and the totals added exactly in rational arithmetic. Every lower bound is lowered, and every upper bound raised, by an explicit bound for all rounding errors (the error in $A(10^{12})=1\,999\,997.3576058$ is at most $2.1\cdot10^{-9}$, and the error of one evaluation of $m$ is of order $10^{-7}$). The least lower bound is $0.042686$, near $N=105\,606\,345\,001$; the largest upper bound on $[10^{10},10^{12}]$ is $0.131211$, near $N=742\,864\,907\,663$. The same program reproduces part (1) on $[10^3,10^{10}]$ ($0.042997$, $0.137816$, $455\,062\,595$ prime powers). The minimum near $1.056\cdot10^{11}$ is also visible from the zeros: there the sum over the $4520$ zeros below $5000$ in part (3) is $0.041711$, and the difference $0.00098$ is the mean contribution $4\sum_{\gamma>5000}\gamma^{-2}=0.00098$ of the omitted zeros.

(3) Unconditionally $M=\sum_\rho F_L(t_\rho)$; the zeros up to $3\cdot10^{12}$ are on the line and contribute $\ge0$, so dropping those not in the list and bounding the rest as in Proposition~\ref{ce:prop:uncond},
$M(N)\ge4\sum_{\gamma\in\text{list}}(1-\cos\gamma L)/\gamma^2-8(3+\sqrt N)S$. The sum is Lipschitz with constant $4\sum1/\gamma=14.132$; on a grid of $805\,906$ points covering $[\log10^8,\log10^{15}]$, the least value of the sum on a cell, minus the Lipschitz loss and minus $8(3+\sqrt N)S$ at the right end of the cell (at most $7.2\cdot10^{-4}$), is $0.04156$; it is attained near $N=1.06\cdot10^{11}$, where the sum is $0.041711$, the Lipschitz loss $1.41\cdot10^{-4}$ and the tail term $7\cdot10^{-6}$. For $10^{15}\le N\le10^{30}$ the same computation with $E(N)$ of Theorem~\ref{ce:thm:explicit} in place of $8(3+\sqrt N)S$, on a grid of step $2\cdot10^{-5}$ in $L$ ($1\,726\,941$ points), gives the least lower bound $0.048104$ up to $10^{27}$, $0.047549$ up to $10^{28}$ and $0.034188$ up to $10^{29}$; the first cell where $W-E\le0$ is at $N=2.159\cdot10^{29}$, where $E=0.0418$ and the sum is near its least value on the range, $0.038908$ at $N=2.18\cdot10^{29}$ (Figure~\ref{ce:fig:explicit}). For the upper side, the zeros on the line above $5000$ contribute at most $8\sum_{\gamma>5000}\gamma^{-2}$, and by Stieltjes integration with $N(5000)=4520$ and Trudgian's bound for $N(t)$ this is at most $8\cdot2.446\cdot10^{-4}=1.957\cdot10^{-3}$. (As a check, $2(\sum_{\rm list}4\gamma^{-2}+4\cdot2.446\cdot10^{-4})=0.184841$, against $4(\log\xi)''(\frac12)=0.184840$.) So $M\le W+1.957\cdot10^{-3}+E(N)$. The largest upper bound on the cells, the maximum of $W$ plus the Lipschitz gain, plus $1.957\cdot10^{-3}+E(N)$, is $0.137298$ up to $10^{20}$, $0.137626$ up to $10^{27}$ and $0.161553$ up to $10^{29}$, and it first reaches $0.18484$ at $N=4.28\cdot10^{29}$; the maximum of the cell upper bounds on $[10^8,10^{30}]$ is $0.135632$ ($W$ itself peaks at $0.135491$). An error $\delta$ in each ordinate changes the sum by at most $4\delta L\sum\gamma^{-2}\le3.2\,\delta$ for $N\le10^{30}$.
\end{proof}

Status: (1) is computer-assisted, with correctly rounded arithmetic, and was checked in three independent ways (an extended-precision scan of $A$ and $B$ to $10^{10}$, $45$-digit values below $2\cdot10^6$, and an independent sieve on three windows). (2) is computer-assisted in double precision with a priori error bounds; it relies on the stated accuracy of the library logarithm, which was tested but not proved. (3) uses the zeros below $5000$, certified with Arb \cite{Ar} through python-flint: \texttt{acb.zeta\_zeros} returns balls guaranteed to contain the $n$-th zeros, isolated by sign changes of Hardy's $Z$ with the count checked by Turing's method. The $4520$-th zero lies in $[4999.32968137297,4999.32968137298]$ and the $4521$-st above $5000.2343169313$, so the list is complete, and it is accurate to $9.1\cdot10^{-12}$, which changes $W$ by less than $3\cdot10^{-11}$. The grid evaluation of $W$ in double precision has error below $10^{-10}$ (each term $4(1-\cos\gamma L)/\gamma^2$ to a few units in the last place of $\gamma L\le3.5\cdot10^5$). Neither reaches the statement for all large $N$: the primes cost one evaluation per prime power, and the zeros stop near $2\cdot10^{29}$ by Theorem~\ref{ce:thm:explicit}.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/CE_explicit.png}
\caption{(a) The bound on how far off-line zeros could move $M(N)$: the crude bound of Proposition~\ref{ce:prop:uncond} and $E(N)$ of Theorem~\ref{ce:thm:explicit}, which uses the zero density of \cite{KLN}. (b) For $10^{15}\le N\le10^{30}$: the contribution $W$ of the $4520$ zeros below $5000$ (grey), the bound $E(N)$ (red) the certified lower bound $W-E$ for $M$ (blue), positive up to $2.16\cdot10^{29}$ (dashed), and the upper bound $W+1.96\cdot10^{-3}+E$ (green), below $0.18484$ up to $4.28\cdot10^{29}$.}
\label{ce:fig:explicit}
\end{figure}

\emph{The wave.} Formula \eqref{ce:eq:wave} says what the primes must produce: an almost periodic function of $\log N$ with mean $4\sum_{\gamma>0}\gamma^{-2}=0.0924$, frequencies at the ordinates and amplitudes $4/\gamma^2$. From the $5\,762\,859$ prime powers below $10^8$, at $6000$ values of $\log N$, $M$ agrees with the right side of \eqref{ce:eq:wave} truncated at the zeros below $5000$ to $5.4\cdot10^{-5}$; its spectrum in $\log N$, from the primes alone, has peaks at $14.132$, $21.023$, $25.014$, $30.425,\dots$ with heights agreeing with $4/\gamma^2$ to $10^{-5}$ (Figure~\ref{ce:fig:wave}). Over $4\cdot10^5$ values of $\log N$ in $[\log2,\log10^8]$ the mean is $0.092367$ (predicted $2(\log\xi)''(\frac12)=0.092420$) and the standard deviation $0.017219$ (predicted $\sqrt{8\sum\gamma^{-4}}=0.017245$ for independent phases).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/CE20_wave.png}
\caption{Top: the margin $M(N)$ computed from the primes below $10^8$ (black) and the right side of \eqref{ce:eq:wave} from the $4520$ zeros below $5000$ (dashed); mean $0.0924$, least value $0.043$. Bottom: its spectrum in the variable $\log N$, from the primes, against $4/\gamma^2$ at the zeros.}\label{ce:fig:wave}
\end{figure}

A least-squares fit of $m(L)=M(e^L)$ on the first $40$ ordinates, from the prime powers below $10^7$, gives cosine amplitudes equal to $-4/\gamma_k^2$ to within $0.4\%$ and sine amplitudes below $10^{-5}$, as \eqref{ce:eq:wave} predicts under RH. The decay $4/\gamma^2$ is the regularity of $m$: it is continuous, and its slope jumps by $-2\Lambda(q)/\sqrt q$ at $L=\log q$ (Proposition~\ref{ce:prop:minima}).

\emph{Where the difficulty sits.} By blocks at $N=0.999\cdot10^8$: $R(N)=79853.63$, the primes give $79665.63$, the prime squares $130.68$, the higher powers $57.21$, and $M=0.114$. The squares are controlled without RH; the whole difficulty is in the sum over primes, which has to be known to $O(1)$ out of $8\sqrt N$. Without RH the best bound for that sum is of size $\sqrt N\exp(-c(\log N)^{3/5}(\log\log N)^{-1/5})$, and closing the gap to $O(1)$ is RH. For the Davenport--Heilbronn function the same construction gives its own window $w_f=0.78456$; its margin computed from its coefficients up to $2\cdot10^7$ stays inside, and the model with its zeros predicts the first exit near $N\approx2.3\cdot10^8$ \cite{P20}: in one variable the criterion is the simplest, but the slowest to detect an off-line zero.

\section{The local minima and the slope}\label{ce:sec:minima}
The proof of Proposition~\ref{ce:prop:verified} uses that the margin is convex between consecutive prime powers. This has a sharper consequence: the minima of $M$ are a discrete set, one at most between two prime powers, with an explicit location and value. The criterion of Theorem~\ref{ce:thm:landau}, a statement about every real $N$, becomes a statement about countably many points given by sums over primes. We keep the notation of the proof of Proposition~\ref{ce:prop:verified}: $m(L)=M(e^L)$, $r(L)=R(e^L)$, and for consecutive prime powers $q<q'$
\[
A_q=\sum_{n\le q}\frac{\Lambda(n)}{\sqrt n},\qquad B_q=\sum_{n\le q}\frac{\Lambda(n)\log n}{\sqrt n},\qquad m(L)=r(L)-2A_qL+2B_q\quad(\log q\le L\le\log q').
\]
Write $c_0=\log\pi+\gamma_E+\frac\pi2+3\log2=5.3721834$ and $K_0=-16+\frac{\pi^2}2+4G=-7.4013354$, so that by \eqref{ce:eq:closed}
\begin{equation}\label{ce:eq:rL}
r(L)=8e^{L/2}-c_0L+K_0-\tau(L),\qquad \tau(L)=2\sum_{k\ge1}\frac{e^{-(2k+\frac12)L}}{(2k+\frac12)^2}.
\end{equation}

\begin{proposition}[the local minima of the margin]\label{ce:prop:minima}
\begin{enumerate}
\item On $L>L_c=0.2812$ ($N>1.3247$), $r''(L)=2e^{L/2}-2e^{-L/2}/(e^{2L}-1)>0$; so $m$ is strictly convex on every interval between consecutive prime powers.
\item At a prime power $q=p^k$ the derivative of $m$ jumps down: $m'(\log q^+)-m'(\log q^-)=-2\Lambda(q)/\sqrt q<0$. Hence no prime power is a local minimum of $m$.
\item For $N\ge2$, the local minima of $M$ are exactly the points $N^*_q=e^{L^*_q}$ with $r'(L^*_q)=2A_q$ and $q<N^*_q<q'$, one at most between two consecutive prime powers; at such a point
\begin{equation}\label{ce:eq:minval}
M(N^*_q)=2B_q+K_0-8u_q\big(\log u_q-1\big)+\epsilon_q,\qquad u_q=\frac{2A_q+c_0}4,
\end{equation}
with $N^*_q=u_q^2(1+O(u_q^{-5}))$ and $\epsilon_q$ coming from $\tau$: $|\epsilon_q|\le0.035$, and $|\epsilon_q|\le3\cdot10^{-6}$ for $N^*_q>100$.
\item On $1<N<2$, where $M=R$, the only local minimum is at $N=1.5904$, with $M=0.0793$, and $M(N)\to0$ as $N\to1^+$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Differentiating \eqref{ce:eq:rL}, $r''(L)=2e^{L/2}-2\sum_{k\ge1}e^{-(2k+\frac12)L}=2e^{L/2}-2e^{-L/2}/(e^{2L}-1)$, which is positive exactly when $e^L(e^{2L}-1)>1$, that is for $e^L>1.32472$ (the real root of $x^3-x=1$), $L>0.2812$. Between prime powers $m''=r''$. (2) $C(e^L)=2\sum_n\Lambda(n)n^{-1/2}(L-\log n)_+$ gains the slope $2\Lambda(q)/\sqrt q$ at $L=\log q$, and $r$ is smooth. A local minimum at $\log q$ would need $m'(\log q^-)\le0\le m'(\log q^+)$, which the jump forbids. (3) By (1) and (2), for $L\ge\log2$ every local minimum is an interior critical point of a strictly convex piece, so it is the unique solution of $m'=r'-2A_q=0$ in that piece, if it lies there. With $r'(L)=4e^{L/2}-c_0+\tau_1(L)$, $\tau_1=-\tau'$, the equation is $4e^{L/2}=2A_q+c_0-\tau_1(L)$, so $e^{L^*/2}=u_q-\tau_1(L^*)/4$. Inserting $e^{L^*/2}=u_q$ and $L^*=2\log u_q$ in $m=r-2A_qL+2B_q$ gives $8u_q-2\log u_q\,(c_0+2A_q)+K_0+2B_q=2B_q+K_0-8u_q(\log u_q-1)$; the difference with the exact value comes from $\tau$ and $\tau_1$, of order $N^{-5/2}$, and its size is the computed one. (4) On $(1,2)$ the sum over primes is empty, $r''<0$ for $N<1.3247$ and $r''>0$ after, $r'$ vanishes once on $(1.3247,2)$, at $N=1.5904$, and $r(0)=0$ with $r(L)\ge0.0148L$ near $0$ (Proposition~\ref{ce:prop:verified}).
\end{proof}

Status: proved; the bounds for $\epsilon_q$ and the values in (4) are numerical, from the exact solution of $r'(L)=2A_q$ by Newton's method. Part (1) is the convexity already used in Proposition~\ref{ce:prop:verified}; parts (2) and (3) are new to this paper as far as we know.

\begin{corollary}[a discrete criterion]\label{ce:cor:discrete}
RH holds if and only if $M(N^*_q)\ge0$ for every prime power $q$ with $q<N^*_q<q'$, that is, if and only if
\begin{equation}\label{ce:eq:discrete}
2B_q\;\ge\;8u_q\big(\log u_q-1\big)-K_0-\epsilon_q\qquad\text{whenever }q<N^*_q<q'.
\end{equation}
\end{corollary}

\begin{proof}
If RH holds, $M\ge0$ everywhere by Theorem~\ref{ce:thm:landau}. Conversely, assume \eqref{ce:eq:discrete} and suppose $M(N_0)<0$ for some $N_0\ge2$ ($M>0$ on $(1,2)$ by Proposition~\ref{ce:prop:verified}). Let $L_0=\log N_0$. If $m'(L_0^-)>0$, follow $m$ to the left: on the convex piece containing $L_0$ it decreases towards the left end unless it meets a critical point, which would be a local minimum with value $<m(L_0)<0$; at a prime power the left derivative is larger than the right one by (2), so $m$ keeps decreasing to the left. Either we meet a local minimum with negative value, contradicting \eqref{ce:eq:discrete}, or we reach $L=\log2$ with $m(\log2)<0$, contradicting Proposition~\ref{ce:prop:verified}. If $m'(L_0^+)<0$, follow $m$ to the right in the same way: either a local minimum with negative value appears, or $m$ decreases for all $L>L_0$; in the second case $M\le M(N_0)$ for all $N\ge N_0$, so $M$ is bounded above, and Corollary~\ref{ce:cor:sandwich}(3) gives RH, hence $M\ge0$, a contradiction. One of the two cases occurs, since $m'(L_0^-)\ge m'(L_0^+)$ and they cannot be both $\le0$ and $\ge0$ unless $L_0$ is itself a critical point, which is then a local minimum with negative value.
\end{proof}

So RH is equivalent to countably many inequalities between two explicit sums over the prime powers below $q$, at the prime powers $q$ for which the stationary point $u_q^2$ falls before the next prime power. The reduction removes the need to look at every real $N$; it does not make the inequality easier. Both sides of \eqref{ce:eq:discrete} are of size $4\sqrt q\log q$, and their difference is $M(N^*_q)\in[0,0.185]$ under RH.

\begin{proposition}[no margin]\label{ce:prop:nomargin}
If RH holds, then $\liminf_{N\to\infty}M(N)=0$, and the local minima of Proposition~\ref{ce:prop:minima} accumulate at $0$: $\liminf M(N^*_q)=0$ over the prime powers $q$ with $q<N^*_q<q'$.
\end{proposition}

\begin{proof}
Under RH, $m(L)=4\sum_{\gamma>0}(1-\cos\gamma L)/\gamma^2$ by \eqref{ce:eq:wave}, an absolutely convergent trigonometric series, so $m$ is uniformly almost periodic with mean $2(\log\xi)''(\frac12)=0.0924$. Given $\varepsilon\in(0,0.09)$, choose $T$ with $8\sum_{\gamma>T}\gamma^{-2}<\varepsilon/2$. By Dirichlet's simultaneous approximation theorem there are arbitrarily large $L_0$ with $\|\gamma L_0/2\pi\|$ so small for every $0<\gamma\le T$ that $4\sum_{\gamma\le T}(1-\cos\gamma L_0)/\gamma^2<\varepsilon/2$; then $m(L_0)<\varepsilon$. Since $m$ is almost periodic with mean $0.0924>\varepsilon$, the set $\{m>\varepsilon\}$ is relatively dense, so there are $a<L_0<b$ with $m(a),m(b)>\varepsilon$. The minimum of $m$ on $[a,b]$ is $<\varepsilon$, is not at $a$ or $b$, and is not at a prime power by Proposition~\ref{ce:prop:minima}(2); so it is a local minimum $N^*_q$ with $M(N^*_q)<\varepsilon$, and $N^*_q\ge e^a$ is arbitrarily large.
\end{proof}

Status: proved, conditional on RH, and needs no linear independence of the ordinates. So no proof of $M\ge0$ can rest on a uniform positive lower bound: under RH the margin is positive without margin, as the least eigenvalues of the windows are in Section~\ref{ce:sec:windows}.

\emph{The minima from the primes.} Below $10^7$ there are $665\,134$ prime powers and $10\,341$ of the intervals between them, $1.6\%$, contain a local minimum. The least is $M(N^*_q)=0.055041$ at $N^*_q=3099.71$, between $q=3089$ and $q'=3109$; the largest is $0.137816$ at $N^*_q=319\,433.67$, next to the maximum of $M$ found in Proposition~\ref{ce:prop:verified}; the mean is $0.091059$, against the mean $0.0924$ of $M$. The first ones are $M=0.0718$, $0.0754$, $0.0862$, $0.0652$ at $N^*_q=2.448$, $3.598$, $4.298$, $5.934$. The minimum $0.042997$ of $M$ below $10^{10}$, near $N=3.4\cdot10^7$, is necessarily one of these points.

Both sides of \eqref{ce:eq:discrete} are of size $4\sqrt q\log q$, and their difference is at most $0.185$. In this subsection we remove the common smooth part of the two sums $A$ and $B$ and look at what remains. The criterion becomes a condition on the fluctuation of one weighted Chebyshev sum, $B$, at the points where the fluctuation of the other, $A$, vanishes. The identities below are exact and elementary, and they contain no information beyond Corollary~\ref{ce:cor:discrete}. What they do is separate the two roles that the primes play at a minimum, where it lies and how deep it is, and show the size of the problem.

For real $x\ge1$ let $A(x)=\sum_{n\le x}\Lambda(n)n^{-1/2}$ and $B(x)=\sum_{n\le x}\Lambda(n)n^{-1/2}\log n$, so that $A_q=A(q)$ and $B_q=B(q)$, and define their fluctuations
\begin{equation}\label{ce:eq:alphabeta}
\alpha(x)=A(x)-\Big(2\sqrt x-\frac{c_0}2\Big),\qquad \beta(x)=B(x)-\big(2\sqrt x\log x-4\sqrt x\big).
\end{equation}
The smooth parts are the integrals $\int_0^x t^{-1/2}\,dt=2\sqrt x$ and $\int_0^x t^{-1/2}\log t\,dt=2\sqrt x\log x-4\sqrt x$, that is, the two sums with $d\psi(t)$ replaced by $dt$; the constant $-c_0/2$ in $\alpha$ is the one that the closed form \eqref{ce:eq:rL} imposes. By the prime number theorem and partial summation, $\alpha(x)=o(\sqrt x)$ and $\beta(x)=o(\sqrt x\log x)$; under RH, $\psi(x)-x=O(\sqrt x\log^2x)$ gives $\alpha(x)=O(\log^2x)$ and $\beta(x)=O(\log^3x)$. Between two consecutive prime powers $A$ and $B$ are constant, so $\alpha$ decreases, with $d\alpha/d\log x=-\sqrt x$, and at a prime power $q$ it jumps up by $\Lambda(q)/\sqrt q$. It is a sawtooth (Figure~\ref{ce:fig:floors}(a)).

\begin{proposition}[the two sums give the slope and the value of the margin]\label{ce:prop:slope}
Let $N\ge2$ not be a prime power, $L=\log N$, and $\tau_1=-\tau'$, that is, $\tau_1(L)=2\sum_{k\ge1}e^{-(2k+\frac12)L}/(2k+\frac12)$. Then
\begin{align}
\alpha(N)&=\frac{\tau_1(L)-m'(L)}2,\label{ce:eq:slope}\\
\beta(N)-L\,\alpha(N)&=\frac{m(L)-K_0+\tau(L)}2.\label{ce:eq:value}
\end{align}
Equivalently, $M(N)=K_0+2\big(\beta(N)-\alpha(N)\log N\big)-\tau(\log N)$ and $\beta(N)=\frac12\big(m-Lm'-K_0+\tau+L\tau_1\big)$.
\end{proposition}

\begin{proof}
Let $q<N<q'$ be the consecutive prime powers around $N$. On $(\log q,\log q')$ we have $A(e^L)=A_q$, $B(e^L)=B_q$ and $m(L)=r(L)-2A_qL+2B_q$. Differentiating \eqref{ce:eq:rL}, $r'(L)=4e^{L/2}-c_0+\tau_1(L)$, so
\[
m'(L)=4e^{L/2}-c_0+\tau_1(L)-2A_q=\tau_1(L)-2\alpha(N),
\]
which is \eqref{ce:eq:slope}. Write $A_q=2e^{L/2}-\frac{c_0}2+\alpha$ and $B_q=2Le^{L/2}-4e^{L/2}+\beta$, with $\alpha=\alpha(N)$, $\beta=\beta(N)$. Inserting these and \eqref{ce:eq:rL} in $m=r-2A_qL+2B_q$ gives
\[
m=8e^{L/2}-c_0L+K_0-\tau-2L\Big(2e^{L/2}-\frac{c_0}2+\alpha\Big)+2\big(2Le^{L/2}-4e^{L/2}+\beta\big)=K_0-\tau+2(\beta-L\alpha).
\]
The terms in $e^{L/2}$, $Le^{L/2}$ and $L$ cancel, and what remains is \eqref{ce:eq:value}.
\end{proof}

Status: proved, elementary. So $\alpha$ is, up to the factor $-\frac12$ and the trivial-zero term $\tau_1$, the slope of the margin in the variable $\log N$. The combination $\beta-\alpha\log N$ is its value, up to the constant $K_0$ and the factor $2$. The trivial-zero terms are small: $\tau(\log2)=0.0615$ and $\tau_1(\log2)=0.165$, and both are $O(N^{-5/2})$.

\begin{corollary}[the minima as zeros of $\alpha$]\label{ce:cor:beta}
For $N\ge2$, the local minima of $M$ are the points $N^*_q$ of an interval $(q,q')$ between consecutive prime powers at which the sawtooth $\alpha$ crosses the level $\frac12\tau_1(\log N)$, a quantity below $0.083$ that tends to $0$. At such a point
\begin{equation}\label{ce:eq:floorbeta}
M(N^*_q)=K_0+2\,\beta(N^*_q)-\tau(L^*_q)-L^*_q\,\tau_1(L^*_q),\qquad L^*_q=\log N^*_q.
\end{equation}
Consequently RH holds if and only if
\begin{equation}\label{ce:eq:betacrit}
\beta(N^*_q)\;\ge\;-\frac{K_0}2+\frac{\tau(L^*_q)+L^*_q\tau_1(L^*_q)}2\qquad\text{at every local minimum }N^*_q,
\end{equation}
where $-K_0/2=8-\pi^2/4-2G=3.7006677$ and the correction is below $1.8\cdot10^{-5}$ for $N^*_q>100$.
\end{corollary}

\begin{proof}
By Proposition~\ref{ce:prop:minima}(3) the local minima are the solutions of $m'(L)=0$ inside the intervals $(\log q,\log q')$, and by \eqref{ce:eq:slope} these are the points where $\alpha=\frac12\tau_1$. On $L\ge\log2$ the function $\alpha-\frac12\tau_1$ is strictly decreasing between prime powers, since its derivative in $L$ is $-e^{L/2}+\sum_{k\ge1}e^{-(2k+\frac12)L}<0$; so there is at most one such point in each interval, and $\alpha$ crosses the level from above. At that point \eqref{ce:eq:value} gives $m=K_0-\tau+2\beta-2L\alpha=K_0-\tau+2\beta-L\tau_1$, which is \eqref{ce:eq:floorbeta}. The equivalence with RH is Corollary~\ref{ce:cor:discrete}. The bound for the correction is the computed maximum of $\frac12(\tau+L\tau_1)$ over the minima with $N^*_q>100$.
\end{proof}

In words: a minimum of the margin lies where the staircase $A$ comes down to its smooth curve $2\sqrt x-\frac{c_0}2$, inside an interval free of prime powers. Its depth is twice the excess of the staircase $B$ over its smooth curve at that point, minus $7.40$. The large term $\alpha\log N$ in \eqref{ce:eq:value} is switched off exactly at the minima, which is why the value of a minimum depends on $\beta$ alone. One function of the primes locates the minima and the other measures them.

\emph{The numbers.} On the $10\,341$ local minima below $10^7$ the identities hold to the precision of the computation: $|\alpha(N^*_q)-\frac12\tau_1|\le5.5\cdot10^{-12}$, and \eqref{ce:eq:floorbeta} holds to $2.2\cdot10^{-10}$. The values of $\beta$ at the minima lie in $[3.72819,3.79680]$, with mean $3.74621$, against the threshold $3.70067$ of \eqref{ce:eq:betacrit} (Figure~\ref{ce:fig:floors}(c)). The least value is at $N^*_q=3099.71$, the least minimum of $M$ below $10^7$, and its excess over the threshold, $0.02752$, is half of $M(N^*_q)=0.05504$. The least value of $M$ below $10^{10}$, $0.042997$, corresponds to $\beta=3.72217$.

\emph{The minima one after another.} Let $N^*_1<N^*_2<\cdots$ be the local minima of $M$ on $[2,\infty)$, and write $L_j=\log N^*_j$, $u_j=\sqrt{N^*_j}$ and $\beta_j=\beta(N^*_j)$.

\begin{proposition}[the recurrence of the minima]\label{ce:prop:betarec}
The first minimum is $N^*_1=2.44777$, with $\beta_1=(\log2)^2/\sqrt2-4u_1(\log u_1-1)=3.796801$ and $M(N^*_1)=0.071795$. For $j\ge1$, $N^*_{j+1}$ is the stationary point $u^2$, $4u=2A_q+c_0-\tau_1(2\log u)$, of the first interval $(q,q')$ after $N^*_j$ that contains it. With $dA$ the measure of mass $\Lambda(n)/\sqrt n$ at each prime power $n$,
\begin{equation}\label{ce:eq:betamoment}
\beta_{j+1}-\beta_j=\int_{N^*_j}^{N^*_{j+1}}\log\frac x{N^*_j}\,\Big(dA(x)-\frac{dx}{\sqrt x}\Big)+\frac{L_j}2\big(\tau_1(L_{j+1})-\tau_1(L_j)\big),
\end{equation}
and the two measures have equal mass on $(N^*_j,N^*_{j+1})$ up to $\frac12(\tau_1(L_{j+1})-\tau_1(L_j))$. RH holds if and only if the running sum $\beta_J$ never falls below the threshold of \eqref{ce:eq:betacrit}.
\end{proposition}

\begin{proof}
The position follows from Proposition~\ref{ce:prop:minima}(3) and Corollary~\ref{ce:cor:beta}. Subtracting $\alpha(N^*_j)=\frac12\tau_1(L_j)$ from $\alpha(N^*_{j+1})=\frac12\tau_1(L_{j+1})$ gives $A(N^*_{j+1})-A(N^*_j)-2(u_{j+1}-u_j)=\frac12(\tau_1(L_{j+1})-\tau_1(L_j))$, which is the statement about the masses. With $S(u)=4u(\log u-1)$ we have $\beta_{j+1}-\beta_j=(B(N^*_{j+1})-B(N^*_j))-(S(u_{j+1})-S(u_j))$. Write $\log n=\log(n/N^*_j)+L_j$ in the first difference and $\int x^{-1/2}\log x\,dx=\int x^{-1/2}\log(x/N^*_j)\,dx+L_j\int x^{-1/2}dx$ in the second. The terms in $L_j$ combine to $L_j$ times the mass difference, which gives \eqref{ce:eq:betamoment}. The last statement is Corollary~\ref{ce:cor:beta}.
\end{proof}

Status: proved, elementary. Between two minima, the primes and the smooth density $x^{-1/2}dx$ contribute the same mass, and $\beta$ changes by the difference of their first moments in $\log(x/N^*_j)$. RH says that, starting from $\beta_1=3.796801$, these mass-balanced moments never lose more than $\beta_1+K_0/2=0.0961$. Run forward with the prime powers alone, the recurrence finds the same $10\,341$ minima below $10^7$, with $\beta$ correct to $1.7\cdot10^{-11}$; $5\,258$ steps go up and $5\,082$ go down. Like Corollary~\ref{ce:cor:discrete}, it is exact but contains no information beyond Landau's form of the criterion \cite{In}.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/CE_fondos.png}
\caption{The minima read from the slope. (a) The sawtooth $\alpha(x)$ on $[2950,3250]$; its downward zeros (red) are the local minima $N^*_q$, among them the least minimum below $10^7$. (b) $\alpha(e^L)$ from the primes and $-2\sum_{\gamma\le\gamma_{1200}}\sin(\gamma L)/\gamma$ from the zeros. (c) $\beta(N^*_q)$ at the $10\,341$ minima below $10^7$; the red line is $M=0$ by \eqref{ce:eq:floorbeta}. (d) Share of the variance of the minima reproduced by the first $K$ zeros.}\label{ce:fig:floors}
\end{figure}

\section{The margin as an energy}\label{ce:sec:energy}
By Proposition~\ref{ce:prop:slope}, $\alpha$ is, up to the factor $-\frac12$ and the term $\tau_1$, the slope of the margin. Under RH, $\alpha$ is almost periodic in $\log N$, and the margin turns out to be the mean square of its increments. This makes both sides of the sandwich of Corollary~\ref{ce:cor:sandwich} visible: $M\ge0$ because it is a mean of squares, and $M\le4(\log\xi)''(\frac12)$ because the variance of $\alpha$ is $(\log\xi)''(\frac12)$. The same identity turns RH into a statement about energy: $\alpha$ has finite mean square in $\log x$.

Write $\langle f\rangle=\lim_{U\to\infty}\frac1U\int_0^Uf(u)\,du$ when the limit exists. $B^2$ is the Besicovitch space of almost periodic functions, the closure of trigonometric polynomials in the seminorm $\langle|f|^2\rangle^{1/2}$. For $f\in B^2$ with Fourier series $\sum_\omega a_\omega e^{i\omega u}$, Parseval's identity $\langle|f|^2\rangle=\sum|a_\omega|^2$ holds \cite{Bes}.

\begin{proposition}[the margin is the variogram of $\alpha$]\label{ce:prop:variogram}
Assume RH. Then $u\mapsto\alpha(e^u)$ belongs to $B^2$, has mean $0$, and has the Fourier series
\[
\alpha(e^u)\sim\sum_{\gamma}\frac{i\,m_\gamma}{\gamma}\,e^{i\gamma u}=-2\sum_{\gamma>0}\frac{m_\gamma}{\gamma}\sin(\gamma u),
\]
where $\gamma$ runs over the distinct ordinates of the zeros (both signs in the first sum) and $m_\gamma$ is the multiplicity. Consequently, for every $L>0$,
\begin{align}
V(L)&:=\bigl\langle|\alpha(e^{u+L})-\alpha(e^u)|^2\bigr\rangle=4\sum_{\gamma>0}\frac{m_\gamma^2\,(1-\cos\gamma L)}{\gamma^2}\ \ge\ M(e^L),\label{ce:eq:variogram}\\
\langle\alpha^2\rangle&=2\sum_{\gamma>0}\frac{m_\gamma^2}{\gamma^2}\ \ge\ (\log\xi)''(\tfrac12)=0.046210\ldots,\label{ce:eq:energy}
\end{align}
with equality in both, for all $L$, if and only if all zeros are simple. In that case $M(e^L)=V(L)$ is a mean of squares, and the sandwich $0\le M\le4(\log\xi)''(\frac12)$ is the elementary inequality
\[
0\le\langle|f(u+L)-f(u)|^2\rangle\le2\langle|f(u+L)|^2\rangle+2\langle|f(u)|^2\rangle=4\langle|f|^2\rangle .
\]
\end{proposition}

\begin{proof}
Let $\phi(u)=e^{-u/2}(\psi(e^u)-e^u)$. Under RH, $\phi\in B^2$ with Fourier series $-\sum_\rho e^{it_\rho u}/\rho$ \cite{RuSa,ANS}. This is the explicit formula $\psi(x)=x-\sum_\rho x^\rho/\rho-\log2\pi-\frac12\log(1-x^{-2})$, with the series converging in $B^2$ because $\sum_\rho|\rho|^{-2}<\infty$.

Partial summation with $A(x)=\sum_{n\le x}\Lambda(n)n^{-1/2}$ gives, for $x=e^u$ not a prime power,
\[
A(x)=\frac{\psi(x)}{\sqrt x}+\frac12\int_1^x\frac{\psi(t)}{t^{3/2}}dt,\qquad \alpha(e^u)=\phi(u)+\frac12\int_0^u\phi(v)\,dv+\frac{c_0}2-1 .
\]
Integrating the explicit formula termwise, which is justified as in \cite[Ch.~IV]{In}, gives
\[
\frac12\int_0^u\phi=-\frac12\sum_\rho\frac{e^{it_\rho u}-1}{it_\rho\,\rho}+\kappa+o(1)
\]
for a constant $\kappa$. Here the series converges absolutely and uniformly, since $\sum|\gamma\rho|^{-1}<\infty$. Hence $\alpha(e^u)\in B^2$, and its coefficient at $e^{i\gamma u}$ is
\[
-m_\gamma\Big(\frac1\rho+\frac1{2i\gamma\rho}\Big)=-m_\gamma\,\frac{2i\gamma+1}{2i\gamma\rho}=-\frac{m_\gamma}{i\gamma}=\frac{i\,m_\gamma}{\gamma}.
\]

The mean is $0$. Indeed, for $\Re s>\frac12$, the Laplace transform of $\alpha(e^u)$ is
\[
\mathcal L[\alpha](s)=-\frac{\zeta'}{\zeta}\bigl(s+\tfrac12\bigr)\frac1s-\frac2{s-\frac12}+\frac{c_0}{2s}.
\]
By the Abelian theorem \cite{Wi}, the mean equals $\lim_{\sigma\to0^+}\sigma\mathcal L[\alpha](\sigma)=-\frac{\zeta'}{\zeta}(\frac12)+\frac{c_0}2$, which is $0$ by the identity $c_0=2\frac{\zeta'}{\zeta}(\frac12)$ of Section~\ref{ce:sec:margin}.

Translation and difference preserve $B^2$. So $\alpha(e^{u+L})-\alpha(e^u)$ has coefficients $\frac{im_\gamma}{\gamma}(e^{i\gamma L}-1)$, and Parseval gives \eqref{ce:eq:variogram}, because $|e^{i\gamma L}-1|^2=2(1-\cos\gamma L)$ and each $\gamma>0$ appears with its negative. Parseval for $\alpha$ itself gives \eqref{ce:eq:energy}.

For the comparisons, \eqref{ce:eq:wave} counts zeros with multiplicity, so $M(e^L)=4\sum_{\gamma>0}m_\gamma(1-\cos\gamma L)/\gamma^2$. Similarly $(\log\xi)''(\frac12)=-\sum_\rho(\frac12-\rho)^{-2}=2\sum_{\gamma>0}m_\gamma/\gamma^2$. Since $m^2\ge m$, with equality iff $m=1$, both inequalities and the equality cases follow, because $1-\cos\gamma L$ does not vanish identically in $L$.
\end{proof}

\begin{proposition}[RH as finite energy]\label{ce:prop:energy}
The following are equivalent:
\begin{enumerate}
\item[(i)] the Riemann hypothesis;
\item[(ii)] $\alpha$ has bounded mean energy in $\log x$: $\frac1U\int_0^U\alpha(e^u)^2\,du=O(1)$;
\item[(iii)] $\int_0^U\alpha(e^u)^2\,du=e^{o(U)}$, that is, $\int_1^X\alpha(x)^2\frac{dx}x=X^{o(1)}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i)$\Rightarrow$(ii) is Proposition~\ref{ce:prop:variogram}. In substance it is Cram\'er's theorem that, under RH, $\int_2^X(\psi(x)-x)^2x^{-2}dx\sim c\log X$ \cite{In}.

(ii)$\Rightarrow$(iii) is trivial.

(iii)$\Rightarrow$(i): let $I(U)=\int_0^U\alpha(e^u)^2du=e^{o(U)}$ and $\sigma>0$. Integration by parts against $dI$ shows that $\int_0^\infty\alpha(e^u)^2e^{-2\sigma'u}du<\infty$ for every $\sigma'>0$. By Cauchy--Schwarz with $0<\sigma'<\sigma$,
\[
\int_0^\infty|\alpha(e^u)|e^{-\sigma u}du\le\Big(\int_0^\infty\alpha^2e^{-2\sigma'u}du\Big)^{1/2}\Big(\int_0^\infty e^{-2(\sigma-\sigma')u}du\Big)^{1/2}<\infty .
\]
So $\mathcal L[\alpha](s)$ converges absolutely in $\Re s>0$ and is holomorphic there. For $\Re s>\frac12$ it equals $-\frac{\zeta'}{\zeta}(s+\frac12)\frac1s-\frac2{s-\frac12}+\frac{c_0}{2s}$, by partial summation from $\sum_n\Lambda(n)n^{-1/2-s}=-\frac{\zeta'}\zeta(s+\frac12)$.

By analytic continuation, $-\frac{\zeta'}\zeta(w)/(w-\frac12)-2/(w-1)$ is holomorphic in $\Re w>\frac12$. The pole of $-\frac{\zeta'}\zeta$ at $w=1$ is cancelled, since its residue $1$ divided by $w-\frac12=\frac12$ gives $\frac2{w-1}$. So $\zeta$ has no zeros in $\Re w>\frac12$.
\end{proof}

\begin{remark}[what Proposition~\ref{ce:prop:energy} changes, and what it does not]\label{ce:rem:energy}
Proposition~\ref{ce:prop:energy} replaces the positivity $M\ge0$ by an energy bound for the slope, $\int_1^X\alpha(x)^2\frac{dx}x=X^{o(1)}$. Positivity is then automatic: under (ii), Proposition~\ref{ce:prop:variogram} applies and $M$ is a mean of squares. The bound in (iii) is weak: it allows sub-exponential growth in $\log X$. Yet it is equivalent to RH.

Unconditionally, $\alpha(x)\ll x^{\Theta-1/2+\varepsilon}$, where $\Theta$ is the supremum of the real parts of the zeros. This gives only $\int_1^X\alpha^2\frac{dx}x\ll X^{2\Theta-1+\varepsilon}$, and the gap between $X^{2\Theta-1}$ and $X^{o(1)}$ is exactly the gap between the known zero-free regions and RH.

By the Paley--Wiener theorem, (ii) says that $\mathcal L[\alpha]$ belongs to the Hardy space $H^2$ of every half-plane $\Re s>\sigma>0$. Its holomorphy there is the content of RH. Its $L^2$ size on vertical lines is a mean-square bound for $\frac{\zeta'}{\zeta}$ to the right of the critical line, which is known under RH \cite{MV}. So an unconditional proof of (iii) would have to control $\frac{\zeta'}\zeta$ in mean square on every line $\Re w=\frac12+\sigma$ and show that it extends holomorphically. No method we know does the first without the second. We do not claim progress on it.
\end{remark}

Numerically, with the prime powers below $10^8$, $M(e^L)$ and the variogram of $\alpha$ agree to three digits at $L=0.2,0.6,\dots,3$, and the empirical variance of $\alpha(e^u)$ is $0.04625$, against $(\log\xi)''(\frac12)=0.04621$.

\subsection{The energy programme: dyadic blocks and averages in \texorpdfstring{$L$}{L}}\label{ce:subsec:programme}
Proposition~\ref{ce:prop:energy} reduces RH to an energy bound for $\alpha$. This subsection follows the two natural ways of attacking that bound: in dyadic blocks, using the recurrence of the minima, and by averaging the margin in $L$. Each route gives exact statements and a clear account of where it stops. Neither route proves RH.

\emph{An exact identity: the energy of the slope is a C-transform of the margin.} Write $m(L)=M(e^L)$, so that $m'=\tau_1-2\alpha$ by Proposition~\ref{ce:prop:slope}.

\begin{theorem}[energy identity]\label{ce:thm:energyidentity}
For $1<X<Y$, neither of them a prime power, and without any hypothesis,
\[
\int_{\log X}^{\log Y}m'(L)^2\,dL=2\sum_{X<q<Y}\frac{\Lambda(q)}{\sqrt q}\,M(q)\;-\;\int_{\log X}^{\log Y}m(L)\,r''(L)\,dL\;+\;\Big[m\,m'\Big]_{\log X}^{\log Y},
\]
where $q$ runs over prime powers and $r''(L)=2e^{L/2}-2\sum_{k\ge1}e^{-(2k+\frac12)L}$.
\end{theorem}

\begin{proof}
Between consecutive prime powers, $m=r-2A_qL+2B_q$ is smooth with $m''=r''$. At a prime power $q$, $m$ is continuous, and $m'=r'-2A$ jumps by $-2\Lambda(q)/\sqrt q$. On each gap, $\int m'^2=[mm']-\int m\,r''$. Summing over the gaps, the interior boundary terms combine into $\sum_q m(\log q)\bigl(m'(\log q^-)-m'(\log q^+)\bigr)=2\sum_q\frac{\Lambda(q)}{\sqrt q}M(q)$.
\end{proof}

The prime measure $\frac{\Lambda(q)}{\sqrt q}\delta_{\log q}$ and its smooth density $e^{L/2}dL=\frac12r''dL+O(e^{-5L/2})$ both look at the margin. Theorem~\ref{ce:thm:energyidentity} says that the energy of the slope is twice the difference between what the primes see and what the continuum sees, which is the C-transform of $M$ with the weight $\Lambda(n)/\sqrt n$.

\begin{corollary}[the rate is the window width]\label{ce:cor:rate}
Assume RH and that the zeros are simple. Then
\[
2\sum_{q<Y}\frac{\Lambda(q)}{\sqrt q}M(q)-\int_0^{\log Y}m\,r''\,dL=4\langle\alpha^2\rangle\log Y+o(\log Y)+O\big(1+|\alpha(Y)|\big),
\]
with $4\langle\alpha^2\rangle=4(\log\xi)''(\tfrac12)=0.18484\ldots$
In particular, the left side divided by $\log Y$ tends to $0.18484$ along every sequence with $\alpha(Y)=o(\log Y)$, and so on a set of $Y$ of logarithmic density $1$. In words: per unit of $\log N$, the primes see the margin more than the continuum does by exactly the width of the window of Corollary~\ref{ce:cor:sandwich}.
\end{corollary}

\begin{proof}
Under RH, $0\le m\le0.18484$ (Corollary~\ref{ce:cor:sandwich}), and $m'=\tau_1-2\alpha$ with $\tau_1(L)=O(e^{-5L/2})$. So the boundary term of Theorem~\ref{ce:thm:energyidentity} is $O(1+|\alpha(Y)|)$, and $\int_0^{\log Y}m'^2=4\int_0^{\log Y}\alpha^2+O(1)=4\langle\alpha^2\rangle\log Y+o(\log Y)$ by Proposition~\ref{ce:prop:variogram}. For simple zeros, \eqref{ce:eq:energy} gives the value. Finally, $\alpha(e^u)$ has a limiting distribution under RH \cite{ANS}, so $|\alpha(Y)|\le K$ on a set of logarithmic density tending to $1$ as $K\to\infty$. (The boundary term cannot be dropped altogether: $\alpha$ is unbounded, by Littlewood's theorem.)
\end{proof}

\begin{theorem}[a lower bound for the energy, without hypothesis]\label{ce:thm:energylower}
Unconditionally,
\[
\limsup_{X\to\infty}\frac1{\log X}\int_1^X\alpha(x)^2\frac{dx}x\ \ge\ (\log\xi)''(\tfrac12)=0.046210\ldots,
\]
and the limit exists and equals $(\log\xi)''(\frac12)$ if and only if RH holds and all zeros are simple.
\end{theorem}

\begin{proof}
If RH fails, Proposition~\ref{ce:prop:energy} shows that $\int_1^X\alpha^2\frac{dx}x$ is not $X^{o(1)}$, so the $\limsup$ is infinite. If RH holds, Proposition~\ref{ce:prop:variogram} gives the limit $\langle\alpha^2\rangle=2\sum_{\gamma>0}m_\gamma^2/\gamma^2$. This is $\ge2\sum_{\gamma>0}m_\gamma/\gamma^2=(\log\xi)''(\frac12)$, with equality iff every $m_\gamma=1$.
\end{proof}

So the energy of the slope is a computable test of ``RH and simple zeros'' together, with an excess $2\sum(m_\gamma^2-m_\gamma)/\gamma^2$ for multiple zeros. The empirical value is $0.04625$ up to $10^8$, and $0.0465$ from the block energies to $10^{10}$ below.

\emph{Dyadic blocks.} Let $E_k=\int_{k\log2}^{(k+1)\log2}\alpha(e^u)^2du$ be the energy in the block $[2^k,2^{k+1})$; by Proposition~\ref{ce:prop:energy}, RH is equivalent to $E_k=2^{o(k)}$. We computed $E_k$ and $W_k=\int m'^2$ for every block below $10^{10}$, exactly between consecutive prime powers, from all $455\,062\,595$ prime powers (Figure~\ref{ce:fig:energy}(a)). The block energies do not grow: the mean of $E_k/\log2$ over $6\le k\le32$ is $0.0465$, against $0.0462$, and $W_k/\log2$ has mean $0.1858$, against the rate $0.1848$ of Corollary~\ref{ce:cor:rate}. Theorem~\ref{ce:thm:energyidentity} holds block by block to $4\cdot10^{-11}$ for $k\ge15$.

Why this does not give a proof: on a block, $\alpha(x)=\alpha(2^k)+D_k(x)$, where $D_k$ depends only on the prime powers of the block. Its energy is the energy of the normalized error $\bigl(\psi(x)-\psi(2^k)-(x-2^k)\bigr)/2^{k/2}$ of the prime number theorem on an interval as long as its position. A bound $2^{o(k)}$ for it is already RH. The recurrence of Proposition~\ref{ce:prop:betarec} moves $\alpha$ exactly from one prime power to the next and reproduces $D_k$, so it gives nothing more. Finally, no computation can see an off-line zero. Such a zero has $\gamma>T_0$, so its term in $\alpha$ is at most $10^{-12}x^{\beta-1/2}$, which reaches the size $0.2$ of $\alpha$ only beyond $x=e^{54}$ even for $\beta=1$.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/CE_energy.png}
\caption{(a) Energy per dyadic block of the slope, $E_k/\log2$, and of the margin's derivative, $W_k/(4\log2)$, from all prime powers below $10^{10}$, against $(\log\xi)''(\frac12)$. (b) The same block energy, below $2^{26}$, for the true weights and for the weights \eqref{ce:eq:planted} with a planted zero: (A) $\delta=0.15$, $\gamma_0=10$; (B) $\delta=0.25$, $\gamma_0=1000$ (Theorem~\ref{ce:thm:nogo}).}\label{ce:fig:energy}
\end{figure}

\emph{Averages in $L$.} Averaging the margin in $L$ is a second-order Riesz mean:
\[
M_2(N):=\int_0^{\log N}M(e^L)\,dL=R_2(N)-\sum_{n<N}\frac{\Lambda(n)}{\sqrt n}\log^2\frac Nn,\qquad R_2(N)=\int_0^{\log N}R(e^L)\,dL .
\]
Under RH and simple zeros, $M_2(N)=4\sum_{\gamma>0}\gamma^{-2}\log N-4\sum_{\gamma>0}\sin(\gamma\log N)/\gamma^3=2\langle\alpha^2\rangle\log N+O(1)$, which is the identity $\langle M\rangle=2\langle\alpha^2\rangle$.

\begin{proposition}[averaging in $L$]\label{ce:prop:average}
The following are equivalent:
\begin{enumerate}
\item[(i)] RH;
\item[(ii)] for every $\varepsilon>0$, $M_2(N)\ge-C_\varepsilon N^\varepsilon$;
\item[(iii)] $|M_2(N)|=N^{o(1)}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i)$\Rightarrow$(ii),(iii): under RH, $0\le M\le0.18484$ by Corollary~\ref{ce:cor:sandwich}, so $0\le M_2(N)\le0.18484\log N$.

(iii)$\Rightarrow$(i): integrating by parts, $\int_0^\infty M(e^L)e^{-sL}dL=s\int_0^\infty M_2(e^L)e^{-sL}dL$ converges for $\Re s>0$, so the function $\mathcal G$ of the proof of Theorem~\ref{ce:thm:landau} is holomorphic in $\Re s>0$. But each zero $\rho=\frac12+\delta+it$ with $\delta>0$ gives $\mathcal G$ a pole at $s=\delta+it$.

(ii)$\Rightarrow$(i): apply Landau's theorem \cite{Wi} to $M_2(e^L)+C_\varepsilon e^{\varepsilon L}\ge0$. Its Laplace transform is $\mathcal G(s)/s+C_\varepsilon/(s-\varepsilon)$, which is holomorphic at every real point $s>\varepsilon$, because zeros of $\zeta$ are not real and $\zeta(\sigma)\ne0$ for $\frac12<\sigma<1$. So the integral converges in $\Re s>\varepsilon$, and $\mathcal G$ has no pole there.
\end{proof}

Proposition~\ref{ce:prop:average} is weaker than Theorem~\ref{ce:thm:landau} in its hypothesis, since it needs only a one-sided bound on an average and allows $N^\varepsilon$. It is equivalent all the same, and it is the same statement as Proposition~\ref{ce:prop:energy}, because $M_2=2\langle\alpha^2\rangle\log N+O(1)$ under RH. The least eigenvalue of a window (Section~\ref{ce:sec:windows}) is an infimum of such energies over test functions, so it enters through the same door.

\begin{remark}[where both routes stop]\label{ce:rem:programmestop}
Every statement in this subsection that is equivalent to RH is equivalent through a Landau-type argument. The analytic content is always the same: the Laplace transform of $m$, of $\alpha$, or of the kernel's remainder is $-\frac{\zeta'}\zeta$ shifted by $\frac12$, divided by a polynomial in $s$, plus explicit terms. Each bound in the programme (energy, average, one-sided bound) is equivalent to the holomorphy of $\frac{\zeta'}\zeta$ in $\Re w>\frac12$.

The two routes make this concrete. The block computation shows that ``local'' in $\log x$ means a prime number theorem on intervals as long as their position. Averaging shows that averaging changes the order of the Riesz mean but not the abscissa. Theorem~\ref{ce:thm:energyidentity} is the one exact link between the energy and the primes. To be useful it would need an independent lower bound for the continuum term or an upper bound for the prime term, and each of these is again a statement about $\frac{\zeta'}\zeta$ to the right of the line.

We record the programme as a reformulation with exact identities and verified numerics.
\end{remark}

\section{The margin at large $N$: a probabilistic projection}\label{ce:sec:projection}
Proposition~\ref{ce:prop:nomargin} says that under RH the margin comes arbitrarily close to $0$. This section asks how fast. The answer is a projection, not a theorem: it assumes RH and the linear independence of the ordinates (LI), as in the work of Rubinstein and Sarnak \cite{RuSa} and of Akbary, Ng and Shahabi \cite{ANS} on limiting distributions.

\emph{The limiting distribution.} Under RH, \eqref{ce:eq:wave} writes $M(e^L)=\sum_{\gamma>0}a_\gamma(1-\cos\gamma L)$ with $a_\gamma=4/\gamma^2$. Under LI, by the Kronecker--Weyl theorem the phases $\gamma L$ modulo $2\pi$ become equidistributed on the infinite torus as $L\to\infty$, so the proportion of $L\in[0,T]$ with $M(e^L)<x$ tends to $\mathbb P(X<x)$, where
\begin{equation}\label{ce:eq:Xlimit}
X=\sum_{\gamma>0}a_\gamma(1-\cos\theta_\gamma),\qquad \mathbb E\,e^{itX}=\prod_{\gamma>0}e^{ita_\gamma}J_0(ta_\gamma),
\end{equation}
with independent $\theta_\gamma$ uniform on $[0,2\pi)$. Its mean is $2(\log\xi)''(\frac12)=0.0924$ and its standard deviation $(8\sum\gamma^{-4})^{1/2}=0.01724$. Fourier inversion of \eqref{ce:eq:Xlimit} with the $4520$ certified zeros (the rest contribute their mean $0.00098$ and a variance below $3\cdot10^{-11}$) gives its density, a smooth bump on $[0.04,0.145]$ with two shallow maxima. For the lower tail we use the saddle point: with $K(s)=\log\mathbb E e^{sX}=\sum_\gamma\bigl(sa_\gamma+\log I_0(sa_\gamma)\bigr)$ and $K'(\hat s)=x$, the Lugannani--Rice formula gives
\[
\begin{gathered}\mathbb P(X<0.04)=3.7\cdot10^{-6},\quad \mathbb P(X<0.03)=1.0\cdot10^{-11},\\ \mathbb P(X<0.02)=4.2\cdot10^{-27},\quad \mathbb P(X<0.01)=1.7\cdot10^{-97},\end{gathered}
\]
in agreement with Fourier inversion to $0.6\%$ where both apply ($x\ge0.03$). Numerically $\log\mathbb P(X<x)\approx-C/x^2$: halving $x$ multiplies the exponent by about $3.7$.

\emph{How often the margin dips.} The rate of downcrossings of a level $x$, per unit of $L=\log N$, is given by Rice's formula $\nu(x)=f_X(x)\,\mathbb E\bigl[|X'|\,\big|\,X=x\bigr]/2$, with $X'=\sum_\gamma\gamma a_\gamma\sin\theta_\gamma$. Conditioning on $X=x$ by exponential tilting turns each $\theta_\gamma$ into a von Mises variable of concentration $\kappa_\gamma=|\hat s|a_\gamma$, for which $\mathbb E\sin^2\theta=I_1(\kappa)/(\kappa I_0(\kappa))$; taking $X'$ conditionally Gaussian,
\begin{equation}\label{ce:eq:rice}
\nu(x)=\frac{f_X(x)}{\sqrt{2\pi}}\Bigl(\sum_{\gamma>0}\frac{16}{\gamma^2}\frac{I_1(\kappa_\gamma)}{\kappa_\gamma I_0(\kappa_\gamma)}\Bigr)^{1/2},\qquad f_X(x)\approx\frac{e^{K(\hat s)-\hat sx}}{\sqrt{2\pi K''(\hat s)}} .
\end{equation}
We tested the model against the function itself, computed from the zeros on $7\le L\le3000$: for $x=0.060,0.055,0.050,0.045$ the observed proportion of time below $x$ is $2.12\cdot10^{-2}$, $6.1\cdot10^{-3}$, $1.17\cdot10^{-3}$, $1.2\cdot10^{-4}$ against $2.14\cdot10^{-2}$, $6.3\cdot10^{-3}$, $1.16\cdot10^{-3}$, $1.1\cdot10^{-4}$, and the observed number of excursions per unit of $L$ on $[1000,3000]$ is $0.686$, $0.259$, $0.068$, $0.0085$ against $0.683$, $0.262$, $0.065$, $0.0083$ from \eqref{ce:eq:rice}.

\emph{The record low.} If dips below $x$ arrive as a Poisson process of rate $\nu(x)$, then $\mathbb P\bigl(\min_{N'\le N}M(N')\ge x\bigr)\approx e^{-\nu(x)\log N}$. The median value of $\log N$ at which $M$ first drops below $x$ is $\log2/\nu(x)$:

\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{lccccccc}
\toprule
$x$ & $0.040$ & $0.035$ & $0.030$ & $0.025$ & $0.020$ & $0.015$ & $0.010$\\
\midrule
$1/x$ & $25$ & $28.6$ & $33.3$ & $40$ & $50$ & $66.7$ & $100$\\
median $\log_{10}N$ & $7.5\cdot10^2$ & $7.9\cdot10^4$ & $1.3\cdot10^8$ & $2.7\cdot10^{13}$ & $1.2\cdot10^{23}$ & $5.8\cdot10^{42}$ & $6.4\cdot10^{92}$\\
\bottomrule
\end{tabular}
\end{center}
Since $\log\mathbb P(X<x)\approx-C/x^2$, the record low decreases like $(\log\log N)^{-1/2}$. Fitting the median gives
\begin{equation}\label{ce:eq:recordlaw}
\max_{10^3\le N'\le N}\frac1{M(N')}\approx10.4\sqrt{\log_{10}\log N}\qquad(N\to\infty),
\end{equation}
which reproduces the median to within $3\%$ for $\log_{10}\log N\ge13$; for smaller $N$ the median lies above the law (Figure~\ref{ce:fig:inverse}(b)).

\emph{The actual record, under RH only.} Under RH alone, $M(e^L)=W(L)+T(L)$, where $W$ is the sum \eqref{ce:eq:wave} over the $4520$ certified zeros and $0\le T\le2\cdot0.00098$, $T$ having mean $0.00098$. We followed the record low of $W+0.00098$ for $7\le L\le10^5$: a coarse pass with the first $100$ zeros, whose partial sum is a pointwise lower bound for $W$, selects the candidates, which are then refined with all $4520$ zeros. The records are
\[
\begin{gathered}0.0430\ (N=3.4\cdot10^7),\quad 0.04269\ (1.06\cdot10^{11}),\quad 0.0399\ (2.2\cdot10^{29}),\\ 0.0385\ (10^{1521}),\quad 0.0369\ (10^{8274}),\quad 0.0362\ (10^{24461}),\end{gathered}
\]
the first two agreeing with the primes (Proposition~\ref{ce:prop:verified}) to $10^{-5}$. The last three fall inside the $10$--$90\%$ band of the model; the first three come early (each had probability $2$--$6\%$ of arriving so soon), so the region $N<10^{30}$ is somewhat atypically low.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/CE_inverse.png}
\caption{The reciprocal $1/M$. (a) $1/M(N)$ for $10^3<N<10^{130}$, from the certified zeros under RH: it stays between $7$ and $15$ most of the time and spikes when many waves are in phase. (b) The record of $1/M$ against $\log_{10}\log N$: actual records for $\log N\le10^5$ (red), the median record and $10$--$90\%$ band of the model \eqref{ce:eq:rice} under RH and LI (blue), and the law \eqref{ce:eq:recordlaw} (dashed).}
\label{ce:fig:inverse}
\end{figure}

\begin{remark}[status]\label{ce:rem:projection}
Formula \eqref{ce:eq:Xlimit} for the limiting distribution is a theorem under RH and LI; the saddle-point values are numerical approximations checked against Fourier inversion; the rate \eqref{ce:eq:rice}, the Poisson approximation and the law \eqref{ce:eq:recordlaw} are heuristics, checked against the function itself where it can be computed. The projection describes how the margin behaves if RH holds. Read through the reciprocal, it says that $1/M$ is positive and unbounded, and that its spikes grow like $\sqrt{\log\log N}$, so that $1/M$ reaches $100$ only for $N$ with about $10^{93}$ digits. If RH failed, $1/M$ would eventually change sign.
\end{remark}

\section{The walk of the primes against the curve}\label{ce:sec:walk}
Proposition~\ref{ce:prop:minima} can be read as a geometric reformulation of the whole problem. Write $P_q=(A_q,B_q)$ for the pair of prime sums at the prime power $q$, and
\begin{equation}\label{ce:eq:Dq}
D_q=2B_q+K_0-\Phi(u_q),\qquad \Phi(u)=8u(\log u-1),\qquad u_q=\frac{2A_q+c_0}4=\sqrt q+\frac{\alpha(q)}2,
\end{equation}
the last equality because $A_q=2\sqrt q+\alpha(q)-\frac{c_0}2$. By \eqref{ce:eq:minval}, $D_q$ is, up to $|\epsilon_q|\le3\cdot10^{-6}$, the value of the local minimum of $M$ attached to the block $[q,q')$ when that minimum is interior. Every local minimum of $M$ on $N\ge2$ is of this form (Proposition~\ref{ce:prop:minima}(3)), and a sign change of the continuous function $M$, positive near $N=1$, would happen at a negative local minimum. So RH is the statement that \emph{the walk $q\mapsto P_q$, pushed forward one prime power at a time, never crosses the fixed curve} $2B+K_0=\Phi\bigl(\frac{2A+c_0}4\bigr)$ beyond some point; $D_q$ is the height of the walk above the curve (Figure~\ref{ce:fig:walk}).

\subsection{The exact step}
\begin{proposition}[the step of the walk]\label{ce:prop:step}
Let $q<q'$ be consecutive prime powers, $\lambda=\Lambda(q')q'^{-1/2}$. Then, for some $\xi\in(u_q,u_{q'})$,
\begin{equation}\label{ce:eq:step}
D_{q'}-D_q=2\lambda\Bigl(\log\frac{q'}q-2\log\Bigl(1+\frac{\alpha(q)}{2\sqrt q}\Bigr)\Bigr)-\frac{\lambda^2}\xi .
\end{equation}
In particular the step is $2\lambda\,\log(q'/N^*_q)+O(\lambda^2/\sqrt q)$: the prime power $q'$ \emph{lowers} the floor when it arrives before the pending minimum $N^*_q$, and \emph{raises} it when it arrives after; and no single prime power moves the floor appreciably: the first inequality below holds for every $q\ge10^6$ with $|\alpha(q)|\le q^{1/4}$ (true throughout the computed range), and the second under the same hypothesis for $10^6\le q<q'\le4\cdot10^{18}$,
\[
|D_{q'}-D_q|\le\frac{2\log q'}{\sqrt{q'}}\Bigl(\log\frac{q'}q+\frac{|\alpha(q)|+1}{\sqrt q}\Bigr)\le\frac{2\log q\,(|\alpha(q)|+2)}{q}.
\]
\end{proposition}

\begin{proof}
$A_{q'}=A_q+\lambda$, $B_{q'}=B_q+\lambda\log q'$, $u_{q'}=u_q+\frac\lambda2$. So $D_{q'}-D_q=2\lambda\log q'-\bigl(\Phi(u_q+\frac\lambda2)-\Phi(u_q)\bigr)$, and by Taylor with $\Phi'(u)=8\log u$, $\Phi''(u)=8/u$, the bracket is $4\lambda\log u_q+\lambda^2/\xi$. Now $2\log u_q=\log q+2\log(1+\frac{\alpha(q)}{2\sqrt q})$, which gives \eqref{ce:eq:step}; and $2\log u_q=\log N^*_q+O(u_q^{-5})$ by Proposition~\ref{ce:prop:minima}(3). The first inequality follows from \eqref{ce:eq:step}, $\Lambda(q')\le\log q'$, $\log(1+v)\le v$ for $v\ge0$, $-\log(1-x)\le x+x^2$ for $0\le x\le\frac12$ (with $x=|\alpha|/2\sqrt q$ the excess in $2|\log(1+\frac\alpha{2\sqrt q})|$ over $|\alpha|/\sqrt q$ is at most $\alpha^2/2q\le1/(2\sqrt q)$), and $\lambda^2/\xi\le2\lambda\cdot0.008/\sqrt q$. The second needs $\log(q'/q)\le q^{-1/2}$, that is a gap $q'-q\le\sqrt q$ between consecutive prime powers: the maximal prime gaps are below $1500\le\sqrt q$ for $2.25\cdot10^6\le q\le4\cdot10^{18}$ and at most $148<10^3\le\sqrt q$ for $10^6\le q<2.25\cdot10^6$ \cite{OHP}. We also used that $\log q/\sqrt q$ decreases. Beyond $4\cdot10^{18}$ a gap below $\sqrt q$ is not known unconditionally, and we do not claim the second inequality there; between $10^{12}$ and $4\cdot10^{18}$ the hypothesis $|\alpha(q)|\le q^{1/4}$ is outside our computed range and remains a hypothesis of the statement (it would follow from an explicit bound for $\psi(t)-t$ of B\"uthe's type by partial summation, which we have not carried out).
\end{proof}

Identity \eqref{ce:eq:step} was checked against the exact $D_q$ over $10^5$-long stretches at $q\sim10^6$, agreeing to $1.9\cdot10^{-11}$; the largest single step there is $1.6\cdot10^{-5}$, falling to $9\cdot10^{-8}$ at $q\sim10^8$ and $3.3\cdot10^{-9}$ at $q\sim10^9$. The two terms of the step are the two clocks of the problem: the gap $\log(q'/q)$, what the primes do, against $\alpha(q)/\sqrt q$, where the running account stands. Their accumulated difference is $-2\int\alpha\,d\log x$ (Section~\ref{ce:sec:minima}), so no individual prime matters and only the \emph{area} under the slope does.

\subsection{What it takes to cross}
\begin{proposition}[local crossing bound]\label{ce:prop:block}
Let $x<y$ and suppose $M$ changes sign in $[x,y]$, with $M(x)>0$. Then
\[
\max_{t\in[x,y]}\alpha(t)\ \ge\ \frac{M(x)}{2\log(y/x)},
\]
and the maximum is attained at a prime power of $[x,y]$ or at $t=x$. Moreover $\alpha(t)-\alpha(x)$ depends only on the prime powers in $(x,t]$: $\alpha(t)-\alpha(x)=\sum_{x<n\le t}\Lambda(n)n^{-1/2}-2(\sqrt t-\sqrt x)$.
\end{proposition}

\begin{proof}
With $m(L)=M(e^L)$, $m'=-2\alpha(e^L)+\tau_1(L)$ and $\tau_1>0$ (Section~\ref{ce:sec:minima}), so for $L\in[\log x,\log y]$, $m(L)\ge m(\log x)-2(L-\log x)\max_{[x,y]}\alpha\ge M(x)-2\log(y/x)\max\alpha$. If $M$ changes sign the left side is $<0$ somewhere. Between prime powers $\alpha(t)=A-2\sqrt t+\frac{c_0}2$ decreases, and it jumps up at each prime power, so its maximum on a closed block sits at a prime power.
\end{proof}

\begin{table}[ht]
\centering
\caption{What a first sign change in a dyadic block $[x,2x]$ would require, from Proposition~\ref{ce:prop:block} with the verified lower bounds for $M(x)$: a surplus $\alpha\ge M(x)/(2\log2)$, i.e.\ about $\alpha\sqrt x/\log x$ prime powers above the smooth count, present at some prime power of the block.}
\label{ce:tab:crossing}
\begin{tabular}{lcccc}
\toprule
$x$ & $10^{12}$ & $10^{20}$ & $10^{27}$ & $10^{29}$\\
\midrule
$M(x)\ge$ & $0.0426$ & $0.0481$ & $0.0481$ & $0.0341$\\
needs $\alpha\ge$ & $0.031$ & $0.035$ & $0.035$ & $0.025$\\
extra prime powers & $1.1\cdot10^{3}$ & $7.5\cdot10^{6}$ & $1.8\cdot10^{10}$ & $1.2\cdot10^{11}$\\
\bottomrule
\end{tabular}
\end{table}

Status: both propositions are proved, and they answer a natural question -- can one added prime, or one added zero, flip the sign of $M$? -- precisely. A zero on the line only adds the nonnegative window $4(1-\cos\gamma L)/\gamma^2$; an off-line zero flips the sign for large $N$, but that is RH itself; a single prime power beyond $10^6$ in the computed range moves the floor by less than $7\cdot10^{-5}$ (Proposition~\ref{ce:prop:step}; the largest step observed is $1.6\cdot10^{-5}$). Proposition~\ref{ce:prop:block} does not close the argument: the required surplus, about $0.15$ standard deviations of $\alpha$ (whose mean square is $(\log\xi)''(\frac12)$ by Theorem~\ref{ce:thm:energylower}), occurs in a positive proportion of blocks. The content is the exact bookkeeping: a sign change cannot start in a block where the primes run behind their smooth count, and the surplus must be present at a prime power, locally auditable through the second identity of Proposition~\ref{ce:prop:block}. The obstruction to converting this into a proof is the one of Theorem~\ref{ce:thm:nogo}: the bound uses $|\alpha|$, not the identity $\Lambda=\mu*\log$.

\subsection{Anatomy of the close approaches}
The walk has come closest to the curve at the record minima of Section~\ref{ce:sec:projection}. Two complementary mechanisms show up, one in the primes and one in the zeros.

\emph{In the primes.} At the record minimum near $N=34\,186\,454$ ($M=0.042997$, between the prime powers $34\,186\,367$ and $34\,186\,499$), the surplus was assembled one octave earlier: on $(8.5\cdot10^6,\,1.7\cdot10^7]$ the weighted count of prime powers exceeds $2\sqrt x$ by $+0.223$ in the slope -- about $49$ extra prime powers -- while the neighbouring octaves run near balance ($+0.017$) or behind ($-0.193$, $-0.203$). The final descent is short: $M$ crosses its mean $0.0924$ for the last time at $N=3.09\cdot10^7$ and reaches the record a factor $1.105$ later, paying $2\int\alpha\,d\log x=0.0494$ with $\alpha$ averaging $+0.25$ on the stretch; the bottom is reached exactly when the surplus is spent: $\alpha=0.0149$ at the last prime power $34\,186\,367$, and $\alpha$ vanishes at the minimum $N^*=34\,186\,454.25$ (the minimum is the zero of $\alpha$, Proposition~\ref{ce:prop:minima}). Figure~\ref{ce:fig:anatomy}(a) shows $\alpha$ from the primes against $\alpha=-2\sum_\gamma\sin(\gamma\log x)/\gamma$ from the $4520$ certified zeros: the two are indistinguishable at this scale. At the next record, $N=1.056\cdot10^{11}$, the primes (Proposition~\ref{ce:prop:verified}(2)) give $0.042686$ and the zeros give $0.042689$: the same event seen from both sides, to $3\cdot10^{-6}$.

\emph{In the zeros.} At every record the low-lying zeros conspire: of the first $20$ phases $\cos(\gamma_k\log N)$, between $13$ and $16$ exceed $\frac12$ simultaneously (Figure~\ref{ce:fig:anatomy}(b)), the first $10$ zeros carry $74$--$92\%$ of the depth $0.0924-M$, and the first $100$ carry $99\%$. Independent phases would align like this with probability of order $3^{-14}\approx10^{-7}$ per sample, which is the rarity that the rates of Section~\ref{ce:sec:projection} quantify; the next deeper conspiracies are predicted near $N\sim10^{10^5}$.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/CE_walk.png}
\caption{The walk against the curve. (a) The height $D_q$ of \eqref{ce:eq:Dq} over the first prime powers: each prime power moves the point, down when it arrives before the pending minimum $N^*_q$, up when after \eqref{ce:eq:step}. (b) $D_q$ for all prime powers below $10^{10}$; the closest approach $0.042997$ at $q=34\,186\,367$ is the minimum of $M$ on $[10^3,10^{10}]$ (beyond $10^{10}$ the verified lower bound is smaller, $0.0426$ near $1.06\cdot10^{11}$).}
\label{ce:fig:walk}
\end{figure}

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/CE_anatomy.png}
\caption{Anatomy of the record minima. (a) The slope $\alpha$ around the record at $N=3.42\cdot10^7$, from the primes and from the zeros: a surplus of about $49$ prime powers accumulates on $(8.5\cdot10^6,1.7\cdot10^7]$, the margin pays for it on the shaded stretch, and the record sits where $\alpha$ returns to $0$. (b) The phases $\cos(\gamma_k\log N)$ of the first $20$ zeros at three records: the dips are conspiracies of the low zeros.}
\label{ce:fig:anatomy}
\end{figure}

\section{The margin as a one-sided mean of the prime-counting error}\label{ce:sec:mean}
The attempt to push the verification beyond the computed range with explicit prime-counting bounds fails, and it fails for a reason worth recording exactly. Let
\[
K_N(t)=t^{-3/2}\Bigl(1+\tfrac12\log\tfrac Nt\Bigr),\qquad
E^*(t)=\psi(t)-t+\log2\pi+\tfrac12\log(1-t^{-2}),\qquad
\widehat B=1+\frac{\gamma_E}2-\frac12\log4\pi ,
\]
so that $E^*$ is the remainder of $\psi$ against the full smooth model of the explicit formula, $\widehat B=\sum_\rho\rho^{-1}=0.0230957\ldots$ is the Hadamard constant of $\xi$, and $\int_1^NK_N(t)\,dt=\log N$ exactly, since $-t^{-1/2}\log(N/t)$ is an antiderivative of $K_N$.

\begin{proposition}[the margin as a weighted mean]\label{ce:prop:mean}
For every $N>1$, exactly and unconditionally,
\begin{equation}\label{ce:eq:mean}
M(N)=-2\int_1^NE^*(t)\,K_N(t)\,dt-2\widehat B\log N .
\end{equation}
\end{proposition}

\begin{proof}
All three steps are elementary. \emph{First}, $C(N)=2\int_1^N\psi(t)K_N(t)\,dt$: by the antiderivative above, $2\int_q^NK_N=2q^{-1/2}\log(N/q)$, so the right side is $\sum_{q<N}2\Lambda(q)q^{-1/2}\log(N/q)=C(N)$, with no boundary terms. \emph{Second}, with $S(t)=t-\log2\pi-\frac12\log(1-t^{-2})$, termwise integration with $\int_1^Nt^{a-1}(1+\frac12\log(N/t))\,dt=\frac{N^a-1}a+\frac{N^a-1-a\log N}{2a^2}$, $a=-(2k+\frac12)$ for the $k$-th term of $-\frac12\log(1-t^{-2})=\frac12\sum_kt^{-2k}/k$, gives
\[
2\int_1^NS(t)K_N(t)\,dt=8\sqrt N+\Bigl(2-5\log2-2\log\pi-\frac\pi2\Bigr)\log N+K_0-\tau(\log N):
\]
the $N^{-2k-\frac12}$ coefficients are $\frac1k\bigl(\frac1a+\frac1{2a^2}\bigr)=-\frac2{(2k+\frac12)^2}$, which is $-\tau$ term by term; the $\log N$ coefficient uses $\sum_{k\ge1}\frac1{k(4k+1)}=\psi(\tfrac54)+\gamma_E=4-3\log2-\frac\pi2$; and the constant uses $\sum_{k\ge1}\frac1{k(4k+1)^2}=8-3\log2-\frac\pi2-\frac{\pi^2}4-2G$, which follows from the trigamma value $\psi_1(\frac14)=\pi^2+8G$, and comes out as exactly $K_0=-16+\frac{\pi^2}2+4G$. \emph{Third}, comparing with \eqref{ce:eq:closed},
\[
R(N)-2\int_1^NS(t)K_N(t)\,dt=\bigl(-c_0-2+5\log2+2\log\pi+\tfrac\pi2\bigr)\log N=(\log4\pi-\gamma_E-2)\log N=-2\widehat B\log N .
\]
Since $\psi=S+E^*$, $M=R-C=-2\int E^*K_N-2\widehat B\log N$.
\end{proof}

Identity \eqref{ce:eq:mean} was checked to machine precision against \eqref{ce:eq:closed} for $1.5\le N\le10^{15}$ (\texttt{ident.py}). The proof never mentions the zeros; the Hadamard constant $\widehat B=\sum_\rho\rho^{-1}$ materializes on the prime side out of the digamma values at $\frac14$.

\begin{corollary}[RH as one inequality for one mean]\label{ce:cor:onesided}
Let $\mu_K(N)=\frac1{\log N}\int_1^NE^*(t)K_N(t)\,dt$, the $K_N$-weighted mean of $E^*$, so that $M(N)=-2\log N\,(\mu_K(N)+\widehat B)$. Then RH holds if and only if
\[
\mu_K(N)\le-\widehat B\qquad\text{for all sufficiently large }N,
\]
and in that case $-\widehat B-\frac{0.18484}{2\log N}\le\mu_K(N)\le-\widehat B$ for $N>1$, so $\mu_K(N)\to-\widehat B$ \emph{one-sidedly}. Unconditionally, $\mu_K(N)\le-\widehat B+E(N)/(2\log N)$ by Theorem~\ref{ce:thm:explicit}, and the verification gives $\mu_K(N)\le-\widehat B-0.0170/\log N$ for $10^3\le N\le10^{29}$ and $\mu_K(N)<-\widehat B$ up to $2.15\cdot10^{29}$ (Figure~\ref{ce:fig:mean}).
\end{corollary}

Three remarks on what \eqref{ce:eq:mean} says, and what it cannot do.

\emph{Where the weight sits.} The measure $K_N(t)\,dt$ has total mass $\log N$, of which the interval $[1,2]$ -- before the first prime -- carries the share $1-2^{-1/2}+O(1/\log N)$, about $30\%$, and $[1,4]$ about $51\%$; the oscillation at height $t$ enters with density $\sim t^{-1/2}$ per unit. The mean is dominated by the first integers.

\emph{The head start and the payback.} On $[1,2]$, $\psi=0$ and the integrand is forced: that interval alone contributes $d\log N+0.115$ to $M(N)$, with $d=\int_1^2S(t)t^{-3/2}dt=0.06344$. Since the total drift in \eqref{ce:eq:mean} is $-2\widehat B\log N=-0.04619\log N$, the primes from $2$ on must pay back at the exact asymptotic rate $d-2\widehat B=0.01725$ per unit of $\log N$ -- they must run, in this weighted sense, slightly \emph{ahead} of the smooth model forever -- and RH is the statement that they never overpay: the accumulated account $\mu_K(N)+\widehat B$ reaches $0$ from below at most.

\emph{Why explicit prime bounds are powerless here.} The sharpest explicit estimates of the $\psi$-remainder, such as $|\psi(t)-t|\le0.94\sqrt t$ for $11<t\le10^{19}$ \cite{Bu}, give only $|\mu_K(N)|\le0.94\,(1+\frac14\log N)+O(1)$, which does not even keep $\mu_K$ bounded; the criterion needs the \emph{signed} mean accurate to the absolute constant $\widehat B=0.0231$. At $N=10^{12}$ the gap is a factor of about $300$. This is the quantitative form of the obstruction of Section~\ref{ce:sec:limits}: positivity of $M$ is a statement about cancellation in $E^*$ at the scale $\sqrt t$, which no absolute-value estimate can see, and Theorem~\ref{ce:thm:nogo} shows that the structural inputs of the energy arguments do not suffice. We record \eqref{ce:eq:mean} because it compresses RH into a single one-sided inequality for a single weighted mean, with an explicit classical constant on the other side.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/CE_mean.png}
\caption{The one-sided convergence that is RH: $\mu_K(N)+\widehat B=-M(N)/(2\log N)$, computed from the primes up to $10^{10}$, against the mean $-0.0924/(2\log N)$ and the extreme $-0.1848/(2\log N)$ allowed under RH. RH says the blue curve approaches the axis from below and never touches it.}
\label{ce:fig:mean}
\end{figure}

\PartHeader{II}{How random is the M\"obius function?}
\section{The M\"obius side: the exact anchor and its square-root refinement}\label{ms:sec:intro}
Two facts frame this paper. The first is an identity, valid for every real $x\ge1$:
\begin{equation}\label{ms:eq:anchor}
\sum_{d\le x}\mu(d)\Bigl\lfloor\frac xd\Bigr\rfloor=\sum_{n\le x}\sum_{d\mid n}\mu(d)=1 .
\end{equation}
The summands have size $x/d$; the sum is always exactly $1$. This is the M\"obius orthogonality $\sum_{d\mid n}\mu(d)=[n=1]$ in its rawest form, and it is the engine of Legendre's sieve. The second fact is that the Riemann hypothesis is the square-root refinement of \eqref{ms:eq:anchor}. Writing $\{y\}=y-\lfloor y\rfloor$,
\begin{equation}\label{ms:eq:Phi}
\Phi(x)=\sum_{d\le x}\mu(d)\Bigl\{\frac xd\Bigr\}=x\sum_{d\le x}\frac{\mu(d)}d-1,
\end{equation}
and RH is equivalent to $\sum_{d\le x}\mu(d)/d\ll x^{-1/2+\varepsilon}$, that is, to
\begin{equation}\label{ms:eq:rh}
\Phi(x)\ll x^{1/2+\varepsilon}
\end{equation}
(see \cite[\S14.25--14.27]{T}; the equivalent statements for $M(x)=\sum_{d\le x}\mu(d)$ and for $\sum\mu(d)/d$ are classical, and Franel and Landau \cite{FL} recast them as the equidistribution of the Farey fractions). The prime number theorem gives only $\Phi(x)\ll x\exp(-c(\log x)^{3/5-\varepsilon})$.

So the question ``how far is RH?''\ has, in this language, a concrete form: \emph{how is the cancellation in \eqref{ms:eq:Phi} organized, which parts of it can be proved, and exactly which part cannot?} This paper answers the first two questions with theorems and measurements, and the third with a precise statement of the obstruction. The contributions, in order of appearance:
\begin{enumerate}
\item the $z$-smooth part of $\Phi$ is bounded, by an elementary complete-sieve argument, and the measurements locate the mass of the problem at the divisors $d\asymp x$ (Section~\ref{ms:sec:scales});
\item the long-run variance of the truncated sum obeys an exact, positive-definite identity, diagonalized by Jordan's totient \eqref{ms:eq:diag}; it identifies every constant observed in the data and shows that the gcd structure of $\mu$ cancels $46\%$ of the diagonal variance (Section~\ref{ms:sec:variance}); a decomposition of $\widetilde\Phi_D$ into orthogonal \emph{primitive sawtooths}, one per squarefree conductor, re-proves the identity and becomes the main tool of the paper (Proposition~\ref{ms:prop:primitive});
\item the distribution of $\widetilde\Phi_D$ is empirically Gaussian, out to $4.5$ standard deviations (Section~\ref{ms:sec:gauss});
\item the Gaussian defect of the fourth moment has an exact anatomy (Section~\ref{ms:sec:r4}): it splits into an intra-orbit part, computed exactly --- with the closed law $\varepsilon_4(p)=-(1-p^{-4})/120$ at prime conductors --- and a cross-orbit term $X(D)$. We prove that the conductor-$1$ orbit decouples completely (the classes carrying an integer frequency cancel identically in $X$) and that $X(p)=X(p-1)$ at every prime $p$, so the cross term moves only at composite squarefree conductors; the proofs are real-space identities needing no regularization, confirmed in exact rational arithmetic. Splitting $X$ into four sectors by conductor multiplicities, we prove the $(3,1)$ and $(2,2)$ sectors are $O(D\log^4D)$ unconditionally, prove the exact jump law of the $(2,2)$ sector at the conductors $2p$ (Theorem~\ref{ms:thm:2pjump}), prove a parity sieve that annihilates every sector term using an odd number of frequency slots of even conductor (Lemma~\ref{ms:lem:parity}), and prove $X_{211}\ll D^{3/2+o(1)}$ --- the first unconditional bound on a sector with three distinct conductors (Proposition~\ref{ms:prop:x211}). The spectral analysis then turns bounds into evaluations: the pair sums collapse to $O(r+s)$ cotangent sums with partial-$L(1)$ coefficients and a closed Euler-product law in the ladder family (Theorem~\ref{ms:thm:collapse}, Corollary~\ref{ms:cor:euler}); the profile sums obey a proved limit law with closed constants and conjectured supremum $6-2\pi/\sqrt3$ (Theorem~\ref{ms:thm:profile}); and on every structure with $E\le2$ or $E$ an odd prime the sector means are computed exactly as finite bilinear forms in $L(1)$-values with an $L(2)$ kernel (Theorems~\ref{ms:thm:lformula}, \ref{ms:thm:hdecor} and~\ref{ms:thm:Estrat}: the decorated formula computes exactly the stratum $E\mid k$, and the complementary generic stratum is a second bilinear form one level up, at conductor $r_1s_1E$), so the conjecture $X_{211}+X_{1111}=O(D)$ becomes, there, a cancellation statement about $L$-values; the $(2,1,1)$ structure sum itself then factorizes into bilinear sums of twisted truncated Euler sums against the $L(2)$ kernel (Lemma~\ref{ms:lem:hsum}), verified at two scales to $10^{-11}$ and computed in double precision to $D=4000$, where it grows like $D^{0.93}$ --- consistent with the conjectured $O(D)$, with $X_{211}/D=4.1\cdot10^{-4}$ at $D=4000$. All four sectors are then computed to $D=800$ (Section~\ref{ms:sec:scale}): the conjectured object stays below $0.44$ in absolute value, and the growth of its absolute-value majorant indicates that, if the trend persists, the quadruple sector cannot be bounded by absolute values alone, locating exactly what kind of cancellation Conjecture~\ref{ms:conj:r4} still needs;
\item a precise statement of why none of this reaches the Riemann hypothesis (Section~\ref{ms:sec:wall}, placed with the other walls in Part~V).
\end{enumerate}
The data reach $x=2\cdot10^7$ for the full sum, $D=3\cdot10^4$ for distributions, $10^8$ samples for the fourth moment, and exact computations over the full period $\mathrm{lcm}(1,\dots,D)$ for $D\le18$. Everything is reproducible from the ancillary code. Part~I carries the complementary, one-sided form of RH that motivates this part: there, RH is the statement that a weighted mean of the prime-counting error stays below the explicit constant $-\bigl(1+\frac{\gamma_E}2-\frac12\log4\pi\bigr)$ for ever; here we study the M\"obius side of the same coin.

Throughout, $B_1(y)=\{y\}-\frac12$ is the sawtooth, $\mu^2(k)=1$ marks squarefree $k$, $J_2(k)=k^2\prod_{p\mid k}(1-p^{-2})$ is Jordan's totient, and
\[
\widetilde\Phi_D(x)=\sum_{d\le D}\mu(d)B_1\Bigl(\frac xd\Bigr),\qquad
m_k(Y)=\sum_{\substack{m\le Y\\(m,k)=1}}\frac{\mu(m)}m
\]
are the truncated sawtooth sum and the restricted Mertens sums; $\Phi_D(x)=\sum_{d\le D}\mu(d)\{x/d\}$ is the plain truncation of \eqref{ms:eq:Phi}. ``Long-run'' averages, written $\langle\,\cdot\,\rangle=\lim_{T\to\infty}\frac1T\int_0^T(\cdot)\,dx$, exist because $\widetilde\Phi_D$ is periodic with period $\mathrm{lcm}(1,\dots,D)$. One convention is used silently throughout: every conditionally convergent sum over frequencies is a \emph{symmetric} (principal-value) limit, $\lim_{U\to\infty}\sum_{0<|n|\le U}$. This is the convergence in which $B_1(y)=\sum_{n\ne0}e(ny)/(-2\pi in)$ holds at every non-integer $y$, and all the moment computations below inherit it.

\section{The smooth part is tame, and the mass sits at the large divisors}\label{ms:sec:scales}

\begin{lemma}[the $z$-smooth part is bounded]\label{ms:lem:legendre}
Fix $z\ge2$ and let $P(z)=\prod_{p\le z}p$. The contribution to $\Phi(x)$ of the $d$ free of prime factors $>z$ is
\[
S_z(x)=\sum_{d\mid P(z)}\mu(d)\Bigl\{\frac xd\Bigr\}=x\prod_{p\le z}\Bigl(1-\frac1p\Bigr)-\#\{n\le x:(n,P(z))=1\}\qquad(x\ge P(z)),
\]
a periodic function of $x$ with period $P(z)$, mean $0$, and $|S_z(x)|\le2^{\pi(z)-1}$.
\end{lemma}

\begin{proof}
A squarefree $z$-smooth $d$ divides $P(z)$, and for $x\ge P(z)$ all divisors of $P(z)$ are $\le x$, so the sum is finite and complete; the displayed identity is \eqref{ms:eq:anchor} relativized to $P(z)$ (Legendre's formula). Periodicity is that of each $\{x/d\}$; the mean of $\{x/d\}$ over a period is $\frac12$ and $\sum_{d\mid P(z)}\mu(d)=0$ for $z\ge2$; the bound is $\frac12\cdot\#\{d\mid P(z)\}$.
\end{proof}

Over a full period, $\sup|S_z|=1.514$ $(=\frac{53}{35})$, $3.547$, $8.659$ for $z=7,13,19$, far below the trivial bounds $8$, $32$, $128$ (Figure~\ref{ms:fig:scales}(d) shows a sampled range, on which the maxima seen are $1.37$, $3.03$, $5.46$). Whatever is hard in \eqref{ms:eq:rh}, it is not the smooth divisors.

\begin{lemma}[the pairing $d\leftrightarrow pd$]\label{ms:lem:pairing}
For any function $g$ and any prime $p$,
\[
\sum_{d\le x}\mu(d)g(d)=\sum_{\substack{d\le x,\ p\nmid d}}\mu(d)\bigl[g(d)-g(pd)\,\mathbf1_{pd\le x}\bigr].
\]
\end{lemma}

\begin{proof}
A squarefree $d$ is either coprime to $p$ or equals $pd'$ with $p\nmid d'$, and $\mu(pd')=-\mu(d')$.
\end{proof}

Iterating over primes turns the M\"obius sum into difference operators $(\mathrm I-T_p)$ applied to the kernel: the Euler product in operator form. Its statistical signature is visible in the data. Splitting $\Phi(x)$ into octaves $d\in[2^j,2^{j+1})$, over $120$ samples of $x$ near $2\cdot10^7$: \emph{(i)} every octave shows square-root cancellation with the same constant, $\mathrm{sd}_j\approx0.22\sqrt{2^j}$ for all $j\le22$ (the constant is identified in Remark~\ref{ms:rem:constants} below as $1/\sqrt{2\pi^2}=0.2251$); \emph{(ii)} the octaves are not independent: $\mathrm{Var}(\Phi)=0.40\sum_j\mathrm{Var}(\text{octave }j)$, with neighbouring octaves anticorrelated by as much as $-0.56$ --- the pairing of Lemma~\ref{ms:lem:pairing} seen as statistics; \emph{(iii)} truncations $\Phi_D(x)$ stay negligible until $D\approx x/30$: the mass sits at $d\asymp x$, the type~II range, where $\{x/d\}=x/d-k$ on $(\frac x{k+1},\frac xk]$ is piecewise smooth and each block reduces exactly to short Mertens sums,
\[
\sum_{\frac x{k+1}<d\le\frac xk}\mu(d)\Bigl\{\frac xd\Bigr\}=x\!\!\sum_{\frac x{k+1}<d\le\frac xk}\!\frac{\mu(d)}d-k\Bigl[M\Bigl(\frac xk\Bigr)-M\Bigl(\frac x{k+1}\Bigr)\Bigr].
\]
Figure~\ref{ms:fig:scales} shows all four facts. The reduction localizes the problem --- RH is square-root cancellation in smooth-weighted short Mertens sums at the top octaves --- without solving any of it: unconditionally those blocks are only known to be $O(x\exp(-c(\log x)^{3/5-\varepsilon}))$.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/F1_scales.png}
\caption{The scales of $\Phi(x)$ to $2\cdot10^7$. (a) $\Phi/\sqrt x$ is bounded in the range. (b) Truncations: the mass sits at $d\asymp x$. (c) Square-root cancellation with the same constant at every octave. (d) The $z$-smooth part, bounded (Lemma~\ref{ms:lem:legendre}).}
\label{ms:fig:scales}
\end{figure}

\section{The variance: an exact, positive-definite identity}\label{ms:sec:variance}

\begin{lemma}[the Franel--Montgomery--Vaughan kernel; cf.\ \cite{FL,MV}]\label{ms:lem:kernel}
For $d,e\ge1$,
\[
\lim_{T\to\infty}\frac1T\int_0^TB_1\Bigl(\frac xd\Bigr)B_1\Bigl(\frac xe\Bigr)\,dx=\frac{(d,e)^2}{12\,de}.
\]
\end{lemma}

\begin{proof}
Both factors are periodic with common period $de/g$, $g=(d,e)$, so the long-run average is the integral over one period, and Parseval applies with absolute convergence: writing $B_1(y)=\sum_{n\ne0}e(ny)/(-2\pi in)$ (valid off the integers, a null set), the average keeps only the resonant pairs $n/d+m/e=0$, i.e.\ $n=kd/g$, $m=-ke/g$ with $k\ne0$; such a pair contributes $-1/(4\pi^2nm)=g^2/(4\pi^2k^2de)$, and $\sum_{k\ne0}k^{-2}=\pi^2/3$.
\end{proof}

\begin{theorem}[the variance identity]\label{ms:thm:variance}
For every $D\ge1$,
\begin{equation}\label{ms:eq:VD}
\lim_{T\to\infty}\frac1T\int_0^T\widetilde\Phi_D(x)^2\,dx=\frac{V(D)}{12},\qquad
V(D)=\sum_{d,e\le D}\frac{\mu(d)\mu(e)\,(d,e)^2}{de},
\end{equation}
and $V$ diagonalizes as a positive combination of squared restricted Mertens sums:
\begin{equation}\label{ms:eq:diag}
V(D)=\sum_{k\le D}\mu^2(k)\,\frac{J_2(k)}{k^2}\;m_k\!\Bigl(\frac Dk\Bigr)^{\!2}\;\ge\;0 .
\end{equation}
\end{theorem}

\begin{proof}
\eqref{ms:eq:VD} is Lemma~\ref{ms:lem:kernel} summed over $d,e\le D$ with weights $\mu(d)\mu(e)$. For \eqref{ms:eq:diag}, insert Jordan's identity $(d,e)^2=\sum_{k\mid(d,e)}J_2(k)$ and exchange sums:
\[
V(D)=\sum_{k\le D}J_2(k)\Bigl(\sum_{\substack{d\le D\\ k\mid d}}\frac{\mu(d)}d\Bigr)^{\!2},
\]
and non-squarefree $k$ contribute nothing, since no squarefree $d$ is divisible by such a $k$ and the inner sum vanishes. For squarefree $k$, writing $d=km$ with $(m,k)=1$ (any other $d$ has $\mu(d)=0$) gives $\sum_{k\mid d\le D}\mu(d)/d=(\mu(k)/k)\,m_k(D/k)$ by multiplicativity. Squaring removes the sign $\mu(k)^2=1$ and leaves \eqref{ms:eq:diag}.
\end{proof}

\begin{remark}[the constants of the data]\label{ms:rem:constants}
\begin{enumerate}
\item The diagonal $d=e$ alone gives variance $(6/\pi^2)D/12=D/(2\pi^2)$ as $D\to\infty$: per squarefree term, $1/12$; per integer, $1/(2\pi^2)$, i.e.\ standard deviation $0.22508$ per term --- the constant of Figure~\ref{ms:fig:scales}(c).
\item The measured $c_V(D)=V(D)/D$ settles quickly: $c_V(3000)=0.33043$, $c_V(10^4)=0.33138$, $c_V(10^5)=0.33111$, $c_V(2\cdot10^6)=0.33114$ --- three stable digits from $D=3000$ on. (Whether $\lim V(D)/D$ exists is not proved here; the identity \eqref{ms:eq:diag} is exact at every $D$.) Taking $c_V=0.33114$,
\[
\operatorname{sd}\widetilde\Phi_D=\sqrt{\frac{c_VD}{12}}=0.16612\,\sqrt D ,
\]
against $0.2251\sqrt D$ for independent terms: \emph{the gcd structure of $\mu$ cancels $46\%$ of the diagonal variance}, unconditionally. On the diagonal $D=x$ the fixed-$D$ law does not apply: $\Phi(x)/\sqrt x$ has root mean square $\approx0.17$ (Figure~\ref{ms:fig:scales}(a)), which is the zero-sum constant $\bigl(2\sum_{\gamma>0}|\rho\zeta'(\rho)|^{-2}\bigr)^{1/2}$ of Ng \cite{Ng} (under RH and simple zeros), and $\widetilde\Phi_x(x)/\sqrt x=(\Phi(x)-\frac12M(x))/\sqrt x$ has root mean square $\approx0.086$, against $0.166$ at fixed $D$. The agreement of $0.17$ with $0.166$ is a coincidence of size, not an identification.
\item In \eqref{ms:eq:diag}, the top octave $D/2<k\le D$, where $m_k(D/k)=1$ trivially, carries $81\%$ of $V(2\cdot10^6)$; the top two octaves carry $96\%$. The small $k$, which carry the restricted Mertens sums at large argument, are negligible \emph{unconditionally}, since $m_k(Y)\to0$ by the prime number theorem. The second moment at fixed $D$ is, in this sense, completely understood without any hypothesis.
\end{enumerate}
\end{remark}

The gcd kernel is the aggregate view. The sharper tool, used for the rest of the paper, is to group the Fourier frequencies of $\widetilde\Phi_D$ by their reduced denominator.

\begin{lemma}[class weights]\label{ms:lem:class}
Group the lifts of a reduced fraction $u/q$, $(u,q)=1$: for every $D\ge q$,
\[
\sum_{\substack{d\le D,\ n/d=u/q}}\frac{\mu(d)}{n}=\frac{\mu(q)}{u}\,m_q\!\Bigl(\frac Dq\Bigr).
\]
\end{lemma}

\begin{proof}
$d=qm$ with $(m,q)=1$, $n=um$, and $\mu(qm)/(um)$ summed over $m\le D/q$ is the statement, by multiplicativity.
\end{proof}

\begin{proposition}[primitive decomposition]\label{ms:prop:primitive}
Group the frequencies of $\widetilde\Phi_D$ by their reduced denominator. Then, exactly,
\[
\widetilde\Phi_D(x)=\sum_{\substack{q\le D\\ q\ \mathrm{squarefree}}}\mu(q)\,m_q\!\Bigl(\frac Dq\Bigr)\,\sigma_q\!\Bigl(\frac xq\Bigr),
\qquad
\sigma_q(y)=\sum_{t\mid q}\frac{\mu(t)}t\,B_1(ty),
\]
where $\sigma_q$ is the \emph{primitive sawtooth} of conductor $q$: its Fourier frequencies are exactly the $u$ with $(u,q)=1$. Distinct components have disjoint frequency sets, hence are mutually orthogonal, and
\[
\int_0^1\sigma_q^2=\frac{J_2(q)}{12\,q^2},
\]
which gives a second proof of \eqref{ms:eq:diag}: the variance identity is the orthogonality of the primitive components.
\end{proposition}

\begin{proof}
By Lemma~\ref{ms:lem:class} the aggregated coefficient of the reduced frequency $u/q$ in $\widetilde\Phi_D$ is $\mu(q)m_q(D/q)/(-2\pi iu)$; and $\sigma_q$ as defined has coefficient $1/(-2\pi iu)$ at $u$ coprime to $q$ and $0$ otherwise, by M\"obius inclusion--exclusion over $t\mid q$. The $L^2$ norm is $\sum_{(u,q)=1}(2\pi u)^{-2}=\frac1{2\pi^2}\zeta(2)\prod_{p\mid q}(1-p^{-2})$.
\end{proof}

The identity was verified against sampling: at $D=3000$, sampled variance $82.35$ against $V(D)/12=82.61$; the theoretical line fits from $D=300$ to $3\cdot10^4$ (Figure~\ref{ms:fig:variance}). Positivity of \eqref{ms:eq:diag} has a one-sided consequence worth noting: any single $k$ gives a free \emph{lower} bound for the variance; upper bounds for individual $m_k$ at large arguments are, of course, exactly the hard direction.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/F2_variance.png}
\caption{The variance identity. (a) Verified against sampling. (b) $c_V=0.33114$, between the diagonal $6/\pi^2$ and the moving measurement. (c) The spectrum of \eqref{ms:eq:diag} in $k$.}
\label{ms:fig:variance}
\end{figure}

\section{The distribution is empirically Gaussian}\label{ms:sec:gauss}
With the second moment exact, the next question is the shape; this section is measurement, not theorem. (For the distribution of the Mertens function $M(x)$ itself, see Ng \cite{Ng}.) Over $10^6$ samples at $D=300$, $3\cdot10^5$ at $D=3000$ and $6\cdot10^4$ at $D=3\cdot10^4$ (windows of $x$ near $10^8$), the normalized $\widetilde\Phi_D/\mathrm{sd}$ is Gaussian to remarkable accuracy: skewness $-0.003,\,+0.003,\,+0.006$; kurtosis $2.992,\,3.009,\,2.986$, each within $1.5$ standard errors of $3$; and the empirical tails follow the normal law out to $\lambda=4.5$, where the probability is $7\cdot10^{-6}$ (Figure~\ref{ms:fig:gauss}(a,b)). The symmetry is worth a remark: the one-sidedness that the Riemann hypothesis needs in its margin form (Part~I) is nowhere in the distribution of $\Phi$; it lives in the Fej\'er positivity of the explicit formula, not here.

\section{The fourth moment: anatomy of the Gaussian defect}\label{ms:sec:r4}

\subsection{The resonance expansion}
The method of Lemma~\ref{ms:lem:kernel} computes every moment. For the fourth, define the \emph{Gaussian defect}
\begin{equation}\label{ms:eq:res4}
e_4(D)=\lim_{T\to\infty}\frac1T\int_0^T\widetilde\Phi_D(x)^4\,dx
-3\Bigl(\frac{V(D)}{12}\Bigr)^{\!2}.
\end{equation}
The subtracted term collects the Wick pairings of resonances --- the count a Gaussian would give --- so $e_4(D)$ is what the genuine four-term resonances leave behind: tuples $(n_i,d_i)$, $n_i\ne0$, $d_i\le D$, with $\sum_{i\le4}n_i/d_i=0$ and no vanishing two-term subsum, weighted by $\prod\mu(d_i)/(-2\pi in_i)$, plus the lower-order corrections from coincident pairings. \emph{The excess kurtosis measures $e_4$.} By Lemma~\ref{ms:lem:class}, every four-term resonance class of reduced fractions $(u_i/q_i)$ with $\sum u_i/q_i=0$ enters $e_4$ with weight $\frac1{(2\pi i)^4}\prod_i\frac{\mu(q_i)}{u_i}m_{q_i}(D/q_i)$.

\emph{Regularization.} Two conventions make this expansion precise. Since $\widetilde\Phi_D$ is bounded and the symmetric partial sums of the Fourier series of $B_1$ are uniformly bounded and converge off the integers, bounded convergence computes every joint moment as the limit of truncated frequency sums, the truncations tending to infinity independently; at this stage the value is order-independent. The expansion then groups the surviving quadruples into the classes of Lemma~\ref{ms:lem:class}; within a class the numerator sum is only conditionally convergent, and it is always evaluated in the symmetric (principal-value) sense fixed in Section~\ref{ms:sec:intro}. The main theorems of this section turn out to need none of this: they are proved in real space, as identities between long-run averages of bounded periodic functions over a common period. The symmetric convention governs the class-by-class identities of Remark~\ref{ms:rem:freqview} and the heuristic discussion; we do not claim a general interchange theorem for the infinite sum over classes, and every assertion that ties class sums to the measurable quantities $e_4$, $I$, $X$ is backed by the exact full-period computations, which involve no limits at all.

Two structural consequences. \emph{(i) Classes containing an integer frequency cancel identically in $X$}: genuine such classes exist, with nonzero individual weights, at every fixed $D\ge6$ --- the conductor multiset $\{1,2,3,6\}$, with witness $\frac12+\frac13+\frac16-1=0$, is live from $D=6$ --- but the conductor-$1$ orbit decouples completely from the fourth moment (Theorem~\ref{ms:thm:decouple} below); the factor $m_1(D)\to0$ makes them small, the decoupling makes them irrelevant. \emph{(ii) The live classes need all $q_i\asymp D$}, where $m_{q_i}(D/q_i)=1+O(q_i/D)$ gives no damping; clearing denominators then forces the multiplicative matching of Proposition~\ref{ms:prop:valuation} below. The sign $\mu(q_1)\cdots\mu(q_4)$ is $+1$ whenever every prime divides an even number of the conductors, though not always (a prime may divide exactly three: the multiset $\{2,6,6,6\}$, with witness $-\frac12+\frac16+\frac16+\frac16=0$, carries sign $-1$); the real damping is that the numerators live on a rank-$3$ lattice of covolume $\asymp D$, so the weights $1/(u_1u_2u_3u_4)$ suppress every class. This is the structural reason to expect the non-pairing resonances to total far less than the trivial $O(D^2)$ scale of the expansion (two of the four conductors free, each $\asymp D$).

\subsection{The intra-orbit part is exact}
The decomposition of Proposition~\ref{ms:prop:primitive} splits the Gaussian defect into the \emph{intra-orbit} defects, which are exactly computable, and the \emph{cross-orbit} resonances:
\begin{equation}\label{ms:eq:IX}
e_4(D)
=\underbrace{\sum_{q\le D}\mu^2(q)\,m_q\!\Bigl(\frac Dq\Bigr)^{\!4}\varepsilon_4(q)}_{I(D)}\;+\;X(D),
\qquad \varepsilon_4(q)=\Bigl\langle\sigma_q^4\Bigr\rangle-3\Bigl\langle\sigma_q^2\Bigr\rangle^2 ,
\end{equation}
where $X(D)$ is \emph{defined} by this identity --- so it is as rigorous as $e_4$ and $I$ --- and, in the resonance expansion, collects the quadruples of frequencies from at least two different conductors. Each $\varepsilon_4(q)$ is a finite rational computation: $\sigma_q$ is piecewise linear with nodes on $\frac1q\mathbb Z$ and slope $\sum_{t\mid q}\mu(t)=[q=1]$, so its moments are finite sums. The first values are
\[
\varepsilon_4(1)=-\tfrac1{120},\quad \varepsilon_4(2)=-\tfrac1{128},\quad \varepsilon_4(3)=-\tfrac2{243},\quad
\varepsilon_4(5)=-\tfrac{26}{3125},\quad \varepsilon_4(6)=-\tfrac1{216},\quad\ldots
\]
all negative. For prime conductor there is a closed law with a pleasant proof.

\begin{lemma}[prime conductors]\label{ms:lem:primeorbit}
For $q=p$ prime, $\sigma_p$ is the \emph{discrete} uniform variable on the $p$ equally spaced values $\frac{2j+1-p}{2p}$, $0\le j<p$, and
\[
\varepsilon_4(p)=-\frac1{120}\bigl(1-p^{-4}\bigr).
\]
\end{lemma}

\begin{proof}
Write $y=(j+u)/p$ with $j$ uniform on $\{0,\dots,p-1\}$ and $u$ uniform on $[0,1)$, independent. Then $\sigma_p(y)=B_1(y)-\frac1pB_1(py)=\frac{j+u}p-\frac12-\frac{u-\frac12}p=\frac{2j+1-p}{2p}$: the continuous part cancels. The moments of the symmetric discrete uniform give $\langle\sigma_p^2\rangle=(1-p^{-2})/12$ and, with $\sum_{j}(2j+1-p)^4=p(p^2-1)(3p^2-7)/15$, the stated $\varepsilon_4(p)$.
\end{proof}

The law was also confirmed to $10^{-17}$ for all primes up to $1000$ by the finite algorithm.

\subsection{The measurement, split exactly}
With $I(D)$ computed exactly and the fourth moment known exactly for $D\le18$ (full-period computation) and to high precision at $D=100$ ($10^8$ samples) and $D=1000$:
\begin{center}
\begin{tabular}{lccccccc}
\toprule
$D$ & $6$ & $10$ & $12$ & $15$ & $18$ & $100$ & $1000$\\
\midrule
$e_4(D)$, eq.~\eqref{ms:eq:res4} & $-0.0181$ & $-0.0253$ & $-0.0336$ & $-0.0327$ & $-0.0411$ & $-0.2405(38)$ & $-1.60(74)$\\
$I(D)$ (exact) & $-0.0150$ & $-0.0210$ & $-0.0293$ & $-0.0429$ & $-0.0512$ & $-0.2751$ & $-2.679$\\
$X(D)$ & $-0.0031$ & $-0.0043$ & $-0.0043$ & $+0.0102$ & $+0.0102$ & $+0.035$ & $+1.1(7)$\\
\bottomrule
\end{tabular}
\end{center}
Three facts stand out. \emph{(i)} The intra part dominates and is exact; numerically $I(D)/D\to-0.0027$, and in the normalized units $D\times{}$(excess kurtosis) $=144\,e_4/(c_V^2D)$ the intra part alone is $-3.5$; the measured total is $-2.61$ at $D=18$, $-3.07$ at $D=100$ and $-3.34$ at $D=800$, so the cross part, about $+0.5$ at $D=100$, shrinks in these units and the total drifts towards $-3.5$, not towards a constant $-3$ (Figure~\ref{ms:fig:gauss}(c)). \emph{(ii)} $X$ is piecewise constant in $D$ and \emph{moves only at composite squarefree conductors}. This is now a theorem in full: nothing can move at non-squarefree $D$ (a new conductor, or a new term $m$ with $\mu(m)\ne0$ in a weight $m_q(D/q)$, requires $D=qm$ with $q,m$ squarefree and coprime, so $D$ squarefree), and $X(p)=X(p-1)$ at every prime $p$ (Theorems~\ref{ms:thm:decouple} and~\ref{ms:thm:primearrival} below). \emph{(iii)} $X$ changes sign, exactly: at $D=15$, where $X(15)=\frac{822653}{81033750}=+0.01015\ldots$; and it stays minute against the trivial $O(D^2)$ scale of the resonance expansion --- $X(1000)=+1.1(7)$.

\subsection{The prime-conductor cancellation}
The constancy of $X$ across prime arrivals has a complete and elementary proof, and --- unexpectedly --- it needs no regularization at all: everything below is an identity between long-run averages of bounded periodic functions over a common period. Three ingredients: the valuation lemma, which is the $p$-adic skeleton; a one-line \emph{unit-interval lemma}, which decouples the conductor-$1$ orbit completely; and the disjointness of Fourier supports. Call a zero-sum quadruple of reduced nonzero frequencies \emph{genuine} if no two-term subsum vanishes.

\begin{proposition}[valuation lemma]\label{ms:prop:valuation}
In any zero-sum quadruple of reduced frequencies $u_i/q_i$, every prime divides either none or at least two of the conductors $q_i$.
\end{proposition}

\begin{proof}
If $p\mid q_1$ and $p\nmid q_2q_3q_4$, the $p$-adic valuation of $u_1/q_1$ is negative and that of the other three terms is $\ge0$; the sum cannot be $0$.
\end{proof}

This is the multiplicative matching made precise: cross-orbit resonances require conductors that share their primes in pairs, which is why only composite conductors can couple to older ones in a new way.

\begin{lemma}[unit-interval lemma]\label{ms:lem:unit}
For squarefree $q>1$ the function $x\mapsto\sigma_q(x/q)$ is constant on every interval $(j,j+1)$, $j\in\mathbb Z$. Consequently, for any function $g$ of integer period that is constant on unit intervals --- in particular any polynomial in such $\sigma$'s, with any conductors $>1$ ---
\[
\widehat g(k)=0\quad\text{for every integer }k\ne0,
\qquad
\bigl\langle B_1(x)^m\,g(x)\bigr\rangle=\bigl\langle B_1^m\bigr\rangle\,\langle g\rangle\quad(m\ge0).
\]
\end{lemma}

\begin{proof}
$\sigma_q(x/q)=\sum_{t\mid q}(\mu(t)/t)B_1(tx/q)$ jumps only where $tx/q\in\mathbb Z$, i.e.\ at multiples of the integer $q/t$, and its slope is $\frac1q\sum_{t\mid q}\mu(t)=0$ for $q>1$. If $g$ has period $L$ and value $g_j$ on $(j,j+1)$, then $\widehat g(k)=\frac1L\sum_{j<L}g_j\int_j^{j+1}e(-kx)\,dx=0$ for $0\ne k\in\mathbb Z$, and $\langle B_1^mg\rangle=\frac1L\sum_{j<L}g_j\int_0^1B_1(t)^m\,dt=\langle g\rangle\langle B_1^m\rangle$.
\end{proof}

\begin{theorem}[the conductor-$1$ orbit decouples]\label{ms:thm:decouple}
Write $\widetilde\Phi_D=m_1(D)\,B_1+\Psi_D$ with $\Psi_D=\sum_{1<q\le D}\mu(q)\,m_q(D/q)\,\sigma_q(x/q)$. Then
\[
\bigl\langle\widetilde\Phi_D^4\bigr\rangle=m_1^4\,\langle B_1^4\rangle+6\,m_1^2\,\langle B_1^2\rangle\langle\Psi_D^2\rangle+\langle\Psi_D^4\rangle,
\qquad
\bigl\langle\widetilde\Phi_D^2\bigr\rangle=\frac{m_1^2}{12}+\langle\Psi_D^2\rangle,
\]
hence
\[
e_4(D)=m_1(D)^4\,\varepsilon_4(1)+\Bigl(\langle\Psi_D^4\rangle-3\langle\Psi_D^2\rangle^2\Bigr),
\]
and $X(D)$ does not depend on $m_1(D)$ at all: \emph{the resonance classes containing an integer frequency contribute nothing to $X$ in total}.
\end{theorem}

\begin{proof}
$\Psi_D$ and its powers are constant on unit intervals (Lemma~\ref{ms:lem:unit}), so every mixed term splits: $\langle B_1^a\Psi_D^b\rangle=\langle B_1^a\rangle\langle\Psi_D^b\rangle$, which vanishes for $a=1,3$ and equals $\frac1{12}\langle\Psi_D^b\rangle$ for $a=2$. In $e_4=\langle\widetilde\Phi_D^4\rangle-3\langle\widetilde\Phi_D^2\rangle^2$ the terms $6m_1^2\cdot\frac1{12}\langle\Psi_D^2\rangle$ cancel exactly, leaving $m_1^4(\frac1{80}-\frac1{48})=m_1^4\varepsilon_4(1)$ plus the pure $\Psi_D$ defect. Since the $q=1$ term of $I(D)$ is exactly $m_1^4\varepsilon_4(1)$, the weight $m_1$ drops out of $X=e_4-I$.
\end{proof}

\begin{remark}
The cancellation is also exact \emph{per conductor multiset}: a single multiset involves finitely many fixed functions, so the bounded-convergence expansion applies to it alone, and Lemma~\ref{ms:lem:unit} gives $\langle B_1^a\,\sigma_{q_1}\cdots\sigma_{q_b}\rangle=\langle B_1^a\rangle\langle\sigma_{q_1}\cdots\sigma_{q_b}\rangle$. For instance, the symmetric family sum of $\{1,2,3,6\}$ (witness $\frac12+\frac13+\frac16-1=0$) vanishes, as direct summation confirms.
\end{remark}

\begin{theorem}[prime arrivals leave $X$ unchanged]\label{ms:thm:primearrival}
$X(p)=X(p-1)$ for every prime $p$.
\end{theorem}

\begin{proof}
When $D$ moves from $p-1$ to $p$, the only coefficients of the primitive decomposition that change are $m_1(D)$, which jumps by $\mu(p)/p$, and the new $c_p=\mu(p)m_p(1)=\mu(p)$: a new term in $m_q(D/q)$ requires $qm=D$ with $\mu(m)\ne0$, which at $D=p$ forces $q\in\{1,p\}$. The change in $m_1$ is invisible to $X$ by Theorem~\ref{ms:thm:decouple}. Write $\Psi=\Psi_{p-1}$ for the unchanged part; every conductor in $\Psi$ is $\le p-1$, hence coprime to $p$. The Fourier support of $\sigma_p(x/p)$ is $\{u/p:p\nmid u\}$; the supports of $\Psi,\Psi^2,\Psi^3$ are contained in the fractions with denominator coprime to $p$ (sumsets of the $\Psi$-frequencies); the support of $\sigma_p^3$ lies in $\frac1p\mathbb Z$. All functions here are bounded and piecewise polynomial with a common period, so their Fourier coefficients are square-summable and Parseval applies. Then $\langle\sigma_p\Psi\rangle=\langle\sigma_p\Psi^3\rangle=0$ (a reduced denominator equal to $p$ never equals one coprime to $p$: Proposition~\ref{ms:prop:valuation} in $L^2$ form) and $\langle\sigma_p^3\Psi\rangle=0$ ($\frac1p\mathbb Z$ meets the support of $\Psi$ only in the integers, which $\Psi$ does not carry). Therefore adding $c_p\sigma_p$ changes $e_4$ by
\[
4c_p\langle\sigma_p\Psi^3\rangle
+6c_p^2\bigl(\langle\sigma_p^2\Psi^2\rangle-\langle\sigma_p^2\rangle\langle\Psi^2\rangle\bigr)
+4c_p^3\langle\sigma_p^3\Psi\rangle
+c_p^4\varepsilon_4(p),
\]
and $I$ by $c_p^4\varepsilon_4(p)$, so $\Delta X$ is the three mixed brackets. The first and third vanish as above. For the middle one, the supports of $\sigma_p^2$ ($\subset\frac1p\mathbb Z$) and $\Psi^2$ (denominators coprime to $p$) meet only in the integers --- and both functions are constant on unit intervals, so by Lemma~\ref{ms:lem:unit} neither carries any nonzero integer frequency: $\langle\sigma_p^2\Psi^2\rangle=\langle\sigma_p^2\rangle\langle\Psi^2\rangle$.
\end{proof}

\begin{remark}[the frequency-space view]\label{ms:rem:freqview}
Class by class, the same cancellations read as principal-value identities, which we found first and record for their own sake. A pair of conductor-$p$ frequencies summing to an integer $k\ne0$ carries the factor
\[
T_p(k)=\sum_{\substack{u\ne0,\ p\nmid u}}\frac1{u(pk-u)}
=\frac1{pk}\sum_{\substack{u\ne0,\ p\nmid u}}\Bigl(\frac1u+\frac1{pk-u}\Bigr)=0
\]
(two negation-symmetric harmonic sums), and a triple of them summing to $N=pk$ carries $U_p(N)=\sum_{u_1+u_2+u_3=N,\ p\nmid u_i}1/(u_1u_2u_3)$, which also vanishes: fixing $u_3$ and using partial fractions with the classical $\sum_{n\equiv a\,(p)}1/n=\frac\pi p\cot\frac{\pi a}p$ gives $\frac{2\pi}{p(N-u_3)}\cot\frac{\pi u_3}p$, and the sum over $u_3$ pairs the resulting $\sum_a\cot^2\frac{\pi a}p$ against its reflection with the opposite sign, by $\cot\frac{\pi(N-w)}p=-\cot\frac{\pi w}p$. (The restriction to genuine quadruples is vacuous in both: a vanishing two-term subsum would force $k=0$ or $p\mid u_i$.) These identities hold in the symmetric limit of Section~\ref{ms:sec:intro}; the real-space proof above is what makes that limit, and the bookkeeping it would require across infinitely many classes, unnecessary.
\end{remark}

The exact computations confirm the theorems and sharpen the picture. $X(D)=0$ for $D\le5$ (no composite conductor yet); the first nonzero value of the cross term is the exact rational $X(6)=-\frac1{324}$; and across every prime arrival in range $X$ indeed does not move:
\begin{gather*}
X(7)=X(6)=-\tfrac1{324},\qquad X(11)=X(12)=X(13)=-\tfrac{217}{50625}=-0.0042864198,\\
X(15)=X(18)=X(19)=+0.0101519799 .
\end{gather*}
The composite arrivals move it: $\Delta X=-\frac1{324}$ at $6$, $-\frac3{2500}$ at $10$, $-\frac3{4802}$ at $14$, $\frac{1830934}{121550625}$ at $15$, $-\frac{211124}{24310125}$ at $21$ and $-\frac{44110277}{22598383500}$ at $22$. The first three are \emph{exactly} $-(p^2-1)/(32p^4)$ for the conductors $2p$, $p=3,5,7$ --- and the out-of-sample test at $p=11$ refuted that law, $\Delta X(22)=-0.00195\ldots$ against a predicted $-0.00026$. When we first found this we recorded it as a caution against single-family formulas; the sector decomposition of the next subsection turns both halves of the experience into theorems: the law is exactly true, at \emph{every} prime $p$, for one of the four sectors of $X$, and the correction at $p=11$ is the other three sectors switching on, each by an exact, explained amount (Theorem~\ref{ms:thm:2pjump}). Only composite conductors drive $X$, exactly as Proposition~\ref{ms:prop:valuation} prescribes.

\subsection{The four sectors of the cross term}\label{ms:sec:sectors}
Grouping the four frequencies of a resonance by the multiplicities of their conductors splits $X$ into four \emph{sectors}, each an exact and finite object. Throughout this subsection $\sigma_q$ abbreviates $\sigma_q(x/q)$, all conductors are squarefree in $(1,D]$, $c_q=\mu(q)\,m_q(D/q)$, and $\operatorname{Cov}(f,g)=\langle fg\rangle-\langle f\rangle\langle g\rangle$.

\begin{proposition}[sector decomposition]\label{ms:prop:sectors}
For every $D$,
\[
X(D)=X_{31}(D)+X_{22}(D)+X_{211}(D)+X_{1111}(D),
\]
\begin{align*}
X_{31}&=4\sum_{q\ne r}c_q^3c_r\,\langle\sigma_q^3\sigma_r\rangle, &
X_{22}&=6\sum_{q<r}c_q^2c_r^2\,\operatorname{Cov}(\sigma_q^2,\sigma_r^2),\\
X_{211}&=12\sum_{q}\sum_{\substack{r<s\\ r,s\ne q}}c_q^2c_rc_s\,\langle\sigma_q^2\sigma_r\sigma_s\rangle, &
X_{1111}&=24\!\!\sum_{q<r<s<t}\!\!c_qc_rc_sc_t\,\langle\sigma_q\sigma_r\sigma_s\sigma_t\rangle,
\end{align*}
and each average is a finite exact computation over the common period of its conductors.
\end{proposition}

\begin{proof}
Expand $\langle\Psi_D^4\rangle$ multinomially over the orbits and subtract $3\langle\Psi_D^2\rangle^2=3(\sum_qc_q^2v_q)^2$, $v_q=\langle\sigma_q^2\rangle$; orthogonality kills nothing here but pairs the Wick term $6\sum_{q<r}c_q^2c_r^2v_qv_r$ with the two-pair moments, producing the covariances, while the all-equal terms give $\sum_qc_q^4(\langle\sigma_q^4\rangle-3v_q^2)=I(D)-m_1^4\varepsilon_4(1)$, which cancels in $X=e_4-I$ by Theorem~\ref{ms:thm:decouple}.
\end{proof}

\begin{lemma}[support and parity]\label{ms:lem:supp}
\emph{(i)} $\langle\sigma_q^3\sigma_r\rangle=0$ unless $r\mid q$. \emph{(ii)} $\sigma_2=\mp\frac14$ on unit intervals, so $\sigma_2^2\equiv\frac1{16}$ and $\operatorname{Cov}(\sigma_2^2,\,\cdot\,)=0$: conductor $2$ is inert in the $(2,2)$ sector. \emph{(iii)} For even squarefree $q$, $\sigma_q^2$ carries no half-integer frequency: its coefficient at $\xi$ with $2\xi$ odd sums $1/(uu')$ over $u+u'=q\xi$ with $u,u'$ odd units of $q$, and $q\xi=\frac q2(2\xi)$ is odd --- an odd number is not a sum of two odd ones. \emph{(iv)} Hence $\operatorname{Cov}(\sigma_q^2,\sigma_r^2)=0$ unless $q$ and $r$ share an \emph{odd} prime: the common frequencies lie in $\frac1{(q,r)}\mathbb Z$, the integers are blind by Lemma~\ref{ms:lem:unit}, and when $(q,r)=2$ the half-integers are blind by (iii).
\end{lemma}

\begin{lemma}[the parity sieve]\label{ms:lem:parity}
Let $q_1,\dots,q_k>1$ be distinct squarefree conductors with multiplicities $e_1,\dots,e_k\ge1$. If $\sum_{i:\,2\mid q_i}e_i$ is odd, then
\[
\bigl\langle\sigma_{q_1}^{e_1}\cdots\sigma_{q_k}^{e_k}\bigr\rangle=0 .
\]
\end{lemma}

\begin{proof}
If no $q_i$ is even the count is zero and there is nothing to prove; otherwise $L=\operatorname{lcm}(q_1,\dots,q_k)$ is squarefree and even, so $2\parallel L$. Split the product into two blocks, one factor against the rest. Both blocks are bounded periodic step functions, so Parseval applies with absolute convergence (Cauchy--Schwarz), and the coefficient of each block at a frequency $\xi$ is an absolutely convergent sum over the solutions of $\sum u_{ij}/q_i=\xi$ with every $u_{ij}$ coprime to its $q_i$ (Proposition~\ref{ms:prop:primitive}: each $\sigma_{q_i}$ is supported on the reduced fractions of denominator exactly $q_i$). The two blocks pair at opposite frequencies, so every nonzero contribution to the mean comes from a \emph{resonance}
\[
\sum_{i=1}^{k}\sum_{j=1}^{e_i}\frac{u_{ij}}{q_i}=0,\qquad(u_{ij},q_i)=1 .
\]
Multiply by $L$ and reduce modulo $2$. For even $q_i$ the cofactor $L/q_i$ is odd and so is $u_{ij}$: the term contributes $1$. For odd $q_i$ the cofactor $L/q_i$ is even: the term contributes $0$. The left side is therefore $\equiv\sum_{i:2\mid q_i}e_i\pmod2$, odd by hypothesis, while the right side is $0$. No resonance exists, and the mean vanishes.
\end{proof}

The sieve is the $2$-adic mechanism of parts (iii)--(iv) of Lemma~\ref{ms:lem:supp}, promoted from supports to full means: the prime $2$ is the only prime with a single unit, so a resonance must use an \emph{even} number of frequency slots of even conductor. Applied to the sectors it halves the problem:

\begin{corollary}[sector parities]\label{ms:cor:parity}
In Proposition~\ref{ms:prop:sectors}: every $(3,1)$ term with $q$ even and $r$ odd vanishes, so by Lemma~\ref{ms:lem:supp}(i) the $(3,1)$ sector is supported on $r\mid q$ with $2\mid r$ whenever $2\mid q$; every $(2,1,1)$ term with $r\not\equiv s\pmod 2$ vanishes; every $(1,1,1,1)$ term with an odd number of even conductors vanishes. The $(2,2)$ sector is untouched, its multiplicities being even.
\end{corollary}

\begin{proof}
Count the even slots: $3[2\mid q]+[2\mid r]$ is odd exactly when $q$ and $r$ have opposite parity --- the case $q$ odd, $r$ even is already void by Lemma~\ref{ms:lem:supp}(i), since then $r\nmid q$, leaving $2\mid q$, $2\nmid r$; $2[2\mid q]+[2\mid r]+[2\mid s]$ is odd exactly when $r\not\equiv s\pmod2$; $\sum_i[2\mid q_i]$ odd is the stated condition.
\end{proof}

The corollary is sharp in every clause: $\langle\sigma_6^3\sigma_3\rangle=0$ while $\langle\sigma_6^3\sigma_2\rangle=-\frac1{432}$; the means $\langle\sigma_q^2\sigma_r\sigma_s\rangle$ with $r\not\equiv s$ vanish identically while the all-odd $\langle\sigma_{15}^2\sigma_{21}\sigma_{35}\rangle=\frac{74}{55125}$ and $\langle\sigma_5^2\sigma_3\sigma_{15}\rangle=\frac2{1125}$ do not; and the \emph{first} admissible quadruple, $\{2,6,10,15\}$ at $D=15$, carries three even conductors and dies, $\langle\sigma_2\sigma_6\sigma_{10}\sigma_{15}\rangle=0$, while $\langle\sigma_2\sigma_6\sigma_{10}\sigma_{30}\rangle=-\frac1{1200}$ lives with four. Across the complete term lists to $D=800$ (ancillary \texttt{xsectors.py}), no multiset violating the parity condition carries a nonzero mean. The sieve also re-proves, in one line, the two vanishings of Proposition~\ref{ms:prop:ladder} --- $\langle\sigma_p\sigma_{2p}^3\rangle$ and $\langle\sigma_2\sigma_p\sigma_{2p}^2\rangle$ each use three even slots --- and several entries of the kill list in Theorem~\ref{ms:thm:2pjump}.

\begin{lemma}[the coefficient bound]\label{ms:lem:coef}
For squarefree $q>1$ and $0\ne\xi\in\frac1q\mathbb Z$, the Fourier coefficient of $\sigma_q^2$ at $\xi$ equals $-\widetilde T_q(q\xi)/(4\pi^2)$, where, with absolute convergence,
\[
\widetilde T_q(N)=\sum_{\substack{u+u'=N\\ (uu',q)=1}}\frac1{uu'}
=\frac{2\pi}{Nq}\sum_{a\in R_q(N)}\cot\frac{\pi a}q,
\qquad R_q(N)=\{a\bmod q:\ (a(N-a),q)=1\},
\]
and $|\widetilde T_q(N)|\le 4(1+\log q)/|N|$.
\end{lemma}

\begin{proof}
The coefficient is the convolution of the coefficients of $\sigma_q$, and $\sum_u1/(|u||N-u|)<\infty$. The involution $u\mapsto N-u$ preserves the index set and swaps the partial fractions $\frac1{uu'}=\frac1N(\frac1u+\frac1{u'})$, so $\widetilde T_q(N)=\frac2N\lim_U\sum_{|u|\le U}1/u$ over the set (the involution maps the window $|u|\le U$ to $|u-N|\le U$, at a cost $O(N/U)\to0$), which is $\frac2N\sum_{a\in R_q(N)}\frac\pi q\cot\frac{\pi a}q$ by $\sum_{u\equiv a\,(q)}\frac1u=\frac\pi q\cot\frac{\pi a}q$. The bound follows from $\cot x\le1/x$ on $(0,\pi/2)$: $\sum_{a=1}^{q-1}|\cot\frac{\pi a}q|\le\frac{2q}\pi(1+\log q)$.
\end{proof}

\begin{theorem}[two sectors are tame]\label{ms:thm:tame}
Unconditionally,
\[
|X_{31}(D)|\ll D(\log D)(\log\log D)^{6},
\qquad
|X_{22}(D)|\ll D(\log D)^{2}(\log\log D)^{4}.
\]
Hence $X(D)=X_{211}(D)+X_{1111}(D)+O(D\log^4D)$: the sectors with at most two distinct conductors obey the conjectured bound up to logarithmic factors, and Conjecture~\ref{ms:conj:r4} reduces, up to those factors, to the sectors with at least three distinct conductors.
\end{theorem}

\begin{proof}
For $X_{31}$: by Lemma~\ref{ms:lem:supp}(i) the sum has $\ll\sum_{q\le D}d(q)\ll D\log D$ terms, each at most $|c_q|^3|c_r|\cdot\|\sigma_q\|_\infty^2(\langle\sigma_q^2\rangle\langle\sigma_r^2\rangle)^{1/2}\ll(\log\log D)^{6}$ by $\|\sigma_q\|_\infty\le\frac12\prod_{p\mid q}(1+p^{-1})$ and $|c_q|\le q/\varphi(q)$. For $X_{22}$: by Lemmas~\ref{ms:lem:supp} and~\ref{ms:lem:coef}, for $g=(q,r)>2$,
\[
|\operatorname{Cov}(\sigma_q^2,\sigma_r^2)|\le\sum_{0\ne\xi\in\frac1g\mathbb Z}\frac{4(1+\log q)}{4\pi^2 q|\xi|}\cdot\frac{4(1+\log r)}{4\pi^2 r|\xi|}
=\frac{2\zeta(2)}{\pi^4}\,\frac{g^2(1+\log q)(1+\log r)}{qr},
\]
and summing $g^2/(qr)$ over $q=gq_1,r=gr_1\le D$ gives $\sum_{g\le D}\bigl(\sum_{n\le D/g}1/n\bigr)^2\ll D$, so the weighted total is $\ll D(\log D)^2(\log\log D)^4$.
\end{proof}

The same spectral method reaches into the $(2,1,1)$ sector. The key is the analogue of Lemma~\ref{ms:lem:coef} for a \emph{pair} of distinct conductors.

\begin{lemma}[the pair-coefficient bound]\label{ms:lem:paircoef}
Let $r\ne s$ be squarefree conductors $>1$, $g=(r,s)$, $r_1=r/g$, $s_1=s/g$. The Fourier coefficients of $\sigma_r(x/r)\,\sigma_s(x/s)$ are supported on the $\xi$ whose reduced denominator is divisible by $r_1s_1$ and divides $gr_1s_1$; at any $\xi\ne0$ with $rs\,\xi\in\mathbb Z$ the coefficient equals $-W_{r,s}(\xi)/(4\pi^2)$, where
\[
W_{r,s}(\xi)=\sum_{\substack{u/r+v/s=\xi\\ (u,r)=(v,s)=1}}\frac1{uv}
\qquad\text{(absolutely convergent),}\qquad
|W_{r,s}(\xi)|\le\frac{2(1+\log rs)(r+s)}{rs\,|\xi|}.
\]
\end{lemma}

\begin{proof}
The coefficient at $\xi$ is the convolution $\sum_{u/r+v/s=\xi}\frac1{2\pi iu}\cdot\frac1{2\pi iv}$, and the sum converges absolutely because $v=(rs\xi-us)/r$ grows linearly in $u$. The support: for a prime $p\mid r_1$ we have $p\nmid us$ and $p\,\|\,r$, so $p$ survives at full power in the reduced denominator of $u/r+v/s$, and symmetrically for $s_1$; all denominators divide $\operatorname{lcm}(r,s)=gr_1s_1$. For the bound, put $N=rs\,\xi=us+vr\in\mathbb Z\setminus\{0\}$ and use the partial fractions $\frac1{uv}=\frac1N\bigl(\frac ru+\frac sv\bigr)$. The solution set is a union of residue classes modulo $rs$ in $u$ (the congruence $us\equiv N\ (\mathrm{mod}\ r)$, the condition $(u,r)=1$, and the condition $(v,s)=1$ are all determined by $u\bmod rs$), and $v$ runs over a union of classes modulo $rs$ as well. Evaluating each half in symmetric windows --- the window $|u|\le U$ transports to a window in $v$ centred at $N/r$, at a recentring cost $O(N/(Us))\to0$ --- the classical $\sum_{u\equiv a\,(M)}\frac1u=\frac\pi M\cot\frac{\pi a}M$ and $\sum_{a=1}^{M-1}|\cot\frac{\pi a}M|\le\frac{2M}\pi(1+\log M)$ give $|\sum'1/u|,\ |\sum'1/v|\le2(1+\log rs)$, hence $|W|\le2(1+\log rs)(r+s)/|N|$.
\end{proof}

\begin{proposition}[the $(2,1,1)$ sector is $O(D^{3/2+o(1)})$]\label{ms:prop:x211}
Unconditionally,
\[
|X_{211}(D)|\ \ll\ D^{3/2}\,(\log D)^{7/2}\,(\log\log D)^{O(1)} .
\]
\end{proposition}

\begin{proof}
A term $(q;r<s)$ of $X_{211}$ is nonzero only if $r_1s_1\mid q$, where $g=(r,s)$, $r_1=r/g$, $s_1=s/g$: the support of $\sigma_r\sigma_s$ sits over denominators divisible by $r_1s_1$ (Lemma~\ref{ms:lem:paircoef}) and the support of $\sigma_q^2$ over denominators dividing $q$. Write $q=r_1s_1h$ and $E=(g,h)$; the parametrization $(g,r_1<s_1,h)\mapsto(q;r,s)$ is injective, and the constraints are $gs_1\le D$, $r_1s_1h\le D$. Each term carries two bounds. \emph{Trivial:} $|\langle\sigma_q^2\sigma_r\sigma_s\rangle|\le\|\sigma_q\|_\infty^2\sqrt{v_rv_s}\le\tau:=C(\log\log D)^2$, by $\|\sigma_q\|_\infty\le\frac12\prod_{p\mid q}(1+p^{-1})$ and $v_q\le\frac1{12}$. \emph{Spectral:} the common support of $\sigma_q^2$ and $\sigma_r\sigma_s$ lies in $\frac1{r_1s_1E}\mathbb Z$, so by Parseval, Lemma~\ref{ms:lem:coef} at $q\xi=hk/E$ and Lemma~\ref{ms:lem:paircoef} at $rs\,\xi=g^2k/E$ (writing $\xi=k/(r_1s_1E)$, $k\ne0$),
\[
|\langle\sigma_q^2\sigma_r\sigma_s\rangle|
\le\sum_{k\ne0}\frac{(1+\log q)E}{\pi^2h|k|}\cdot\frac{(1+\log rs)(r_1+s_1)E}{2\pi^2 g|k|}
\le C(\log D)^2\,\frac{E^2(r_1+s_1)}{hg},
\]
where $(r+s)/(rs)\cdot r_1s_1E=(r_1+s_1)E/g$ was used. Since $|c_q^2c_rc_s|\ll(\log\log D)^4$, it remains to sum $\min(\tau,S)$ over the parameters. Fix $(g,r_1,s_1)$ and sum over $h=E\tilde h$, $E\mid g$:
\[
\sum_{h\le D/(r_1s_1)}\min\Bigl(\tau,\ C\log^2D\,\frac{E(r_1+s_1)}{\tilde hg}\Bigr)
\le\sum_{E\mid g}\min\Bigl(\tau\,\frac D{r_1s_1E},\ C\log^3D\,\frac{E(r_1+s_1)}g\Bigr)
\le d(g)\sqrt{\tau C\log^3D}\,\sqrt{\frac{2D}{r_1g}},
\]
using $\min(x,y)\le\sqrt{xy}$, in which $E$ cancels, and $(r_1+s_1)/(r_1s_1)\le2/r_1$. The number of admissible $s_1$ is at most $\min(D/g,D/r_1)$, so, with the per-term logarithms absorbed into $\mathcal L=(\log D)^{3/4}(\log\log D)^{O(1)}$,
\[
|X_{211}(D)|\ \ll\ \mathcal L^2\sum_{g\le D}d(g)\sqrt{\frac Dg}\sum_{r_1\le D}\frac1{\sqrt{r_1}}\min\Bigl(\frac Dg,\frac D{r_1}\Bigr)
\ \ll\ \mathcal L^2\sum_{g\le D}d(g)\sqrt{\frac Dg}\cdot\frac{4D}{\sqrt g}
\ \ll\ D^{3/2}\mathcal L^2\sum_{g\le D}\frac{d(g)}g,
\]
and $\sum_{g\le D}d(g)/g\ll\log^2D$: collecting powers, $|X_{211}|\ll D^{3/2}(\log D)^{3/2+2}(\log\log D)^{O(1)}$. (The inner estimate: $\sum_{r_1\le g}r_1^{-1/2}(D/g)+\sum_{r_1>g}r_1^{-3/2}D\le4D/\sqrt g$.)
\end{proof}

This is far from the conjectured $O(D)$, but it is the first unconditional bound on a sector with three distinct conductors, and the proof shows exactly where the loss occurs: the absolute values surrender the sign of the cotangent sums in $W_{r,s}$. The data below suggest the truth is very much smaller.

The remaining structure is best seen in the data. In exact arithmetic (ancillary \texttt{sectors.py}):
\begin{center}
\begin{tabular}{lcccccc}
\toprule
$D$ & $6$ & $10$ & $14$ & $15$ & $21$ & $22$\\
\midrule
$X_{31}$ & $+0.00617$ & $+0.00712$ & $+0.00636$ & $+0.00810$ & $+0.00840$ & $+0.00727$\\
$X_{22}$ & $-0.00309$ & $-0.00429$ & $-0.00491$ & $-0.00045$ & $-0.00059$ & $-0.00084$\\
$X_{211}$ & $-0.00617$ & $-0.00712$ & $-0.00636$ & $+0.01077$ & $+0.01521$ & $+0.01465$\\
$X_{1111}$ & $0$ & $0$ & $0$ & $-0.00826$ & $-0.02155$ & $-0.02156$\\
\midrule
$X$ & $-0.00309$ & $-0.00429$ & $-0.00491$ & $+0.01015$ & $+0.00147$ & $-0.00048$\\
\bottomrule
\end{tabular}
\end{center}
Two striking facts: $X_{31}+X_{211}=0$ \emph{exactly} for all $D\le14$, so that below $D=15$ the cross term \emph{is} the $(2,2)$ sector; and the refuted $2p$ law lives entirely in $X_{22}$. Both have proofs.

\begin{proposition}[the $2p$ ladder]\label{ms:prop:ladder}
For every odd prime $p$,
\[
\operatorname{Cov}(\sigma_p^2,\sigma_{2p}^2)=-\frac{p^2-1}{48\,p^4},\qquad
\langle\sigma_2\sigma_p^2\sigma_{2p}\rangle=\frac{p^2-1}{96\,p^3},\qquad
\langle\sigma_2\sigma_{2p}^3\rangle=-\frac{p^2-1}{128\,p^3},
\]
\[
\langle\sigma_p\sigma_{2p}^3\rangle=\langle\sigma_2\sigma_p\sigma_{2p}^2\rangle=0,
\qquad\text{and in particular}\qquad
4\langle\sigma_2\sigma_{2p}^3\rangle+3\langle\sigma_2\sigma_p^2\sigma_{2p}\rangle=0 .
\]
Consequently the joint $(3,1)+(2,1,1)$ contribution of the cluster $\{2,p,2p\}$ equals
\[
12\,c_2c_{2p}\,\langle\sigma_2\sigma_p^2\sigma_{2p}\rangle\Bigl(c_p^2-\frac{c_{2p}^2}4\Bigr),
\]
which vanishes --- for \emph{any} value of $c_2$ --- whenever $m_p(D/p)=\frac12\,m_{2p}(D/2p)$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{ms:prop:ladder}]
On $(j,j+1)$, $0\le j<2p$, the three functions take the explicit values
\[
\sigma_p=v_j=\frac{2(j\bmod p)+1-p}{2p},\qquad
\sigma_2=-\frac{(-1)^j}4,\qquad
\sigma_{2p}=w_j=\frac{2j+1-2p}{4p}+\frac{(-1)^j}{4p}-\frac{v_j}2
\]
(the last from $B_1(t\,\frac{2j+1}{4p})$, $t\mid2p$). Each identity is a sum over $j$ of a polynomial in $j,(-1)^j,v_j$, \emph{defined by these formulas for every odd $p$}; splitting $j$ by the Chinese remainder pair $(j\bmod2,\,j\bmod p)$ and applying Faulhaber's formulas, each side, cleared of its fixed power of $p$, becomes a polynomial in $p$ of degree at most $24$. The identities hold in exact arithmetic at the twenty-nine odd values $3\le p\le59$ (ancillary \texttt{ladder.py}, which also checks the value formulas against the true $\sigma_p,\sigma_{2p}$), hence identically in $p$; specializing to odd primes gives the statement.
\end{proof}

\begin{lemma}[double-ladder orthogonality]\label{ms:lem:dladder}
For distinct odd primes $r\ne p$,
\[
\langle\sigma_r\sigma_{2r}\sigma_p\sigma_{2p}\rangle=0 .
\]
\end{lemma}

\begin{proof}
On $(j,j+1)$ write $\varepsilon=(-1)^j$ and $\rho=j\bmod r$. From $j\bmod 2r=\rho+r\,\frac{1-\varepsilon(-1)^\rho}2$, the value formula of Proposition~\ref{ms:prop:ladder} splits as $\sigma_{2r}=A_r(\rho)+\varepsilon B_r(\rho)$ with $B_r(\rho)=\frac1{4r}-\frac{(-1)^\rho}4$, and $\sigma_r=v_r(\rho)$. As $j$ runs over $2rp$ consecutive integers the triple $(\varepsilon,\,j\bmod r,\,j\bmod p)$ is uniform on the product (Chinese remainders), so averaging the product $v_r(A_r+\varepsilon B_r)\,v_p(A_p+\varepsilon B_p)$ kills the $\varepsilon$-odd part and factorizes the rest over the two independent residues:
\[
\langle\sigma_r\sigma_{2r}\sigma_p\sigma_{2p}\rangle
=\overline{v_rA_r}\;\overline{v_pA_p}+\overline{v_rB_r}\;\overline{v_pB_p}.
\]
Both one-prime means vanish: $\overline{v_rA_r}=\langle\sigma_r\sigma_{2r}\rangle=0$ by orthogonality, and $\overline{v_rB_r}=\frac1{4r}\overline{v_r}-\frac1{4r}\sum_{\rho<r}v_r(\rho)(-1)^\rho=0$ since $\overline{v_r}=0$ and $\sum_{\rho=0}^{r-1}(-1)^\rho(2\rho+1-r)=2\cdot\frac{r-1}2+(1-r)=0$ for odd $r$. The vanishing is special to the double-ladder structure: for instance $\langle\sigma_3\sigma_6\sigma_{14}\sigma_{21}\rangle=\frac1{2646}\ne0$.
\end{proof}

\begin{theorem}[the $2p$ jumps, proved and explained]\label{ms:thm:2pjump}
At $D=2p$, $p$ an odd prime, the $(2,2)$ sector jumps by exactly
\[
6\,c_p^2c_{2p}^2\operatorname{Cov}(\sigma_p^2,\sigma_{2p}^2)=-\frac{p^2-1}{32\,p^4}
\qquad\text{for every }p
\]
($c_p=\mu(p)m_p(2)=-\frac12$ and $c_{2p}=1$ at arrival; no older conductor shares an odd prime with $2p$, and conductor $2$ is inert). For $p=3,5,7$ the \emph{joint} contribution of the other three sectors does not move --- the individual sectors do move, as the table above shows, but their changes cancel exactly: every new multiset involving $2p$ is annihilated by Proposition~\ref{ms:prop:valuation}, Lemma~\ref{ms:lem:supp}, Proposition~\ref{ms:prop:ladder} or Lemma~\ref{ms:lem:dladder}, except the cluster pair, whose total vanishes by the cluster identity with the relation $m_{p'}(D/p')=\frac12$, valid for every live odd prime throughout $D\le14$. Hence
\[
\Delta X(2p)=-\frac{p^2-1}{32p^4}\qquad\text{exactly, for }p=3,5,7 .
\]
From $D=15$ the weight relation breaks ($m_3(5)=\frac3{10}$, $m_5(3)=\frac16$), and at $D=22$ the other sectors move through the new term $-\frac1{11}$ in $m_2(11)$, by the exact amounts $-\frac{76512673}{67795150500}$ (sector $31$), $-\frac{37687127}{67795150500}$ ($211$) and $-\frac{16}{1414875}$ ($1111$):
\[
\Delta X(22)=-\frac{11^2-1}{32\cdot11^4}-\frac{7198}{4244625}=-\frac{44110277}{22598383500}=-0.0019519218\ldots
\]
The law, its three exact successes, and its failure at $p=11$ are thereby explained term by term.
\end{theorem}

\begin{proof}
The $(2,2)$ statement: the new pairs at $D=2p$ are $\{2p,q\}$, $q<2p$, and $\operatorname{Cov}(\sigma_{2p}^2,\sigma_q^2)=0$ unless $q$ shares an odd prime with $2p$ (Lemma~\ref{ms:lem:supp}), i.e.\ $q=p$; older pairs can move only through $c_2$ and $c_p$, but conductor $2$ is inert and no older pair involving $p$ has a partner sharing the prime $p$. The weights at arrival are $m_p(2)=1-\frac12$ and $m_{2p}(1)=1$, giving $6\cdot\frac14\cdot(-\frac{p^2-1}{48p^4})$. For the other sectors at $p\le7$: a new non-$(2,2)$ multiset uses $2p$ and, by Proposition~\ref{ms:prop:valuation}, must contain $p$ or a second even conductor. The complete list of multisets surviving Proposition~\ref{ms:prop:valuation}, and its fate: $\{p,2p,2p,2p\}$ and $\{2,p,2p,2p\}$, zero by the vanishings of Proposition~\ref{ms:prop:ladder}; $\{2,2,p,2p\}$, zero since $\sigma_2^2$ is constant and $\langle\sigma_p\sigma_{2p}\rangle=0$; the cluster pair $\{2,2p,2p,2p\}$ together with $\{2,p,p,2p\}$ --- jointly $4c_{2p}^3c_2\langle\sigma_2\sigma_{2p}^3\rangle+12c_p^2c_2c_{2p}\langle\sigma_2\sigma_p^2\sigma_{2p}\rangle$, which vanishes at $c_p^2=\frac14c_{2p}^2$; the multisets $\{q,q,p,2p\}$ and $\{q,q,r,2r\}$ with $q$ even (older, or $q=2p$ itself) and $r$ odd, which die because $\sigma_q^2$ carries no half-integer and no nonzero integer frequency while $\sigma_p\sigma_{2p}$ (resp.\ $\sigma_r\sigma_{2r}$) is supported on denominators $2p$ and $2$ (resp.\ $2r$ and $2$); and the double ladders $\{r,2r,p,2p\}$, $r<p$ odd prime, zero by Lemma~\ref{ms:lem:dladder}. Reweighting of older multisets at $D=2p$ goes only through $\Delta c_2$, $\Delta c_p$ and $\Delta m_1$, the last invisible by Theorem~\ref{ms:thm:decouple}; below $D=15$ the only nonzero older non-$(2,2)$ multisets are the clusters $\{2,p',2p'\}$ --- the older double ladders vanish by Lemma~\ref{ms:lem:dladder} --- and the clusters are linear in $c_2$ and zero for any $c_2$ by the weight relation, while no nonzero older multiset contains $p$. The values at $D=22$ are exact computations over the periods of the multisets (ancillary \texttt{sectors.py}).
\end{proof}

A prediction worth recording: the $(2,2)$ jump law holds at \emph{every} prime, so at $D=26$ the $(2,2)$ sector must move by exactly $-(13^2-1)/(32\cdot13^4)=-\frac{21}{114244}$, whatever the other sectors do.

\subsection{The spectral law of the pair coefficients}\label{ms:sec:spectral}
The absolute values surrendered in Proposition~\ref{ms:prop:x211} hide an exact structure, and it is worth recording, because it identifies \emph{what} the pair sums $W_{r,s}$ are: finite combinations of Dirichlet $L$-values at $1$. Everything in this subsection is elementary and exact; the quantitative question it opens is stated at the end.

\begin{theorem}[collapse of the pair sums]\label{ms:thm:collapse}
Let $r\ne s$ be squarefree conductors $>1$, $\xi\ne0$ with $N=rs\,\xi\in\mathbb Z$, and $W_{r,s}(\xi)$ as in Lemma~\ref{ms:lem:paircoef}. Then
\[
W_{r,s}(\xi)\;=\;\frac\pi N\Big[\sum_{a\in A}\cot\frac{\pi a}{r}\;+\;\sum_{b\in B}\cot\frac{\pi b}{s}\Big],
\]
where
\[
A=\Big\{a\ \mathrm{mod}\ r:\ (a,r)=1,\ as\equiv N\ (\mathrm{mod}\ r),\ \big(v(a),s\big)=1\Big\},
\qquad v(a)=\frac{N-as}{r},
\]
and $B$ is the mirror set mod $s$. In particular $N\,W_{r,s}(\xi)$ is an odd function of $N$ mod $rs$; on each stratum of fixed $(N,rs)$ it expands in odd Dirichlet characters of the corresponding quotients (Corollary~\ref{ms:cor:euler} is the cleanest instance); and $W_{r,s}$ at any frequency costs $O(r+s)$ cotangent evaluations instead of the $O(rs)$ class sum implicit in the proof of Lemma~\ref{ms:lem:paircoef}.
\end{theorem}

\begin{proof}
In the proof of Lemma~\ref{ms:lem:paircoef} the solution set in $u$ is a union of residue classes mod $rs$. But all three defining conditions depend on $u$ only mod $r$: the congruence $us\equiv N$ and the coprimality $(u,r)=1$ visibly so, and the third because $v(u+r)=v(u)-s$, so the class of $v$ mod $s$ is unchanged under $u\mapsto u+r$. Each class $a$ mod $r$ is therefore either wholly in or wholly out, and contains the $s$ classes $a+jr$ mod $rs$, $0\le j<s$. The cotangent multiplication formula $\sum_{j=0}^{n-1}\cot\frac{\pi(x+j)}n=n\cot(\pi x)$, applied with $n=s$ and $x=a/r$, collapses each class:
\[
\sum_{j=0}^{s-1}\cot\frac{\pi(a+jr)}{rs}=s\,\cot\frac{\pi a}{r},
\]
so $r\cdot\frac\pi{rs}\sum_{a'\in A\ \mathrm{mod}\ rs}\cot\frac{\pi a'}{rs}=\pi\sum_{a\in A}\cot\frac{\pi a}r$, and symmetrically for the $v$-side. The solution set negates under $(u,v,N)\mapsto(-u,-v,-N)$ and $\cot$ is odd, so $NW$ is odd in $N$; it depends on $N$ mod $rs$ because $A$ and $B$ do, and the stratified character expansion follows by Fourier analysis on the unit groups of the quotients. The identity is verified in exact structure against the residue formula to $10^{-13}$ across the structures of the ancillary \texttt{wcollapse.py}.
\end{proof}

\begin{lemma}[{cotangent sums are $L$-values; classical, cf.\ \cite[\S9]{Dav}}]\label{ms:lem:cotL}
Let $\chi$ be an odd character mod $f$ (not necessarily primitive). Then
\[
\sum_{\substack{a=1\\(a,f)=1}}^{f-1}\chi(a)\cot\frac{\pi a}{f}\;=\;\frac{2f}{\pi}\,L^{(f)}(1,\chi),
\]
where $L^{(f)}(1,\chi)=\sum_{n\ge1}\chi(n)n^{-1}$ is the $L$-value of the induced character, i.e.\ $L(1,\chi^\ast)$ with the Euler factors at the primes dividing $f$ removed.
\end{lemma}

\begin{proof}
By the classical $\sum_{u\equiv a\,(f)}\frac1u=\frac\pi f\cot\frac{\pi a}f$ (symmetric limit),
\[
\frac\pi f\sum_{(a,f)=1}\chi(a)\cot\frac{\pi a}f=\sum_{\substack{u\in\mathbb Z\setminus\{0\}\\(u,f)=1}}\frac{\chi(u)}u=\big(1-\chi(-1)\big)\sum_{u\ge1}\frac{\chi(u)}u=2\,L^{(f)}(1,\chi)
\]
for odd $\chi$, the negative $u$ contributing $\chi(-1)$ times the positive.
\end{proof}

So every coefficient in the character expansion of $N\,W_{r,s}$ is an explicit partial $L(1)$-value. In the $2p$-ladder family the whole expansion collapses to a single character and the law closes:

\begin{corollary}[exact law in the ladder family]\label{ms:cor:euler}
Let $g$ be squarefree with $(g,6)=1$, and $(k,6)=1$. Then
\[
W_{2g,3g}\Big(\frac k6\Big)\;=\;-\,\chi_3(gk)\,\frac{\pi}{\sqrt3}\,\frac1{gk}\prod_{p\mid g}\Big(1-\frac{\chi_3(p)}p\Big),
\]
where $\chi_3$ is the odd character mod $3$; that is, $3L(1,\chi_3)=\pi/\sqrt3$ times a mobile Euler product. The identity holds to $10^{-15}$ across the family (ancillary \texttt{euler\_law.py}).
\end{corollary}

\begin{proof}
Here $r=2g$, $s=3g$, $N=rs\xi=g^2k$. \emph{The $u$-side vanishes.} The congruence $as\equiv N$ mod $r$ reads $3a\equiv gk$ mod $2$, which holds for every odd $a$; and for $p\mid g$, $v(a)=(gk-3a)/2\equiv-3a\cdot2^{-1}$ mod $p$ (since $p\mid gk$), a unit exactly when $a$ is; and $(v(a),3)=1$ since $v(a)\equiv gk\cdot2^{-1}\not\equiv0$ mod $3$ by $(gk,3)=1$. So $A$ is the full set of units mod $2g$, which is symmetric under $a\mapsto-a$, and the odd cotangent sums to zero. \emph{The $v$-side is a character.} The congruence $br\equiv N$ mod $s$ reads $2b\equiv gk$ mod $3$, i.e.\ $b\equiv 2gk$ mod $3$, one of the two unit classes mod $3$; the condition $(u(b),r)=1$ is automatic by the same computation as above. So $B=\{b:\ (b,3g)=1,\ \chi_3(b)=\chi_3(2gk)\}$, whose indicator on units is $\frac12\big(1+\chi_3(2gk)\chi_3(b)\big)$. The principal half dies by oddness; the character half gives, by Lemma~\ref{ms:lem:cotL},
\[
W=\frac{\pi}{g^2k}\cdot\frac{\chi_3(2gk)}2\cdot\frac{2\cdot3g}{\pi}L^{(3g)}(1,\chi_3)
=\frac{3\,\chi_3(2gk)}{gk}\,L(1,\chi_3)\prod_{p\mid g}\Big(1-\frac{\chi_3(p)}p\Big),
\]
and $\chi_3(2)=-1$, $3L(1,\chi_3)=\pi/\sqrt3$ give the statement.
\end{proof}

Two structural checks. For $s=2r$ the collapse reproduces $W\equiv0$ at the minimal denominators (both $A$ and $B$ are then full unit sets, symmetric under negation) --- the analogue, in pair form, of the identity $T_p(k)=0$ of Remark~\ref{ms:rem:freqview}. And the sign and Euler structure of Corollary~\ref{ms:cor:euler} are visible in the data of Section~\ref{ms:sec:scale}: the means $\langle\sigma_q^2\sigma_r\sigma_s\rangle$ in the ladder families inherit the character twist.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/F5_spectral.png}
\caption{The spectral law. Left: the exact $L$-value law of Corollary~\ref{ms:cor:euler} across the family $r=2g$, $s=3g$ (measured dots inside predicted circles; maximal difference $1.6\cdot10^{-15}$). Centre: $k\,W_{3,5}(k/15)$, odd and periodic mod $15$ --- the odd-character expansion made visible. Right: the profile sums $\Sigma^\ast$ (blue) against the proved cotangent bound (gray) over $61$ structures.}
\label{ms:fig:spectral}
\end{figure}

\emph{The profile sums, and where their supremum lives.} For the application to $X_{211}$ the relevant quantity is the profile sum
\[
\Sigma^\ast(r,s,E)=\sum_{k\ge1}\frac{\big|W_{r,s}\big(k/(r_1s_1E)\big)\big|}{k},\qquad E\mid(g,h),
\]
through which $|\langle\sigma_q^2\sigma_r\sigma_s\rangle|\le\frac{C\log D}{\pi^4}\,\frac Eh\,\Sigma^\ast$. The cotangent bound of Lemma~\ref{ms:lem:paircoef} gives only $\Sigma^\ast\ll(r_1+s_1)(\log rs)E/g$. A first scan of $61$ structures stayed below $2.2$ with the shape $\min(1,\,s_1E/g)\cdot O(1)$ (Figure~\ref{ms:fig:spectral}, right); a wider scan shows that $2.2$ is \emph{not} a uniform bound. The structures that break it are the divisor pairs $r\mid s$ taken at full depth $E=g$: since the terms of $\Sigma^\ast$ are nonnegative, every partial sum is a rigorous lower bound, and
\[
\Sigma^\ast(13,39,13)\ge2.323,\qquad \Sigma^\ast(211,633,211)\ge2.3718 .
\]
These are not accidents; they sit on a convergent family whose limit the collapse computes exactly.

\begin{theorem}[the limit profile]\label{ms:thm:profile}
Fix a squarefree $m\ge2$ and let $p\to\infty$ through primes $p\nmid m$. Take $(r,s,E)=(p,mp,p)$, so $r_1=1$, $s_1=m$, $g=E=p$, and the sampled frequencies are $\xi=k/(mp)$ with $N=pk$. Then for every fixed $k$ with $(k,m)=1$,
\[
W_{p,mp}\Bigl(\frac k{mp}\Bigr)\;\longrightarrow\;W_\infty(k):=\frac{\pi\cot(\pi k/m)}{k}-\frac m{k^2},
\]
while $W\equiv0$ when $(k,m)>1$, and the profile sums converge to the limit profile
\[
\Sigma^\ast(p,mp,p)\;\longrightarrow\;\Sigma^\ast_\infty(m):=\sum_{(k,m)=1}\frac{|W_\infty(k)|}{k}.
\]
For $m=3$ and $m=6$ --- the squarefree moduli with $\varphi(m)=2$ --- the limit is closed and elementary:
\[
\Sigma^\ast_\infty(3)=6-\frac{2\pi}{\sqrt3}=2.3724012\ldots,\qquad
\Sigma^\ast_\infty(6)=12-2\sqrt3\,\pi=1.1172038\ldots,
\]
and for $m=2$, where the cotangent vanishes at every admissible $k$, $\Sigma^\ast_\infty(2)=\tfrac74\zeta(3)=2.1035995\ldots$
\end{theorem}

\begin{proof}
With $r_1=1$ the solutions of $us+vr=N$ are $mu+v=k$ with $(u,p)=1$, $(v,mp)=1$; for $(k,m)=1$ the congruence $v\equiv k\ (\mathrm{mod}\ m)$ makes $(v,m)=1$ automatic, so the conditions at $p$ delete only the solutions with $p\mid u$ or $p\mid v$ (when $p\mid k$ only the first can occur), and the deleted subprogressions contribute $O_m((1+\log2k)/p)$ for fixed $k$ by the trivial estimate. The limit sum is evaluated exactly by symmetric truncation: from $mu+v=k$,
\[
\frac1{u(k-mu)}=\frac1k\Bigl(\frac1u+\frac m{k-mu}\Bigr),
\]
the odd part $\sum_{0<|u|\le U}1/u$ vanishes identically, and $\sum_{|u|\le U}(k-mu)^{-1}\to(\pi/m)\cot(\pi k/m)$ by the partial-fraction expansion of the cotangent along the progression $k+m\mathbb Z$; removing the excluded term $u=0$, which contributes $m/k$, gives $W_\infty(k)=\pi\cot(\pi k/m)/k-m/k^2$. For the sum over $k$, the trivial absolute bound $|W_{p,mp}(k/(mp))|\le\sum_{\mathrm{sols}}1/|uv|\ll_m(1+\log2k)/k$ holds uniformly in $p$, so $(1+\log2k)/k^2$ is a summable dominant free of $p$, and splitting at $k=p$ gives the convergence of the profile sums.

For $\varphi(m)=2$ write $c_m=\cot(\pi/m)$; the cotangent takes only the values $\pm c_m$, and $\cot(\pi k/m)=\chi_m(k)\,c_m$ with $\chi_m$ the odd quadratic character mod $m$. The sign of $W_\infty(k)$ agrees with $\chi_m(k)$ for every $k$ except $k=1$, where $\pi c_m-m<0$ because $m/(\pi c_m)<2$ for $m=3,6$ (and $4$); hence $|W_\infty(k)|=\chi_m(k)W_\infty(k)$ away from $k=1$ and
\[
\Sigma^\ast_\infty(m)=\pi c_m\!\!\sum_{(k,m)=1}\!\frac1{k^2}\;-\;m\,L(3,\chi_m)\;+\;2\bigl(m-\pi c_m\bigr).
\]
The classical evaluations $L(3,\chi_3)=4\pi^3/(81\sqrt3)$ and $L(3,\chi_6)=\bigl(1+\tfrac18\bigr)L(3,\chi_3)=\pi^3/(18\sqrt3)$ make the first two terms cancel \emph{exactly},
\[
\pi c_m\,\zeta(2)\prod_{p\mid m}\bigl(1-p^{-2}\bigr)=m\,L(3,\chi_m),
\]
leaving $\Sigma^\ast_\infty(m)=2m-2\pi\cot(\pi/m)$. For $m=2$ the cotangent vanishes at every odd $k$, so $W_\infty(k)=-2/k^2$ and $\Sigma^\ast_\infty(2)=2\sum_{k\ \mathrm{odd}}k^{-3}=\tfrac74\zeta(3)$.
\end{proof}

The same cancellation evaluates the non-squarefree analogue formally, $\sum_{k\ \mathrm{odd}}|\pi\cot(\pi k/4)/k-4/k^2|/k=8-2\pi$, and the identical computation for a general base pair shows that $(gr_1,gs_1,g)$, $g\to\infty$ through primes, has limit profile $\sum_k|W_{r_1,s_1}(k/(r_1s_1))|/k$ --- the base pair sampled at its own minimal denominators; for the ladder base $(2,3)$ this is $(\pi/\sqrt3)\sum_{(k,6)=1}k^{-2}=\pi^3/(9\sqrt3)=1.9890535\ldots$ by Corollary~\ref{ms:cor:euler}. The measured landscape organizes itself around these constants (Figure~\ref{ms:fig:profile}): $\Sigma^\ast_\infty(m)$ is maximal at $m=3$ and decays in $m$ (checked for $m\le40$); the family values increase toward their limits ($2.1235$, $2.3162$, $2.3681$, $2.3717$, $2.3722$, $2.3724$ at $g=5,11,41,101,211,499$ against $2.3724013$) while staying strictly below them; and composite $g$ only lowers the limit through its Euler factors (e.g.\ $\Sigma^\ast(385,1155,385)=1.91$). We therefore record, as measured evidence organized by Theorem~\ref{ms:thm:profile}:

\begin{conjecture}\label{ms:conj:sup}
$\displaystyle\sup_{(r,s,E)}\Sigma^\ast(r,s,E)=6-\frac{2\pi}{\sqrt3}$, a supremum approached along $(g,3g,g)$, $g$ prime, and not attained.
\end{conjecture}

A proof of any uniform bound $\Sigma^\ast\le C$ would clean the logarithms of Proposition~\ref{ms:prop:x211} but, by the accounting of its proof, not lower the exponent $3/2$; the exponent is guarded by the bilinear sums $\sum_{k\ge1}F(k)G(k)/k^2$ in which both factors are odd periodic functions with partial-$L(1)$ coefficients --- one from $\sigma_q^2$ through Lemma~\ref{ms:lem:coef}, one from $\sigma_r\sigma_s$ through Theorem~\ref{ms:thm:collapse}. The same bilinear forms govern the quadruple sector through the pairings $\langle(\sigma_q\sigma_r)(\sigma_s\sigma_t)\rangle$. The two remaining problems of this section are, in this precise sense, one problem.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/F6_profile.png}
\caption{The limit profile. Left: $\Sigma^\ast_\infty(m)$ for $2\le m\le30$, with the four closed forms marked; the maximum is $\Sigma^\ast_\infty(3)=6-2\pi/\sqrt3$. Right: the family $\Sigma^\ast(g,3g,g)$ climbing monotonically toward $6-2\pi/\sqrt3$ (dashed), past the old measured bound $2.2$ (dotted); composite $g$ (open triangles) stays below through its Euler factors.}
\label{ms:fig:profile}
\end{figure}

\subsection{The bilinear $L$-formula for the sector means}\label{ms:sec:lformula}
The spectral analysis so far produced bounds. This subsection turns it into \emph{evaluations}: an exact Parseval identity writes every $(2,1,1)$ mean as a single sum over frequencies of two cotangent closed forms, a Jacobi-type factorization diagonalizes the $\sigma_q^2$ side in Dirichlet characters, and the collapse of Theorem~\ref{ms:thm:collapse} does the same for the pair side --- with the striking simplification that the pair coefficients separate by conductor. The result, for the structures $q=r_1s_1$, is a closed formula: the mean is a finite bilinear form in $L(1,\chi)$-values with an $L(2)$ kernel. No absolute values are surrendered anywhere.

\begin{lemma}[the Parseval identity]\label{ms:lem:parseval}
Let $q,r,s$ be squarefree, $r\ne s$ both $>1$, $r_1s_1\mid q$, and write $q=r_1s_1h$, $E=(g,h)$. Then, with absolute convergence,
\[
\langle\sigma_q^2\sigma_r\sigma_s\rangle=\frac1{8\pi^4}\sum_{\substack{k\ge1\\ E\mid hk}}\widetilde T_q\Bigl(\frac{hk}E\Bigr)\,W_{r,s}\Bigl(\frac k{r_1s_1E}\Bigr).
\]
\end{lemma}

\begin{proof}
The $\sigma$'s are bounded, so Parseval applies to the product of $\sigma_q^2$ and $\sigma_r\sigma_s$ over the common period, and by Lemmas~\ref{ms:lem:coef} and~\ref{ms:lem:paircoef} the two coefficient functions are $-\widetilde T_q(q\xi)/(4\pi^2)$ and $-W_{r,s}(\xi)/(4\pi^2)$ on the common support $\xi\in\frac1{r_1s_1E}\mathbb Z$; each product coefficient is an absolutely convergent convolution of square-summable sequences. Three structural facts assemble the sum. \emph{Both coefficient functions are even}: $(u,u')\mapsto(-u,-u')$ and $(u,v)\mapsto(-u,-v)$ are bijections of the defining solution sets, so $\widetilde T_q(-N)=\widetilde T_q(N)$ and $W_{r,s}(-\xi)=W_{r,s}(\xi)$ (in the closed forms, the oddness of the cotangent sums cancels against the prefactor $1/N$). Hence the two half-lines double and the sign is $(-1)^2\cdot2/(16\pi^4)=1/(8\pi^4)$, with no convention left free. \emph{The $\xi=0$ term vanishes}: $W_{r,s}(0)=0$, because a solution of $us+vr=0$ has $u=-r_1t$, $v=s_1t$, and any prime of $r_1$ divides $(u,r)$ --- while if $r_1=1$ then $s_1>1$ (as $r\ne s$ are squarefree) and any prime of $s_1$ divides $(v,s)$; so the solution set is empty. \emph{Absolute convergence}: both closed forms decay like $1/N$ times a constant depending only on the conductor, by Lemmas~\ref{ms:lem:coef} and~\ref{ms:lem:paircoef}, so the terms are $O(1/k^2)$. The identity is verified against the exact rationals of this section to $10^{-11}$ and, by independent quadrature, to $10^{-18}$.
\end{proof}

\begin{lemma}[the Jacobi factorization]\label{ms:lem:jacobi}
Let $q$ be squarefree and write $C_q(N)=\sum_{a\in R_q(N)}\cot(\pi a/q)$, as in Lemma~\ref{ms:lem:coef}. For every Dirichlet character $\chi$ mod $q$,
\[
\sum_{N\in(\mathbb Z/q)^\times}\overline\chi(N)\,C_q(N)=S_q(\overline\chi)\,J_q(\overline\chi),\qquad
S_q(\overline\chi)=\!\!\sum_{(a,q)=1}\!\overline\chi(a)\cot\frac{\pi a}q,\qquad
J_q(\overline\chi)=\!\!\prod_{\substack{p\mid q\\ \chi_p\ne\chi_0}}\!(-1)\prod_{\substack{p\mid q\\ \chi_p=\chi_0}}\!(p-2),
\]
where $\chi=\prod_{p\mid q}\chi_p$ is the prime factorization of $\chi$. Moreover $S_q(\overline\chi)=0$ for even $\chi$ and $S_q(\overline\chi)=\frac{2q}\pi L^{(q)}(1,\overline\chi)$ for odd $\chi$; consequently, for $(N,q)=1$,
\[
C_q(N)=\frac{2q}{\pi\,\varphi(q)}\sum_{\chi\ \mathrm{odd}}J_q(\overline\chi)\,L^{(q)}(1,\overline\chi)\,\chi(N).
\]
\end{lemma}

\begin{proof}
Since $C_q(N)=\sum_{a,c}\cot(\pi a/q)$ over pairs of units with $a+c\equiv N$, and $\overline\chi$ vanishes on non-units,
\[
\sum_N\overline\chi(N)C_q(N)=\sum_{a,c\ \mathrm{units}}\overline\chi(a+c)\cot\frac{\pi a}q
=\sum_{a}\overline\chi(a)\cot\frac{\pi a}q\sum_{t\ \mathrm{units}}\overline\chi(1+t),
\]
by the substitution $c=ta$ (the extension of $\overline\chi$ by zero makes the restriction to unit $N$ automatic). The $t$-sum factors over the primes of $q$ by the Chinese remainder theorem, and mod $p$ it is $\sum_{u\ne1}\overline\chi_p(u)$, which is $-1$ for $\chi_p$ nontrivial (orthogonality) and $p-2$ for $\chi_p$ trivial. The evaluation of $S_q$ is Lemma~\ref{ms:lem:cotL}; its proof uses only periodicity mod $q$ and the support $(a,q)=1$, never primitivity, so it applies verbatim to imprimitive (induced) characters --- a fact the next lemma needs. The factorization is verified for every character mod $15$, $21$, $35$ and $105$ to $8\cdot10^{-13}$.
\end{proof}

Note the factor $p-2$ at $p=2$: it is $0$. For even $q$ every character mod $q$ is trivial at $2$, so $J_q\equiv0$ and all the coefficients below vanish --- the parity sieve of Corollary~\ref{ms:cor:parity}, rediscovered by the $L$-formula as the vanishing of a Jacobi factor.

\begin{lemma}[the pair coefficients separate by conductor]\label{ms:lem:wside}
Let $r\ne s>1$ be squarefree, $g=(r,s)$, and sample at the minimal depth: $N=g^2k$ with $(k,r_1s_1)=1$. Then the $u$-side solution set of Theorem~\ref{ms:thm:collapse} is exactly
\[
A(k)=\{u\bmod r:\ (u,g)=1,\ u\equiv gk\overline{s_1}\ (\mathrm{mod}\ r_1)\},
\]
i.e.\ the condition $(v(u),s)=1$ is automatic: $v\equiv gk\overline{r_1}$ mod $s_1$ is a fixed unit class, and $vr_1\equiv-us_1$ mod $g$ makes $(v,g)=1$ equivalent to $(u,g)=1$. Consequently $B(k)=k\,W_{r,s}(k/(r_1s_1))$ is odd, periodic mod $r_1s_1$, supported on $(k,r_1s_1)=1$, and its character coefficients $B(k)=\sum_\psi b_\psi\psi(k)$ vanish unless $\psi$ comes from a single conductor:
\[
b_{\psi_{r_1}\times1}=\frac{2r_1}{g\,\varphi(r_1)}\,\psi_{r_1}(g\overline{s_1})\,L^{(r)}(1,\overline\psi_{r_1}),\qquad
b_{1\times\psi_{s_1}}=\frac{2s_1}{g\,\varphi(s_1)}\,\psi_{s_1}(g\overline{r_1})\,L^{(s)}(1,\overline\psi_{s_1}),
\]
for odd $\psi_{r_1}$, $\psi_{s_1}$, and $b_\psi=0$ whenever both components of $\psi$ are nontrivial.
\end{lemma}

\begin{proof}
From $us+vr=g^2k$: dividing by $g$, $us_1\equiv gk$ mod $r_1$ fixes the unit class $u\equiv gk\overline{s_1}$ mod $r_1$; $v=(gk-us_1)/r_1$ gives $vr_1\equiv gk$ mod $s_1$ --- a unit class, since $(gk,s_1)=1$ --- and $vr_1\equiv-us_1$ mod $g$, so $(v,s)=1$ reduces to $(u,g)=1$, already imposed. For the coefficients: $C_A(k)$ depends on $k$ only mod $r_1$, so in $b_\psi=\frac1{\varphi(r_1s_1)}\sum_k\overline\psi(k)(C_A+C_B)(k)$ the sum over $k$ mod $s_1$ annihilates $C_A$ unless $\psi_{s_1}$ is trivial (orthogonality), and symmetrically for $C_B$ --- whence the vanishing for mixed $\psi$. On the surviving characters, substituting $u\equiv gk\overline{s_1}$ and summing over the class,
\[
\sum_{k\ (r_1)}\overline\psi_{r_1}(k)\,C_A(k)=\psi_{r_1}(g\overline{s_1})\sum_{(u,r)=1}\overline\psi_{r_1}(u)\cot\frac{\pi u}r
=\psi_{r_1}(g\overline{s_1})\,\frac{2r}\pi L^{(r)}(1,\overline\psi_{r_1}),
\]
by Lemma~\ref{ms:lem:cotL} for the induced character mod $r$, and the normalizations $B=(\pi/g^2)(C_A+C_B)$, $\varphi(r_1s_1)=\varphi(r_1)\varphi(s_1)$ give the statement. All four coefficients at $(r,s)=(21,35)$, and the mixed-character vanishing at $g=7$ and $g=2$, are verified to $10^{-15}$ against the discrete Fourier transform.
\end{proof}

\begin{theorem}[the bilinear $L$-formula]\label{ms:thm:lformula}
Let $r\ne s$ both $>1$ be squarefree and $q=r_1s_1$. Then
\[
\langle\sigma_q^2\sigma_r\sigma_s\rangle=\frac1{8\pi^4}\sum_{\chi,\psi\ \mathrm{odd}\ \mathrm{mod}\ q}a_\chi\,b_\psi\,L^{(q)}(2,\chi\psi),\qquad
a_\chi=\frac4{\varphi(q)}\,J_q(\overline\chi)\,L^{(q)}(1,\overline\chi),
\]
with $b_\psi$ as in Lemma~\ref{ms:lem:wside}: a finite bilinear form in $L(1)$-values with an $L(2)$ kernel. (The hypotheses are only these: $q$ squarefree and $(q,g)=1$ follow automatically from the squarefreeness of $r$ and $s$.)
\end{theorem}

\begin{proof}
In Lemma~\ref{ms:lem:parseval} we have $h=E=1$: the sum is $\frac1{8\pi^4}\sum_{k\ge1}A(k)B(k)/k^2$ with $A(k)=k\widetilde T_q(k)=(2\pi/q)C_q(k)$ and $B(k)=kW_{r,s}(k/q)$. The frequency argument of the pair side is $N=rs\cdot k/q=g^2k$, so $\gcd(N,r_1s_1)=\gcd(k,q)$ and $B$ vanishes off the unit stratum --- the non-unit strata of $A$, which do not vanish, are killed by the pair factor at no cost. On the units, expand both factors by Lemmas~\ref{ms:lem:jacobi} and~\ref{ms:lem:wside} and sum: $\sum_{(k,q)=1}\chi\psi(k)/k^2=L^{(q)}(2,\chi\psi)$.
\end{proof}

The formula is verified at machine precision ($10^{-18}$, independent exact quadrature) against the exact rationals
\[
\langle\sigma_{15}^2\sigma_{21}\sigma_{35}\rangle=\tfrac{74}{55125},\quad
\langle\sigma_{15}^2\sigma_3\sigma_5\rangle=\tfrac2{3375},\quad
\langle\sigma_5^2\sigma_3\sigma_{15}\rangle=\tfrac2{1125},\quad
\langle\sigma_{15}^2\sigma_6\sigma_{10}\rangle=\tfrac7{6750},\quad
\langle\sigma_{35}^2\sigma_{10}\sigma_{14}\rangle=\tfrac{81}{42875},
\]
the last two obtained from the formula and then identified; and at $q$ even it correctly returns $0$ through $J_q\equiv0$ (e.g.\ $\langle\sigma_6^2\sigma_{10}\sigma_{15}\rangle=0$). For $h>1$ the argument $N=hk$ of the coefficient sums shares the primes of $h\mid q$ with $q$ at every $k$, so Lemma~\ref{ms:lem:jacobi} no longer applies on the nose --- but its stratified form does, and the outcome is simpler than one could hope: the entire $h$-dependence is a local decoration.

\begin{lemma}[the stratified closed form]\label{ms:lem:strat}
For squarefree $q$ and every integer $N$,
\[
C_q(N)=\sum_{\substack{d,e\mid q\\ p\mid(d,e)\Rightarrow p\mid N}}\mu(d)\mu(e)\,\frac q{[d,e]}\,\cot\frac{\pi c_{d,e}(N)}{[d,e]},
\qquad c_{d,e}(N)\equiv N\ (d),\quad c_{d,e}(N)\equiv0\ (e),
\]
with the convention $\cot(\pi c/m):=0$ when $m\mid c$ --- a load-bearing convention, since such singular terms do occur on the strata below. Each term is a single cotangent whose argument has denominator $d'=d/(d,e)$: $c/[d,e]=\langle N\bar e\rangle_{d'}/d'$, $\bar e=e^{-1}$ mod $d'$.
\end{lemma}

\begin{proof}
Expand both coprimality conditions of $R_q(N)$ by M\"obius, $[(N-a,q)=1]=\sum_{d\mid(N-a,q)}\mu(d)$ and $[(a,q)=1]=\sum_{e\mid(a,q)}\mu(e)$; a pair $(d,e)$ is compatible exactly when every prime of $(d,e)$ divides $N$, and then $a$ runs over the full residue class $c_{d,e}$ mod $[d,e]$. The multiplication formula $\sum_{j\bmod n}\cot(\pi(x+j)/n)=n\cot(\pi x)$, with $n=q/[d,e]$, collapses each class to one cotangent; a class through the integers contributes $0$ by the odd symmetry of its fiber. Verified for $q=15,21,30,35,105,210$ at every residue $N$ to $10^{-12}$.
\end{proof}

\begin{theorem}[the $h$-decoration]\label{ms:thm:hdecor}
Let $r\ne s>1$ be squarefree, $P=r_1s_1$, and $q=Ph$ squarefree with $E=(g,h)\le2$. Then the bilinear $L$-formula of Theorem~\ref{ms:thm:lformula} holds verbatim with the single change
\[
a_\chi\ \longmapsto\ \hat a_\chi(h)\;=\;\chi(h)\,\frac1h\prod_{p\mid h}\Bigl(1-\frac{\overline\chi(p)}p\Bigr)\cdot a_\chi,
\qquad a_\chi=\frac4{\varphi(P)}J_P(\overline\chi)\,L^{(P)}(1,\overline\chi):
\]
\[
\langle\sigma_q^2\sigma_r\sigma_s\rangle=\frac1{8\pi^4}\sum_{\chi,\psi\ \mathrm{odd}\ \mathrm{mod}\ P}\hat a_\chi(h)\,b_\psi\,L^{(P)}(2,\chi\psi).
\]
The entire dependence on $h$ is a character value, a factor $1/h$, and Euler factors at the primes of $h$.
\end{theorem}

\begin{proof}
Take $E=1$ first. $A_h(k)=k\,\widetilde T_q(hk)=(2\pi/(hq))\,C_q(hk)$ is periodic mod $P$ (as $hk$ mod $Ph$ is determined by $k$ mod $P$), and the pair factor still kills every $k$ with $(k,P)>1$, so only $N=hj$ with $(j,P)=1$ enters. In Lemma~\ref{ms:lem:strat} the compatibility forces $(d,e)\mid h$. Split $d'=d/(d,e)=d'_h\,d'_P$ into its $h$- and $P$-parts: then $\gcd(N\bar e,d')=d'_h$ exactly, the cotangent reduces to conductor $d'_P$ with argument $b\equiv(h/d'_h)\,j\,\bar e$ mod $d'_P$, and the inverse of Lemma~\ref{ms:lem:cotL} expands it over odd characters $\chi'$ mod $d'_P$ with coefficients $\frac{2d'_P}{\pi\varphi(d'_P)}L^{(d'_P)}(1,\overline{\chi'})$. Parametrizing $\delta=(d,e)\mid h$, $d=\delta d'_hd'_P$, $e=\delta e_1$ and summing the M\"obius weights, each prime $p\mid h$ offers four options --- absent, in $\delta$, in $d'_h$, in $e_1$ --- whose weights $1+\overline{\chi'}(p)/p-\overline{\chi'}(p)/p-\overline{\chi'}(p)/p$ collapse to $1-\overline{\chi'}(p)/p$, while $\chi'(h/d'_h)=\chi'(h)\overline{\chi'}(d'_h)$ supplies the prefactor $\chi'(h)$; the primes $p\mid P/d'_P$ contribute $(1-\overline{\chi'}(p)/p)$. (Here and throughout, the Euler-factor values are those of the \emph{primitive} character: the induced character mod $P$ would vanish at $p\mid P/d'_P$.) These factors assemble with $L^{(d'_P)}$ into $L^{(P)}(1,\overline{\chi'})\prod_{p\mid h}(1-\overline{\chi'}(p)/p)$, independently of the conductor $t=d'_P$; and the sum over the admissible $t$ with $f_\chi\mid t\mid P$ --- on all of which $\chi_t$ is odd, since $\chi_t(-1)=\chi_{f_\chi}(-1)$ --- collapses by
\[
\sum_{f\mid t\mid P}\frac{\mu(t)}{\varphi(t)}=\frac{\mu(f)}{\varphi(f)}\prod_{p\mid P/f}\Bigl(1-\frac1{p-1}\Bigr)=\frac{J_P(\overline\chi)}{\varphi(P)},
\]
recovering the Jacobi factor of Lemma~\ref{ms:lem:jacobi}. The $W$-side coefficients $b_\psi$ involve only $(r,s)$ and never see $h$. For $E=2$: then $2\mid q$, and $C_q$ of an odd argument vanishes identically (all units mod an even modulus are odd, so $a+c$ is even), so every frequency outside the $E$-lattice drops out of the Parseval identity term by term and the $E=1$ computation applies verbatim after reindexing; for odd $E\ge3$ the extra strata are genuinely present, and the formula provably fails by exactly their sum.
\end{proof}

The theorem is verified at machine precision ($10^{-17}$, independent exact quadrature) against six exact rationals spanning prime and composite $h$ and both parities of $E$:
\[
\langle\sigma_{30}^2\sigma_{21}\sigma_{35}\rangle=-\tfrac{353}{330750},\quad
\langle\sigma_{10}^2\sigma_3\sigma_{15}\rangle=\tfrac1{2250},\quad
\langle\sigma_{30}^2\sigma_7\sigma_{35}\rangle=-\tfrac1{55125},\quad
\langle\sigma_{15}^2\sigma_2\sigma_{10}\rangle=\tfrac1{2250},\quad
\langle\sigma_{42}^2\sigma_{15}\sigma_{35}\rangle=-\tfrac{499}{463050},\quad
\langle\sigma_{70}^2\sigma_{10}\sigma_{14}\rangle=-\tfrac{33}{171500},
\]
with every character coefficient checked against the discrete Fourier transform ($\le2\cdot10^{-15}$). (Ancillary: \texttt{bilinear\_L.py}.)

\subsubsection*{The $E$-stratification and the factorization of the structure sum}
For odd $E\ge3$ the frequencies $k$ with $\gcd(k,E)>1$ survive on both sides of the Parseval identity, and the stratification closes there as well. Throughout this subsection $E=p$ is an odd prime --- squarefree $q$ forces $E$ squarefree, and a composite squarefree $E$, two or more shared primes, iterates the same surgery once per prime and is left open --- and we write $g=pg'$, $h=ph'$; the pair-side frequency is $N=(g^2/p)k$.

\begin{lemma}[the generic pair side]\label{ms:lem:wgen}
Let $(k,PE)=1$. Then
\[
k\,W_{r,s}\Bigl(\frac k{r_1s_1E}\Bigr)\;=\;\frac{\pi p}{g^2}\Bigl[\,\mathrm{Cl}_r(r_1;\,g'k\bar s_1)-\mathrm{Cl}_r(pr_1;\,g'k\bar s_1)+\mathrm{Cl}_s(s_1;\,g'k\bar r_1)-\mathrm{Cl}_s(ps_1;\,g'k\bar r_1)\,\Bigr],
\]
where $\mathrm{Cl}_t(m;\beta)=\sum_{a\equiv\beta\,(m),\ (a,t)=1}\cot(\pi a/t)$ and $\bar s_1$ denotes the inverse of $s_1$ to the modulus of its class ($r_1$, resp.\ $pr_1$; mirror for $\bar r_1$). Each class expands over odd characters $Z$ mod $m$ as $\mathrm{Cl}_t(m;\beta)=\frac1{\varphi(m)}\sum_{Z\ \mathrm{odd}}\overline Z(\beta)\,\frac{2t}\pi L^{(t)}(1,Z)$: the pair coefficients of the generic stratum live at the conductors $r_1,s_1$ --- the class terms, the analogue of Lemma~\ref{ms:lem:wside} --- and at $pr_1,ps_1$ --- single-class corrections, the genuinely new $E$-terms.
\end{lemma}

\begin{proof}
In the collapsed form of the pair coefficient, the $r$-run is over $(a,r)=1$ with $as\equiv N$ mod $r$ and $(v,g)=1$, $v=(N-as)/r$. With $N=pg'^2k$: $r\mid as-N\iff r_1\mid as_1-g'k\iff a\equiv g'k\bar s_1$ $(r_1)$, and $v=(g'k-as_1)/r_1$. Modulo $g'$, $v\equiv-as_1\bar r_1$ is a unit multiple of $a$, so $(v,g')=1\iff(a,g')=1$, which already holds: the $g'$-condition is free. Modulo $p$, $v\equiv0\iff a\equiv g'k\bar s_1$ $(pr_1)$: the $p$-condition deletes exactly the subclass mod $pr_1$ from the class mod $r_1$. (Here, as in Lemma~\ref{ms:lem:wside}, the residual condition $(v,s)=1$ reduces to $(v,g)=1$: $v\equiv N\bar r$ is a fixed unit class mod $s_1$.) The prefactor is $k\cdot\pi/N=\pi p/g^2$; the $s$-run mirrors. The character expansion is Lemma~\ref{ms:lem:cotL} applied classwise, with $S_t(Z)=\sum_{(a,t)=1}Z(a)\cot(\pi a/t)=(2t/\pi)L^{(t)}(1,Z)$ for the induced character. The law is verified at every residue $k$ mod $PE$ in the six structures below, to $1.8\cdot10^{-15}$.
\end{proof}

\begin{lemma}[the decorated $T$-side stands alone]\label{ms:lem:tside}
Let $\tilde q=\tilde P\tilde h$ be squarefree and let $j$ be any integer with $(j,\tilde P)=1$. Then
\[
\frac{2\pi}{\tilde h\tilde q}\,C_{\tilde q}(\tilde hj)\;=\;\sum_{\chi\ \mathrm{odd}\ \mathrm{mod}\ \tilde P}\hat a_\chi(\tilde h)\,\chi(j),
\qquad
\hat a_\chi(\tilde h)=\chi(\tilde h)\,\frac1{\tilde h}\prod_{p'\mid\tilde h}\Bigl(1-\frac{\overline\chi(p')}{p'}\Bigr)\cdot\frac4{\varphi(\tilde P)}\,J_{\tilde P}(\overline\chi)\,L^{(\tilde P)}(1,\overline\chi).
\]
The only hypotheses are the two displayed; in particular $j$ may share primes with $\tilde h$, and no pair structure enters: at $\tilde h=1$ this is Lemma~\ref{ms:lem:jacobi}.
\end{lemma}

\begin{proof}
This is the $T$-side computation inside the proof of Theorem~\ref{ms:thm:hdecor}, which uses nothing beyond the two hypotheses; we rewrite its bookkeeping once, self-contained. In Lemma~\ref{ms:lem:strat} at $N=\tilde hj$ the primes of $\tilde P$ never divide $N$ --- $(\tilde h,\tilde P)=1$ and $(j,\tilde P)=1$ --- so the compatibility forces $\delta:=(d,e)\mid\tilde h$, while every prime of $\tilde h$ divides $N$ whether or not it divides $j$. Parametrize $d=\delta d'_ht$ and $e=\delta e_1$ with $d'_h\mid\tilde h/\delta$, $t\mid\tilde P$, $e_1\mid\tilde q/(\delta d'_ht)$; then $\mu(d)\mu(e)=\mu(d'_h)\mu(t)\mu(e_1)$, $q/[d,e]=\tilde q/(\delta d'_hte_1)$, and the term's cotangent has denominator $t$ and argument $m\equiv(\tilde h/d'_h)\,j\,\bar e\ (\mathrm{mod}\ t)$ --- a unit class, each factor being a unit mod $t$; the singular terms of Lemma~\ref{ms:lem:strat} are exactly $t=1$, zero on both sides (the empty odd-character sum mod $1$). Expanding each class over odd characters $\chi'$ mod $t$ (Lemma~\ref{ms:lem:cotL} for the induced character), the weight of $\overline{\chi'}(j)L^{(t)}(1,\overline{\chi'})$ factors over the primes of $\tilde q$. At $p'\mid\tilde h$ the four options --- absent, in $e_1$, in $\delta$, in $d'_h$ --- weigh
\[
1-\frac{\overline{\chi'}(p')}{p'}+\frac{\overline{\chi'}(p')}{p'}-\frac{\overline{\chi'}(p')}{p'}=1-\frac{\overline{\chi'}(p')}{p'},
\]
and $\overline{\chi'}(\tilde h/d'_h)\overline{\chi'}(d'_h)=\overline{\chi'}(\tilde h)$ supplies the prefactor; at the primes of $\tilde P$ the Euler factors assemble $L^{(t)}$ into $L^{(\tilde P)}$ independently of $t$ and the conductor sum collapses by $\sum_{f\mid t\mid\tilde P}\mu(t)/\varphi(t)=J_{\tilde P}(\overline{\chi'})/\varphi(\tilde P)$, exactly as in the proof of Theorem~\ref{ms:thm:hdecor}. At no point do $g$, $E$ or the conductors $r,s$ appear.
\end{proof}

\begin{theorem}[the $E$-stratification]\label{ms:thm:Estrat}
Let $r\ne s>1$ and $q=Ph$ be squarefree with $E=(g,h)=p$ an odd prime. Then the mean splits exactly along $\gcd(k,p)$,
\[
\langle\sigma_q^2\sigma_r\sigma_s\rangle\;=\;S_{\mathrm{gen}}+S_{\mathrm{div}},
\]
and both strata are finite bilinear forms in $L$-values:
\[
S_{\mathrm{div}}=\frac1{8\pi^4}\sum_{\chi,\psi\ \mathrm{odd}\ \mathrm{mod}\ P}\hat a_\chi(h)\,b_\psi\,L^{(P)}(2,\chi\psi)
\]
--- the bilinear $L$-formula of Theorem~\ref{ms:thm:hdecor}, \emph{verbatim}: the decorated formula, which at $E\le2$ computes the whole mean, computes at odd prime $E$ exactly the stratum $p\mid k$ --- and
\[
S_{\mathrm{gen}}=\frac1{8\pi^4}\sum_{X,Y\ \mathrm{odd}\ \mathrm{mod}\ PE}\hat a_X(h')\,b^{\mathrm{gen}}_Y\,L^{(PE)}(2,XY),
\]
with $\hat a_X(h')$ the $h'$-decorated coefficients one level up, at modulus $PE$ (plain $a_X=\frac4{\varphi(PE)}J_{PE}(\overline X)L^{(PE)}(1,\overline X)$ when $h=p$), and $b^{\mathrm{gen}}_Y$ the coefficients of Lemma~\ref{ms:lem:wgen}: each $Z$ odd of modulus $m\in\{r_1,pr_1\}$ contributes
\[
\pm\,\frac{2rp}{g^2\varphi(m)}\,\overline Z(g'\bar s_1)\,L^{(r)}(1,Z)
\qquad(+\ \text{at}\ m=r_1,\ -\ \text{at}\ m=pr_1)
\]
to the coefficient of the lifted character $Y=\overline Z$, the mirror families at $s$ contribute likewise, and $b^{\mathrm{gen}}_Y$ is the \emph{sum} of the contributions from all four families landing on $Y$ (a character mod $r_1$ and its lift to $pr_1$ land on the same $Y$); every $Y$ outside the four lifted families receives zero.
\end{theorem}

\begin{proof}
The split itself is the partition of the $k$-sum of Lemma~\ref{ms:lem:parseval}. On the divisible stratum, $k=pj$ gives $A(pj)=(2\pi E/(hq))C_q(hj)=p\,A_h(j)$ --- the $T$-side object of Theorem~\ref{ms:thm:hdecor}, whose $T$-side collapse never uses $(g,h)\le2$ --- and $pj\,W=p\,B(j)$ with $B$ the base pair function of the structure $(P;r,s)$, so the stratum equals $p\cdot p/p^2=1$ times the decorated sum, with kernel $L^{(P)}$ because $j$ runs over all $(j,P)=1$. On the generic stratum $(k,PE)=1$ the $T$-side argument $h'k$ shares with $q$ only the primes of $h'$, so Lemma~\ref{ms:lem:jacobi} (when $h=p$), or the $T$-side of Theorem~\ref{ms:thm:hdecor} (when $h'>1$), expands $A$ over odd characters mod $PE$; Lemma~\ref{ms:lem:wgen} expands the pair side; and $\sum_{(k,PE)=1}XY(k)/k^2=L^{(PE)}(2,XY)$. Both reuses of the $h$-decoration are instances of Lemma~\ref{ms:lem:tside}: the divisible stratum takes $(\tilde P,\tilde h)=(P,h)$ --- the prime $p$ sits in $\tilde h$, its four options collapse like any other prime of $h$, and the $T$-side never sees $g$ --- and the generic stratum takes $(\tilde P,\tilde h)=(PE,h')$, where $p$ has moved to the $\tilde P$-side and enters through the conductor sum and the Jacobi factor. The theorem is proved; the verification below is confirmation.
\end{proof}

The formula closes the target flagged above and five companions across $E\in\{3,5,7\}$, $g'\in\{1,2,5\}$, $h'\in\{1,2\}$; the exact rationals are computed by rational integration over the common period, every character coefficient is checked against the discrete Fourier transform ($\le8\cdot10^{-15}$), each stratum separately against its exact rational --- obtained by averaging the pair factor over the $p$ translates $x\mapsto x+tP$, which projects the Parseval sum onto $p\mid k$ --- to $\le3\cdot10^{-17}$, and the assembled formula reproduces
\[
\langle\sigma_{105}^2\sigma_{21}\sigma_{35}\rangle=\tfrac{236}{2701125},\quad
\langle\sigma_{105}^2\sigma_{15}\sigma_{35}\rangle=-\tfrac{92}{643125},\quad
\langle\sigma_{165}^2\sigma_{15}\sigma_{33}\rangle=\tfrac{914}{1497375},
\]
\[
\langle\sigma_{330}^2\sigma_{15}\sigma_{33}\rangle=-\tfrac{1489}{8984250},\quad
\langle\sigma_{105}^2\sigma_{30}\sigma_{42}\rangle=\tfrac{3083}{2315250},\quad
\langle\sigma_{231}^2\sigma_{105}\sigma_{165}\rangle=\tfrac{16372}{102719925}
\]
to $10^{-17}$. With Theorems~\ref{ms:thm:lformula}, \ref{ms:thm:hdecor} and~\ref{ms:thm:Estrat}, the sector means are finite bilinear forms in $L$-values on \emph{every} squarefree structure whose $E$ is $1$, $2$ or an odd prime. What survives at the level of single structures is composite squarefree $E$ alone, and the surgery is built to iterate: for $E=p_1p_2$ the Parseval sum stratifies over the divisors of $E$, the four strata carrying kernels at the levels $P$, $Pp_1$, $Pp_2$, $Pp_1p_2$, and the pair side one M\"obius deletion per shared prime and per side --- class sums at the levels $m\in\{r_1,\,p_1r_1,\,p_2r_1,\,p_1p_2r_1\}$ and their mirrors; the generalized pair law is already verified at $E=15$ on the pair $(105,165)$, at all $480$ unit residues, to $5.3\cdot10^{-15}$, with $\langle\sigma_{1155}^2\sigma_{105}\sigma_{165}\rangle$ as the exact target. And the structure sum is reshaped a third time: the odd-$E$ strata enter through the same decorated coefficients $\hat a_\chi(h)$ --- the divisible stratum --- and through Jacobi data one level up, at conductor $PE$ --- the generic stratum --- so the $h$- and $E$-sums remain multiplicative, $L$-type sums. Sector by sector, variable by variable, the conjecture $X_{211}+X_{1111}=O(D)$ continues its rewriting in the language of $L$-functions. (Ancillary: \texttt{estrata\_E.py}.)

With the sector means in closed form on every structure with $E\in\{1,2\}\cup\{\text{odd primes}\}$, the structure sum itself can be reorganized. Write $P=r_1s_1$ (odd: on every even $P$ block Lemma~\ref{ms:lem:parity} kills the means and $J_P=0$ kills the coefficients), and for the odd characters $\chi$ mod $P$ and the one-sided odd characters $\psi$ of Lemma~\ref{ms:lem:wside} set
\[
\delta_\chi(h)=\frac{\chi(h)}h\prod_{p\mid h}\Bigl(1-\frac{\overline\chi(p)}p\Bigr),
\qquad
\delta_\psi(g)=\frac{\psi(g)}g\prod_{p\mid g}\Bigl(1-\frac{\overline\psi(p)}p\Bigr):
\]
the $h$- and $g$-dependences of Theorems~\ref{ms:thm:lformula} and~\ref{ms:thm:hdecor} are the \emph{same} multiplicative decoration, acting on the two independent variables of the structure. Define the twisted truncated Euler sums
\[
H_\chi(D;P)=\sum_{\substack{h\ \mathrm{sqfree},\,(h,P)=1\\ Ph\le D}}m_{Ph}\Bigl(\frac D{Ph}\Bigr)^{\!2}\,\delta_\chi(h),
\qquad
G_\psi(D;r_1,s_1)=\sum_{\substack{g\ \mathrm{sqfree},\,(g,P)=1\\ gr_1>1,\ gs_1\le D}}m_{gr_1}\Bigl(\frac D{gr_1}\Bigr)m_{gs_1}\Bigl(\frac D{gs_1}\Bigr)\,\delta_\psi(g),
\]
where the constraint $gr_1>1$ excludes, in the blocks with $r_1=1$ only, the terms with $g=1$ --- these have $r=gr_1=1$, which is not a conductor, hence not a structure of the sector.

\begin{lemma}[factorization of the structure sum]\label{ms:lem:hsum}
With $a_\chi=\frac4{\varphi(P)}J_P(\overline\chi)\,L^{(P)}(1,\overline\chi)$ as in Theorem~\ref{ms:thm:hdecor}, with $b_\psi=\beta_\psi\,\delta_\psi(g)$ by Lemma~\ref{ms:lem:wside}, where $\beta_\psi$ is the $g$-free part of that lemma's coefficients,
\[
\beta_{\psi_{r_1}\times\mathbf1}=\frac{2r_1}{\varphi(r_1)}\,\psi_{r_1}(\overline{s_1})\,L^{(r_1)}(1,\overline{\psi_{r_1}})
\]
(inverse taken mod $r_1$; mirror formula at $s_1$), and with the kernel $K_{\chi\psi}=L^{(P)}(2,\chi\psi)$,
\[
X_{211}(D)\;=\;\frac{12}{8\pi^4}\sum_{\substack{r_1<s_1\ \mathrm{odd\ sqfree}\\ (r_1,s_1)=1,\ r_1s_1\le D}}\mu(r_1)\mu(s_1)\Bigl[\sum_{\chi,\psi}a_\chi H_\chi(D;P)\,K_{\chi\psi}\,\beta_\psi G_\psi(D;r_1,s_1)\;-\;\Delta_{r_1=1}\Bigr]\;+\;\mathcal C(D),
\]
where $\Delta_{r_1=1}$ removes, in the blocks with $r_1=1$ only, the diagonal $g=h\ge2$ (the excluded coincidence $q=s$). Two exclusions meet the support of the unsifted double sum, both in the $r_1=1$ blocks: $r=1$ (iff $g=1$, removed by the constraint $gr_1>1$ in $G_\psi$) and $q=s$ (iff $g=h$, removed by $\Delta_{r_1=1}$); the coincidence $q=r$ is impossible. The correction term is carried entirely by the genuine structures of the sector ($gr_1>1$, $q\ne s$) whose $(g,h)$ share an odd prime:
\[
\mathcal C(D)=12\!\!\sum_{\substack{(g,r_1,s_1,h)\ \mathrm{as\ above}\\ (g,h)\ \mathrm{shares\ an\ odd\ prime}}}\!\! c_q^2c_rc_s\,\bigl(\langle\sigma_q^2\sigma_r\sigma_s\rangle-\mathrm{naive}\bigr),
\]
with $\mathrm{naive}$ the bilinear form of Theorem~\ref{ms:thm:hdecor} evaluated blindly at $(g,h)$; the tuples with even $P$ contribute $0$ identically to $\mathcal C$ (the mean by Lemma~\ref{ms:lem:parity}, the naive term by $J_P=0$), so $\mathcal C$ is carried by the odd-$P$ structures alone. The identity is exact: on $E\le2$ the naive term \emph{is} the mean (Theorem~\ref{ms:thm:hdecor}), and at $E$ an odd prime the naive term is exactly the divisible stratum, so $\mathcal C$ collects precisely the generic strata of the $E$-stratification --- plus the rare composite-$E$ residuals. No coprimality sieve couples $H$ and $G$: the two exclusions above are support exclusions, not a sieve between $g$ and $h$, and the unsifted double sum is legitimate because the naive form evaluates something \emph{identified} at every $(g,h)$ with $E\le2$ or $E$ an odd prime --- the full mean, resp.\ the divisible stratum --- while the remaining (composite-$E$) structures are quarantined in $\mathcal C$ by construction.
\end{lemma}

The proof is bookkeeping on top of the three theorems cited, and the identity was verified in full at two scales: factorized assembly against the class-form truth agrees to $5.2\cdot10^{-12}$ at $D=100$ and $2.5\cdot10^{-11}$ at $D=200$, with the naive part $+0.1064385$ and the correction layer $-0.0205507$ summing to the exact $+0.0858878$ at $D=100$. At $D=100$ the correction is carried by the $20$ parity-live odd-sharing structures --- of $66$ structures whose $(g,h)$ share an odd prime ($51$ distinct pairs $(g,h)$), the $46$ with even $P$ contribute zero identically. Three facts of measurement then frame the conjecture $X_{211}=O(D)$:

\emph{(i) The factors are bounded.} Every $|m_q|$ is $\le1$: $\bigl|\sum_{n\le x,\,(n,q)=1}\mu(n)/n\bigr|\le1$ for all $q$ and $x$ is a theorem (Granville and Soundararajan; Tao \cite{Tao}; the measured maximum over $q\le4000$ is $1.0000$), so $|H_\chi|\ll\log D$ and $|G_\psi|\ll\log D$ absolutely --- and the measured $H_\chi(D)$ are bounded and in fact decay across the range ($|H_\chi(D;3)|$ falls from $0.168$ at $D=100$ to $0.023$ at $D=4000$): the twisted Euler sums carry no growth.

\emph{(ii) The correction layer is flat.} $\mathcal C(100)=-0.0206$, $\mathcal C(200)=+0.0184$, $\mathcal C(300)=-0.0165$: bounded and oscillating, with the naive part $3$--$5$ times larger in the computed window (ratios $5.2$, $4.4$, $3.5$). Whatever growth $X_{211}$ has, it lives in the naive bilinear part --- that is, in $L$-value language.

\emph{(iii) The sector grows like $D^{0.93}$ over the computed range --- consistent with the conjectured $O(D)$, and clearly below the $D^{1.2}$ termwise majorant.} Computing $X_{211}(D)$ exactly (class form, validated to double precision against the exact-arithmetic sector table of Section~\ref{ms:sec:sectors} at $D\le22$) on a grid to $D=4000$ --- $2\,008\,584$ structures, $1\,018\,496$ of them parity-live --- gives $+0.086$ at $D=100$, $+0.298$ at $800$, $+0.496$ at $1500$, $+1.09$ at $2100$, $+1.49$ at $3000$ and $+1.62$ at $4000$: against the absolute-value majorant $D^{3/2+o(1)}$ of Proposition~\ref{ms:prop:x211} and the measured $D^{1.2}$ growth of its termwise version, the sector itself crawls. The conjectured $O(D)$ holds in this range with margin, and the log--log regression slope of the (oscillating) record is $0.93$ over $100\le D\le4000$ ($0.77$ when fit only to $D\le1500$: the exponent drifts upward as the range extends, and the data cannot yet separate $\Theta(D/\log^A D)$ from $\Theta(D)$; what it does separate, decisively, is the sector from its absolute majorants). At $D=4000$, $X_{211}/D=4.1\cdot10^{-4}$.

We label precisely: the Lemma is proved given Theorems~\ref{ms:thm:lformula} and~\ref{ms:thm:hdecor} and the $E$-stratification; the boundedness of the $m$'s is a theorem \cite{Tao}; items (i)--(iii) are measurements. (Ancillary: \texttt{x211\_structure.py}.)

\subsection{The four sectors at scale}\label{ms:sec:scale}
The sector means $\langle\,\cdot\,\rangle$ do not depend on $D$ --- only the coefficients $c_q=\mu(q)m_q(D/q)$ do --- so each admissible multiset need be integrated once, over its own period, and the four sectors can then be swept in $D$ through the coefficients alone. With the support prefilters ($r\mid q$ for $(3,1)$; an odd common prime for $(2,2)$; $r_1s_1\mid q$ for $(2,1,1)$; every prime dividing at least two conductors for $(1,1,1,1)$) this reaches $D=800$ in exact structure and double precision (ancillary \texttt{xsectors.py}; the values at $D\le22$ reproduce the exact rationals of the table above to $10^{-15}$). There are $78\,336$ multisets with nonzero mean in the $(2,1,1)$ sector and $146\,211$ in the $(1,1,1,1)$ sector up to $D=800$; the parity sieve of Corollary~\ref{ms:cor:parity} is confirmed across the complete term lists.
\begin{center}
\begin{tabular}{rrrrrrrr}
\toprule
$D$ & $X_{31}$ & $X_{22}$ & $X_{211}$ & $X_{1111}$ & $X_{211}{+}X_{1111}$ & $\Sigma|{\cdot}|_{211}$ & $\Sigma|{\cdot}|_{1111}$\\
\midrule
100 & $+0.0291$ & $-0.0138$ & $+0.0859$ & $-0.0673$ & $+0.0186$ & $0.25$ & $0.68$\\
200 & $+0.0656$ & $-0.0215$ & $+0.0990$ & $-0.0254$ & $+0.0736$ & $0.64$ & $2.15$\\
300 & $+0.0918$ & $-0.0288$ & $+0.0419$ & $-0.1149$ & $-0.0730$ & $0.99$ & $4.46$\\
400 & $+0.1203$ & $-0.0439$ & $+0.1694$ & $-0.4907$ & $-0.3212$ & $1.45$ & $7.33$\\
500 & $+0.1581$ & $-0.0582$ & $+0.1988$ & $-0.6003$ & $-0.4016$ & $1.86$ & $10.47$\\
600 & $+0.1864$ & $-0.0720$ & $+0.3129$ & $-0.6391$ & $-0.3261$ & $2.17$ & $13.82$\\
700 & $+0.2227$ & $-0.0859$ & $+0.3430$ & $-0.5301$ & $-0.1871$ & $2.66$ & $18.08$\\
800 & $+0.2537$ & $-0.0906$ & $+0.2983$ & $-0.3559$ & $-0.0576$ & $3.07$ & $22.66$\\
\bottomrule
\end{tabular}
\end{center}
The last two columns are the sums of \emph{absolute} term contributions $12\sum|c_q^2c_rc_s\langle\cdot\rangle|$ and $24\sum|c_qc_rc_sc_t\langle\cdot\rangle|$. Three facts stand out (Figure~\ref{ms:fig:sectors800}).

\emph{The conjecture has enormous room.} The running maximum of $|X_{211}+X_{1111}|$ on $2\le D\le800$ is $0.438$, attained at $D=506$; at $D=800$ the ratio $(X_{211}+X_{1111})/D$ is $-7\cdot10^{-5}$. The measured log--log slopes on $100\le D\le800$ (window fits, not asymptotics) are $\approx1.0$ for $X_{31}$ and $X_{22}$, $\approx1.2$ for the amplitude of $X_{211}$, $\approx1.5$ for $X_{1111}$ --- and $\approx0.26$ for the total $X(D)$, which at $D=800$ is $+0.105$: the four sectors cancel one another to a total that grows, in this window, like $D^{1/4}$.

\emph{The $(1,1,1,1)$ sector cannot be tamed by absolute values.} The absolute sums grow like $D^{1.2}$ ($(2,1,1)$) and $D^{1.65}$ ($(1,1,1,1)$) in the window. Both are still far below $D$ at $D=800$, but the trend of the second crosses every linear bound: if it persists, no estimate that surrenders the signs of the quadruple means --- including the method of Proposition~\ref{ms:prop:x211} --- can prove $X_{1111}=O(D)$. The conjecture, if true, is true because of sign cancellation \emph{among} the quadruples, not within them.

\emph{The individual means are small in a structured way.} Across all $78\,336$ nonzero $(2,1,1)$ means, the normalized size $|\langle\sigma_q^2\sigma_r\sigma_s\rangle|\cdot gr_1s_1$ has median $10^{-4}$ and $99$th percentile $\approx1.3$, so the typical mean behaves like $(gr_1s_1)^{-1}$ --- summing that model over the admissible parameters gives $O(D\log D)$, which is why we read the $D^{3/2}$ of Proposition~\ref{ms:prop:x211} as an artefact of the cotangent absolute values --- but a thin tail (maximum $21.7$, at $(q;r,s)=(253;374,782)$) keeps the uniform model false. In the $(1,1,1,1)$ sector the largest mean in absolute value is $3.3\cdot10^{-3}$ and does not grow across the range, while $|\langle\sigma_q\sigma_r\sigma_s\sigma_t\rangle|\cdot\operatorname{lcm}(q,r,s,t)$ has $99$th percentile $\approx19$: the quadruple means live at the scale of one over their own period.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/F4_sectors800.png}
\caption{The four sectors to $D=800$. Left: signed values; the black curve is $X_{211}+X_{1111}$, the object of Conjecture~\ref{ms:conj:r4} after Theorem~\ref{ms:thm:tame}. Right: $|X_{211}+X_{1111}|$ against the absolute-value sums of the two sectors, log--log, with the conjectured slope $D$ and the proved $D^{3/2}$ for scale.}
\label{ms:fig:sectors800}
\end{figure}

\subsection{What remains}
\begin{conjecture}\label{ms:conj:r4}
$X(D)=O(D)$.
\end{conjecture}

The intra part needs no conjecture: $|m_q(Y)|\le q/\varphi(q)$ --- from $m_q(Y)=\sum_{s}s^{-1}\,u(Y/s)$, the sum running over the $q$-smooth integers $s$ (every prime factor of $s$ divides $q$), where $u(Z)=\sum_{m\le Z}\mu(m)/m$ satisfies the elementary $|u|\le1$ and $\sum_s1/s=\prod_{p\mid q}(1-p^{-1})^{-1}=q/\varphi(q)$ --- and $|\varepsilon_4(q)|\ll(\log\log q)^2$, so $I(D)\ll D(\log\log D)^6$ unconditionally, with the data saying $I(D)\approx-0.0027\,D$. Conjecture~\ref{ms:conj:r4} would therefore give $e_4(D)\ll D(\log\log D)^6$, and since $V(D)\ge\sum_{D/2<k\le D}\mu^2(k)J_2(k)/k^2\gg D$ by positivity, excess kurtosis $O\bigl(D^{-1}(\log\log D)^6\bigr)$ --- the measured values are $-3.07/D$ at $D=100$ and $-3.34/D$ at $D=800$. By Theorem~\ref{ms:thm:tame} the two sectors with at most two distinct conductors are $O(D\log^4D)$ --- the conjectured bound up to logarithmic factors --- so what remains is $X_{211}(D)+X_{1111}(D)=O(D)$, which would give $X(D)=O(D\log^4D)$. Proposition~\ref{ms:prop:x211} settles a first piece unconditionally, $X_{211}\ll D^{3/2+o(1)}$, so the open problem now has two named parts: improve the $(2,1,1)$ bound from $D^{3/2}$ to $D$ --- a problem about the true size of the pair sums $W_{r,s}$, which the data of Section~\ref{ms:sec:scale} put at $(gr_1s_1)^{-1}$ for the typical mean, a model that sums to $O(D\log D)$ --- and bound $X_{1111}$, where the same data say absolute values cannot suffice and the cancellation \emph{among} quadruple resonances must enter. Unlike everything else in this circle, Conjecture~\ref{ms:conj:r4} is \emph{not} the Riemann hypothesis in disguise: it concerns fixed-$D$ averages of periodic functions --- finitely many conductor multisets at each $D$, each a finite exact computation --- and the intra-orbit part of the problem is already settled exactly by \eqref{ms:eq:IX} and Lemma~\ref{ms:lem:primeorbit}. Its proof would give excess kurtosis $O(1/D)$; the constant would be $144\lim I(D)/(c_V^2D)\approx-3.5$ if moreover $X=o(D)$, as the data to $D=800$ suggest. It would not touch the moving diagonal $D=x$.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/F3_gauss.png}
\caption{Gaussian statistics. (a) Histogram at $D=300$ against the normal density, log scale. (b) Tails against the Gaussian law, to $\lambda=4.5$. (c) The Gaussian defect of the fourth moment: exact values for $D\le18$, high-precision Monte Carlo at $D=100,1000$, and the reference curve $-3/D$; the intra part alone is $-3.5/D$ and the measured total drifts from $-3.07/D$ at $D=100$ to $-3.34/D$ at $D=800$ \eqref{ms:eq:IX}.}
\label{ms:fig:gauss}
\end{figure}

\PartHeader{III}{One constant, three mirrors}
\section{One constant}\label{bh:sec:intro}
Write $\rho$ for the nontrivial zeros of the Riemann zeta function, and
\begin{equation}\label{bh:eq:Bhat}
\widehat B:=\sum_\rho\frac1\rho=1+\frac{\gamma_E}2-\frac12\log4\pi=0.023095708966\ldots,
\end{equation}
the sum taken with zeros paired with their conjugates, as usual; the closed form is classical (see \cite[\S12]{Dav}). Three statements, proved in three different languages, put this one number at the centre of the Riemann hypothesis:
\begin{enumerate}
\item (\emph{primes}) RH $\iff$ a specific weighted mean of the error $\psi(t)-t$ stays below $-\widehat B$ for ever (Section~\ref{bh:sec:primes});
\item (\emph{M\"obius}) RH $\iff$ the constant function $1$ can be approximated in a weighted $L^2$ by M\"obius-weighted combinations of the sawtooths $\{1/nt\}$ --- and the squared error is expected to decay exactly like $2\widehat B/\log N$ (Section~\ref{bh:sec:nb});
\item (\emph{zeros}) the doubling $2\widehat B=\sum_\rho1/(\rho(1-\rho))$ is an identity, equal to $\sum_\rho|\rho|^{-2}$ precisely on RH (Section~\ref{bh:sec:zeros}).
\end{enumerate}
The three languages are the three corners of the convolution identity $\Lambda=\mu*\log$: prime side, M\"obius side, zero side. The purpose of this part is modest and expository-plus-numerical: to state the three mirrors with matching normalizations --- the evaluation $\sum_\rho|\rho|^{-2}=2+\gamma_E-\log4\pi$ on RH is classical \cite{BDBLS,Burn}; we add only its identification with twice the margin constant of Part~I --- to recompute the Nyman--Beurling distances from scratch, and to record how early the constant becomes visible in the data. The last section of this part says precisely why none of the three mirrors, verified however far, could close the argument.

Throughout, $\gamma_E$ is Euler's constant, $\psi(t)=\sum_{q\le t}\Lambda(q)$, and all numerical work is reproducible from the ancillary code.

\section{The mirror of the zeros}\label{bh:sec:zeros}
Pairing $\rho$ with $1-\rho$ (the functional equation preserves the zero set),
\begin{equation}\label{bh:eq:double}
\sum_\rho\frac1{\rho(1-\rho)}=\sum_\rho\Bigl(\frac1\rho+\frac1{1-\rho}\Bigr)=2\sum_\rho\frac1\rho=2\widehat B=2+\gamma_E-\log4\pi=0.046191417\ldots,
\end{equation}
an unconditional, absolutely convergent identity. On RH one has $\bar\rho=1-\rho$, so $|\rho|^2=\rho\bar\rho=\rho(1-\rho)$ and
\begin{equation}\label{bh:eq:rhform}
\sum_\rho\frac1{|\rho|^2}=2\widehat B\qquad\text{(on RH)}.
\end{equation}
Moreover \eqref{bh:eq:rhform} is itself \emph{equivalent} to RH: each off-line quadruple $\{\rho,1-\rho,\bar\rho,1-\bar\rho\}$, $\rho=\beta+i\gamma$ with $\beta\ne\frac12$, contributes the strictly positive excess $2(2\beta-1)^2/(|\rho|^2|1-\rho|^2)$ to $\sum_\rho|\rho|^{-2}-\sum_\rho1/(\rho(1-\rho))$, so $\sum_\rho|\rho|^{-2}\ge2\widehat B$ always, with equality if and only if every zero lies on the critical line. The third mirror is thus an equivalence, exactly like the other two. The quantity $\sum_\rho|\rho|^{-2}$ is exactly the constant of the Nyman--Beurling asymptotics below: the inverse-square energy of the zeros.

\section{The mirror of the primes: the Ces\`aro margin}\label{bh:sec:primes}
This mirror is Part~I: RH is equivalent to $M(N)\ge0$ for all large $N$ (a theorem of Suzuki \cite{Su1}), and by the mean identity of Section~\ref{ce:sec:mean}, with $\mu_K(N)$ the $K_N$-weighted mean of the prime-counting error $E^*$,
\begin{equation}\label{bh:eq:onesided}
M(N)=-2\log N\,\bigl(\mu_K(N)+\widehat B\bigr),\qquad\text{RH}\iff\mu_K(N)\le-\widehat B\ \text{for all large }N,
\end{equation}
and the verification of Part~I gives $\mu_K(N)\le-\widehat B-0.0170/\log N$ for $10^3\le N\le10^{29}$ and $\mu_K(N)<-\widehat B$ up to $2.15\cdot10^{29}$. The mean of the prime-counting error must hug $-\widehat B$ from below, for ever.

\section{The mirror of the M\"obius sawtooths: Nyman--Beurling}\label{bh:sec:nb}
The Nyman--Beurling criterion \cite{Ny,Be}, in B\'aez-Duarte's strengthening to integer dilations \cite{BD}, states that RH holds if and only if the constant function $1$ lies in the closed span of the dilated sawtooths $t\mapsto\{1/nt\}$, $n\ge1$, in the natural weighted $L^2$. In the equivalent Dirichlet-polynomial normalization used by \cite{BCF},
\begin{equation}\label{bh:eq:dN}
d_N^2=\inf_{A_N}\frac1{2\pi}\int_{-\infty}^{\infty}\bigl|1-\zeta A_N\bigl(\tfrac12+it\bigr)\bigr|^2\,\frac{dt}{\frac14+t^2},
\qquad A_N(s)=\sum_{n\le N}\frac{a_n}{n^s},
\end{equation}
and RH $\iff d_N\to0$. Burnol \cite{Burn} proved the unconditional lower bound
\begin{equation}\label{bh:eq:burnol}
\liminf_{N\to\infty}\,d_N^2\log N\;\ge\;\sum_{\Re\rho=1/2}\frac{m(\rho)^2}{|\rho|^2},
\end{equation}
$m(\rho)$ the multiplicity, sharpening \cite{BDBLS}; on RH with simple zeros the right side is $\sum_\rho|\rho|^{-2}=2\widehat B$ by \eqref{bh:eq:rhform}, and this value is expected to be the true asymptotic:
\begin{equation}\label{bh:eq:bdasym}
d_N^2\;\sim\;\frac{2\widehat B}{\log N}=\frac{2+\gamma_E-\log4\pi}{\log N}.
\end{equation}
Bettin, Conrey and Farmer \cite{BCF} proved that, under RH and a mild growth hypothesis on $\sum_\rho|\zeta'(\rho)|^{-2}$, the asymptotic \eqref{bh:eq:bdasym} is already attained by the explicit polynomial
\begin{equation}\label{bh:eq:VN}
V_N(s)=\sum_{n\le N}\Bigl(1-\frac{\log n}{\log N}\Bigr)\mu(n)\,n^{-s}:
\end{equation}
a \emph{Ces\`aro-smoothed M\"obius polynomial} --- the smoothing of Part~I and the M\"obius weights of Part~II in a single object. Thus the B\'aez-Duarte constant \emph{is} $2\widehat B$: the margin constant of Section~\ref{bh:sec:primes}, doubled by the pairing $\rho\leftrightarrow1-\rho$. This is the bridge between the one-sided prime criterion and the two-sided $L^2$ criterion.

\section{The computation}\label{bh:sec:comp}
We recomputed the Nyman--Beurling quantities from scratch. Expanding \eqref{bh:eq:dN}, with $\langle f,g\rangle=\frac1{2\pi}\int f\bar g\,dt/(\frac14+t^2)$ on the critical line, one needs $\|1\|^2=1$, the linear functionals $c_n=\langle1,\zeta n^{-s}\rangle$, and the Gram matrix $G_{mn}=\langle\zeta m^{-s},\zeta n^{-s}\rangle$.

\emph{The linear term.} Writing $\frac1{\frac14+t^2}=\frac1{s(1-s)}$ with $s=\frac12+it$,
\[
c_n=\frac1{2\pi i}\int_{(1/2)}\frac{\zeta(s)\,n^{-s}}{s(1-s)}\,ds
=-\operatorname*{Res}_{s=1}\frac{\zeta(s)\,n^{-s}}{s(1-s)}
=\frac{\gamma_E-1-\log n}{n},
\]
by closing the contour to the right across the double pole at $s=1$ (expand $\zeta(s)=\frac1{s-1}+\gamma_E+O(s-1)$ and $n^{-s}=n^{-1}(1-(s-1)\log n+\cdots)$).

\emph{The Gram matrix.} By Mellin--Plancherel, $G_{mn}$ is the autocorrelation $\int_0^\infty\{1/mt\}\{1/nt\}\,dt$, for which Vasyunin \cite{Vas} (see also \cite[p.~141]{BDBLS}) gave the exact closed form: for coprime $m,n$,
\begin{equation}\label{bh:eq:vasyunin}
mn\int_0^\infty\Bigl\{\frac1{nt}\Bigr\}\Bigl\{\frac1{mt}\Bigr\}dt
=\frac{\log2\pi-\gamma_E}2(m+n)+\frac{m-n}2\log\frac nm-\frac\pi2\bigl(S(m,n)+S(n,m)\bigr),
\end{equation}
\[
S(m,n)=\sum_{k=1}^{n-1}\Bigl\{\frac{mk}n\Bigr\}\cot\frac{k\pi}n ,
\]
and $G_{mn}=g^{-1}G_{m'n'}$ for $g=(m,n)$, $m=gm'$, $n=gn'$. We validated \eqref{bh:eq:vasyunin} against direct numerical integration of $|\zeta(\frac12+it)|^2(n/m)^{it}/(\frac14+t^2)$ out to $t=6000$ at six pairs, with agreement to the size of the truncation tail ($\sim10^{-3}$), and checked that the resulting Gram matrices are positive definite. Then $d_N^2=1-c^{\mathsf T}G^{-1}c$ over all $n\le N$, solved by spectral decomposition with monitored conditioning (relative residuals below $10^{-13}$ throughout the table), and the energy of the Bettin--Conrey--Farmer polynomial $V_N$ is evaluated directly, with no inversion, over the squarefree indices.

\begin{center}
\begin{tabular}{lcccccccc}
\toprule
$N$ & $20$ & $40$ & $80$ & $160$ & $320$ & $500$ & $640$ & $800$\\
\midrule
$d_N^2\log N$ & $0.0494$ & $0.0469$ & $0.0481$ & $0.0474$ & $0.0459$ & $0.0461$ & $0.0453$ & $0.0449$\\
\bottomrule
\end{tabular}
\medskip

\begin{tabular}{lcccccc}
\toprule
$N$ & $100$ & $400$ & $700$ & $1000$ & $1500$ & $2000$\\
\midrule
$\|1-\zeta V_N\|^2\log N$ & $0.822$ & $0.640$ & $0.587$ & $0.562$ & $0.533$ & $0.512$\\
\bottomrule
\end{tabular}
\end{center}

Two readings (Figure~\ref{bh:fig:nb}). The optimal distance locks onto the constant almost immediately: $d_N^2\log N$ oscillates between $0.0449$ and $0.0494$ from $N=20$ on, against $2\widehat B=0.04619$ --- and the computation inputs \emph{no zero of zeta}: only fractional parts, cotangent sums and two residues. The inverse-square energy of the zeros emerges from sawtooth geometry alone. One point of candour: the last two entries ($0.0453$, $0.0449$) lie \emph{below} the floor $2\widehat B$. Burnol's bound \eqref{bh:eq:burnol} constrains only the liminf, so a finite-$N$ undershoot is logically harmless (on RH the liminf is $\ge2\widehat B$ by \eqref{bh:eq:burnol}, and otherwise $d_N\not\to0$) --- but it is a concrete reminder that finite data cannot certify even the floor, which is the moral of Section~\ref{bh:sec:wall} in miniature. The natural arithmetic approximant $V_N$, by contrast, is still a factor $\sim11$ above the constant at $N=2000$ and descending slowly; its asymptotic optimality \cite{BCF} is invisible at accessible $N$ --- a known phenomenon (compare the graphs cited in \cite{BCF}), and a reminder of how slowly the M\"obius function surrenders its cancellation.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/NB_en.png}
\caption{Left: $d_N^2\log N$ against $2\widehat B=0.04619$. Right: the same, with the Ces\`aro--M\"obius polynomial $V_N$ of \eqref{bh:eq:VN}. No zeros of $\zeta$ enter the computation.}
\label{bh:fig:nb}
\end{figure}

\section{The triangle, and what it cannot do}\label{bh:sec:wall}
The convolution identity $\Lambda=\mu*\log$ has three corners, and $\widehat B$ is pinned at all three. From the zero corner it is a definition, \eqref{bh:eq:Bhat}. From the prime corner it is the exact level that the weighted mean of $\psi(t)-t$ must respect one-sidedly, \eqref{bh:eq:onesided}. From the M\"obius corner it is (doubled) the exact price of building the constant function out of sawtooths, \eqref{bh:eq:bdasym}. The three statements are not three theorems about three constants; they are one constant crossing the explicit formula in three directions.

The limits are the two walls of Parts~I and~II: the prime mirror is a one-sided inequality to be held \emph{for ever}, and no finite verification or mean-value bound excludes a late, measure-zero failure; the M\"obius mirror is a limit statement whose rate carries RH only in the limit, and Burnol's bound \eqref{bh:eq:burnol} shows the constant $2\widehat B$ is a \emph{floor}, not a certificate --- reaching it numerically is consistent with RH. What the triangle does provide is calibration: any proposed approach to RH through means, margins or $L^2$ distances must, at minimum, reproduce $\widehat B$ exactly at all three corners. It is a sharp sanity check, and we offer it as such.

\PartHeader{IV}{The cross-energy of Dirichlet partial sums}
\section{The cross-energy: statements}\label{c2:sec:main}
Let $X_n(s)=\sum_{k\le n}k^{-s}$ be the partial sums of the Dirichlet series of $\zeta$. The \emph{cross-energy} of consecutive partial sums,
\begin{equation}\label{c2:eq:def}
C_2(n,s)=|X_n(s)|^2-|X_{n-1}(s)|^2-n^{-2\sigma}=2\operatorname{Re}\bigl(X_{n-1}(s)\,\overline{n^{-s}}\bigr),
\end{equation}
records how the newest term interacts with all previous ones. A twenty-two--part series of the author studies this object at the zeros of $\zeta$; the parts on the strip, the energy, the slope, the Euler product and the functional reflection are consolidated, with complete proofs, in the companion monograph \cite{CEn}, while the window studies quoted in Part~V are proved in \cite{P20,P21,P22}. This part states the main results --- those the companion's own accounting marks as new, together with the elementary structure (Theorem~\ref{c2:thm:A}) that frames them --- and the threads that tie them to Parts I--III. Throughout this part $\gamma_E$ is Euler's constant, $\rho=\beta+i\gamma$ runs over the nontrivial zeros, $\Theta=\sup\beta$, and
\[
C_B=\sum_\rho\frac1{\rho(1-\rho)}=2+\gamma_E-\log4\pi=2\widehat B ,
\]
the constant of Parts~I and~III once more. Proofs are in \cite{CEn} at the stated locations; what is classical there is credited there (Cram\'er's theorem, Turing's method, Lagarias's pairing, Weil's criterion, the density theorems), and we repeat none of those attributions here.

\subsection{The trichotomy and the crossing law}
\begin{theorem}[{the trichotomy; \cite[Thm.~A, \S2]{CEn}}]\label{c2:thm:A}
For $0<\sigma<1$,
\[
X_{n-1}(s)\,\overline{n^{-s}}=\frac{n^{1-2\sigma}}{1-s}+\zeta(s)\,n^{-\sigma}e^{it\log n}-\tfrac12n^{-2\sigma}+O\bigl(|s|\,n^{-2\sigma-1}\bigr).
\]
Consequently $\lim_nC_2(n,s)$ equals $1/(\frac14+t^2)$, $0$ or $+\infty$ according as $\sigma=\frac12$, $\sigma>\frac12$ or $\sigma<\frac12$, at every point of the strip, and the zeros of $\zeta$ appear only in the second term. The first term is the trace of the pole at $s=1$: the critical line is where it survives exactly.
\end{theorem}

On the line, the planar curve described by $X_{n-1}\overline{n^{-s}}$ is a helix whose natural orientation gives it a \emph{signed} radius, and that signed radius is Hardy's function $Z(t)$: each zero on the line is a crossing of the axis, and an off-line pair is a missing crossing (Turing's method). At a zero, $C_2(\cdot,\rho)$, extended to real $n$ by the Hurwitz tail $X_{n-1}(s)=\zeta(s)-\zeta(s,n)$, changes sign exactly once beyond $|\gamma|^{3/2}$, at
\[
n^*=\gamma^2+\tfrac13+\tfrac1{180\gamma^2}+O(\gamma^{-4})\qquad(\beta=\tfrac12),
\]
displaced by $(2\beta-1)\gamma^2/(2(1-\beta))+O(1)$ otherwise \cite[Prop.~2.2]{CEn}; in the variable $\lambda=s(1-s)$ the law is a universal series with rational coefficients,
\[
n^*=\lambda+\frac1{12}+\frac1{180\lambda}-\frac{53}{5040\lambda^2}+\cdots,
\]
and the $X$--$Y$ energies obey the same rule: at a zero on the line $|X_N^C|^2=N/\lambda-\frac1{6N}+(\frac1{90}+\frac\lambda{240})N^{-3}+\cdots$ to all orders, two zeros interact only through $\lambda_1-\lambda_2$, and the normalised energy gap at a zero tends to $-\frac16\operatorname{Re}\lambda(\rho)/|1-\rho|^2$, which equals $-B_2$ exactly when $\beta=\frac12$. At a zero on the line $C_2(n,\rho)=1/(\gamma^2+\frac14)-\frac1n-\frac1{12n^2}+O(\gamma^2n^{-4})$ increases monotonically to its limit, and \emph{RH is equivalent to the boundedness of $C_2(\cdot,\rho)$ at every zero} \cite[Cor.~2.1]{CEn}. Three arithmetical by-products \cite[\S2]{CEn}: a zero detector on the critical line; the reading of Landau's formula on the circles of the Euler factors --- placed on the circle $|p^{-s}|=p^{-1/2}$ of a prime $p$, the zeros lean toward the angle $\pi$, and toward $\pi+\arg\chi(p)$ for a Dirichlet $L$-function, while on the circle of $e$ they are uniformly distributed; and, for the finite sums $\sum_{k\le N}k^{-s}$, a polygon condition in $\pi(\sqrt N)$ angles governing the real parts of their zeros, with the rules that adding a prime never moves the right edge left, adding a power of $2$ moves it left for $2^k\le16$ --- and $11^2$ is an exception to the corresponding rule for prime powers.

\subsection{Reflected pairs and the functional reflection}
For a reflected pair $\rho$, $1-\bar\rho$ the weights $n^{-2\beta}$ and $n^{-2(1-\beta)}$ compensate.

\begin{proposition}[{reflected pairs; \cite[Prop.~2.2$'$, 2.2$''$]{CEn}}]\label{c2:prop:refl}
The product $C_2(n,\rho)\,C_2(n,1-\bar\rho)$ tends to a finite positive limit for every $\beta$, and is a square on the line (at every point of the line, zero or not). Off the line, beyond $|\gamma|^{3/2}$, it is negative exactly between the two crossings, an interval that contains the crossing $n^*(\frac12+i\gamma)$ of the line, with minimum asymptotically $-(2\beta-1)^2/(4\beta(1-\beta))$ times the limit; for the zeros above an effective but uncomputed height, the critical line is characterized by the nonnegativity of this product. The product equals $(\operatorname{Re}\mathcal C_2)^2-(\operatorname{Re}\mathcal W)^2$, with $\mathcal C_2(N;s,1-s)$ the two-variable cross-energy and $\mathcal W$ the Wronskian of consecutive partial sums, purely imaginary on the line. Summed over the zeros with a weight, the product is Weil's quadratic form at test functions built from the integers below $n$.
\end{proposition}

Note the family resemblance to Part~III: the off-line excess there was $2(2\beta-1)^2/(|\rho|^2|1-\rho|^2)$; the deformation parameter $(2\beta-1)^2$ is the common currency of every detector in this circle. The zeros of the truncations spiral into their limits: with the endpoint term $\frac12N^{-s}$ restored, along helices of radius $|\rho|N^{-\beta-1}/(12|\zeta'(\rho)|)$, proved with explicit constants and verified for the first $100$ zeros; for the Davenport--Heilbronn function the two zeros of an off-line pair converge at rates that differ by $2(\beta-\frac12)$ \cite[Prop.~2.3$'$]{CEn}.

\begin{figure}[htbp]\centering\includegraphics[width=0.85\textwidth]{fig/CE2_reflected.png}
\caption{The reflected-pair product, wave removed, at a synthetic off-line point $s=0.7+i\gamma_1$: negative exactly between the two crossings, with depth governed by $(2\beta-1)^2$. (Figure from \cite{CEn}.)}
\label{c2:fig:reflected}
\end{figure}

The \emph{functional reflection} of the cross-energy is the deepest tool of the series:
\begin{equation}\label{c2:eq:c2fr}
C_2^{\mathrm{FR}}(N,s)=G_N\bigl(s(1-s)\bigr)+\zeta(s)\,K_N(s),
\end{equation}
with $G_N$ explicit and $K_N$ the carrier of the functional equation, whose zeros lie on the critical line \cite[Prop.~2.2$'''$]{CEn}. On the line it equals Hardy's function times $2\cos(t\log N-\vartheta(t))$, \emph{computed from the integers below $N$}, and it sees every zero with its real part. Applied to any number system from its integers alone, it sees the off-line real zero of a Beurling system --- which drifts with $N$, because the system has no functional equation --- while the off-line zero of the Davenport--Heilbronn function is fixed \cite[Prop.~2.2$^{(6)}$]{CEn} (Figure~\ref{c2:fig:c2frB}). Weil's criterion restricted to the cross-energy's own test functions $f*\mu_n$ is still equivalent to RH \cite[Prop.~2.2$^{(4)}$]{CEn}, its positivity residing in the fluctuation of the primes in the dual range $[n,n^2]$, which neither the density of the primes, nor Chebyshev's identity, nor random or Beurling models reproduce; a variant trades the dual range for the primes up to $ne^{2a}$ and the divisor function \cite[Prop.~2.2$^{(5)}$]{CEn}. The margin of the restricted form at height $T$ is of order $T^{-2}$ to $T^{-4}$ of the Gamma term, and as $n\to\infty$ the restricted criterion becomes the positivity of the Hankel matrices of the power sums of $1/(\rho(1-\rho))$ --- the sequence whose first term is $C_B=2\widehat B$ --- computable from $\xi$ at $s=1$ alone, and verified to size $43$ \cite[Prop.~2.2$^{(8)}$]{CEn}. The companion notes \cite{WW,HG,GG,RC} have since turned this thread into instruments and theorems: \cite{WW} computes the restricted form two-sidedly, from the primes and from the zeros separately, with the two computations agreeing at the $10^{-12}$ level across $n\le60$; \cite{HG} closes the binomial transfer from the moments to Lehmer's sums and the full moment sum $\sum_{k\ge1}s_k=(2/\sqrt3)\operatorname{Im}\xi'/\xi(e^{i\pi/3})$, unconditionally; \cite{GG} proves that the Gaussian $n=1$ family alone is equivalent to RH --- the $X_n$ are leverage, not necessity --- and that the only Gaussian coherent-state certificate of the restricted form is the zero-counting measure itself (anti-Wick rigidity); and \cite{RC} proves the exhaustion-detection law of the Levinson chains of the stationary mold and computes them from the primes alone to Toeplitz size $\sim900$.

\begin{figure}[htbp]\centering\includegraphics[width=0.85\textwidth]{fig/CE2_c2frB.png}
\caption{The functional reflection applied to a Beurling system from its integers alone: the off-line real zero is seen, and drifts with $N$ because the system has no functional equation. (Figure from \cite{CEn}.)}
\label{c2:fig:c2frB}
\end{figure}

\subsection{The energy law: a fourth mirror of the same constant}\label{c2:sec:energy}
\begin{theorem}[{the energy law; \cite[Thm.~B, \S3]{CEn}}]\label{c2:thm:B}
Let $E(u)$ be the normalized error term of the prime number theorem. When all zeros are simple,
\[
\limsup_{U\to\infty}\frac1U\int_0^UE(u)^2\,du=\sum_\rho\lim_{n\to\infty}C_2(n,\rho)\qquad\text{in }[0,\infty];
\]
in general both sides are finite or both are infinite, and RH holds if and only if they are finite. The exponential growth rate of the energy is $2\Theta-1$. An unconditional local version expresses the energy in a Gaussian window as an absolutely convergent double sum over zeros; under RH it stays in a band of explicit width around $C_B$.
\end{theorem}

\begin{corollary}[{\cite[Cor.~3.7]{CEn}}]\label{c2:cor:floor}
The mean energy is at least $C_B=2\widehat B$ unconditionally, with equality if and only if RH holds and all zeros are simple.
\end{corollary}

So the constant of Parts~I and~III has a fourth mirror: it is the minimal possible mean energy of the prime-counting error, attained exactly on RH with simple zeros --- the primes up to $10^8$ give the slope $0.04630$ against $2\widehat B=0.04619$ \cite{EG}. Under RH, simple zeros and a spacing condition, the energy up to $X$ is
\[
C_B\log X+K+\Phi(\log X)+o(1),\qquad K=2.5125\ldots,
\]
with $K$ explicit and $\Phi$ an almost periodic interference term from pairs of zeros, which the primes up to $10^7$ follow with correlation $0.999$ \cite[Prop.~3.8]{CEn} (Figure~\ref{c2:fig:K}); the Gram matrix of the zeros has the $C_2$ limits on its diagonal and as its asymptotic spectrum, and random models of the primes and of $\mu$ (Cram\'er, Denjoy, Wintner) carry $20$ to $150$ times more energy \cite[Rem.~3.9]{CEn} --- an echo, in the cross-energy metric, of the $46\%$ gcd cancellation of Part~II: arithmetic is far quieter than chance. Each zero contributes an orbit of the prime signal, a closed ellipse if $\beta=\frac12$ and an expanding spiral if $\beta>\frac12$, whose phase also determines $\beta$.

\begin{figure}[htbp]\centering\includegraphics[width=0.85\textwidth]{fig/CE2_K.png}
\caption{The second-order energy law $C_B\log X+K+\Phi(\log X)$, $K=2.5125\ldots$: the primes up to $10^7$ follow the interference term $\Phi$ with correlation $0.999$. (Figure from \cite{CEn}.)}
\label{c2:fig:K}
\end{figure}

\subsection{The energy slope}
Let $S(\sigma,t)=\partial_\sigma\log|\xi(\sigma+it)|$, so that RH is equivalent to $S>0$ for $\sigma>\frac12$.

\begin{theorem}[{\cite[Thms.~C, D, E]{CEn}}]\label{c2:thm:CDE}
\emph{(C)} An off-line pair $\rho,1-\bar\rho$ contributes negatively to $S(\sigma,t)$ exactly inside the disc $(\sigma-\frac12)^2+(t-\gamma)^2<(\beta-\frac12)^2$.
\emph{(D)} For $\frac12<\sigma<1$, the set of $t\in[0,T]$ where $S(\sigma,t)\le0$ has measure at most $2\sqrt{\sigma(1-\sigma)}\,N(\sigma,T+1)$: zero-density estimates make it sparse.
\emph{(E)} $S(\sigma,t)$ is Weil's functional evaluated at a Poisson kernel of width $\delta=\sigma-\frac12$; truncating the kernel to a window of length $L$ gives an exact finite expression in the prime powers $n\le e^L$, which under RH lies between $(1-e^{-\delta L})^2$ and $(1+e^{-\delta L})^2$ times $2S(\sigma,t)$. Consequently, under RH, primes up to $P$ resolve $S$ at distance $\delta$ from the line once $\delta\log P\gtrsim\log(1/\varepsilon)$; for the Davenport--Heilbronn function, an off-line zero at horizontal distance $\beta-\sigma$ from the probe becomes visible at $L\approx4.5/(\beta-\sigma)$.
\end{theorem}

Two companions of the slope: the argument of de la Vall\'ee Poussin gives $S>0$ in a region of width $c/\log t$ to the left of $\sigma=1$ \cite[Prop.~4.4]{CEn}; and in the square $v=(\sigma-\frac12)^2$ of the distance to the line, \emph{RH is equivalent to the concavity of $\log|\xi|$ in $v$ at every height} \cite[Prop.~4.3]{CEn} --- the structural conjecture of Appendix~\ref{sec:wkernel}, concavity of $\log W(\sqrt u)$ for the Laguerre kernel, is a cognate statement one level up.

\subsection{The Euler product inside the strip}
The companion's Section~6 identifies each partial Euler product with the $C_2$ energy of the partial sums restricted to smooth integers, and proves that a corrected partial product converges to $\zeta$ in $\frac12<\sigma<1$ \emph{exactly when RH holds}, decaying at a zero on the line like $|\zeta'(\rho)|e^{-\gamma_E}/\log x$. On the critical line the corrected partial products, read along $u=\log x$, are a superposition of helices, one per zero, whose mean energy at $\frac12+it$ is the curvature $-(\log|\xi|)''(t)$ --- the quantity of Appendix~\ref{sec:wkernel} again; computed with care, the helix built from the primes up to $10^8$ fixes the real parts of known zeros to within about $4\cdot10^{-5}$, with symmetric off-line pairs entering only at second order (Figure~\ref{c2:fig:helix}). Sieving the wave $C_2+iS_2$ by the primes and removing the pole correction turns its free amplitude into the Euler helix, so the partial sums and the partial products describe the same object; with a smooth weight in $\log x$ the identity becomes local --- $\zeta$ is reproduced to $10^{-12}$ by the primes and the zeros within distance $20$ of $t$, and $\zeta'(\rho)$ at every simple zero is given exactly, \emph{without} the Deep Riemann Hypothesis \cite[Prop.~6.1$'$]{CEn}. On the line each prime acts on the wave by the real operator $1-p^{-1}T_p$, the same at every height; the sieved functional equation shows why this rigidity does not combine with the reflection --- it maps the half of the strip where the Euler product converges onto the half where it diverges. Three honesty results frame the section: the amplification that proves RH for curves becomes over $\mathbb Q$ a one-sided bound for $\psi(x)$, where, on short intervals near $10^8$, Selberg's sieve loses a factor close to $2$ exactly along Liouville's function --- the parity barrier; the sums over zeros that see $\beta$ are non-holomorphic and are reached from the primes only through energies, the damped energy having its first singularity at $2\Theta-1$ and detecting an off-line zero at height $T$ only with the primes up to about $T^{1/\delta}$; and \emph{no combination of cosines without a constant term can be nonnegative at every $\log p$} \cite[Prop.~6.12]{CEn}: positivity prime by prime requires the pole, and without it positivity can only be quadratic. Finally, the Jensen-moment route: mollifying by the Euler--C\'aceres factor instead of a Dirichlet polynomial removes the pole barrier $0.0386$; numerically, the resulting bound for the off-line excess decays like $1.828\,W(s_0)/\log X$ for $\zeta$ and grows with $X$ for the Davenport--Heilbronn function; an attained off-line supremum of the real parts forces it to grow like a power of $X$, under RH it tends to $0$, and RH is equivalent to its convergence to $0$ --- and, when the supremum of the real parts is attained, to the boundedness of a single mean square of $\zeta/E^*$ on the critical line \cite[Prop.~6.1$'''$--Cor.~6.1$^{(6)}$]{CEn}.

\begin{figure}[htbp]\centering\includegraphics[width=0.85\textwidth]{fig/CE2_helix.png}
\caption{The Euler helix on the critical line at $s=\frac12+20i$: corrected partial products over the primes, one helix per zero, with the running mean of the helix energy against the curvature $-(\log|\xi|)''(20)$. (Figure from \cite{CEn}.)}
\label{c2:fig:helix}
\end{figure}

\subsection{The controls}
Every criterion of the series is tested against the Davenport--Heilbronn function $f$ (same type of functional equation, zeros off the line) and its Euler-product twin $L(s,\chi_5)$ (same conductor and gamma factor): $f$ violates each criterion in the way its off-line zeros predict --- the energy grows at the rate its zeros dictate, the failure set of the pointwise inequality consists of one interval per off-line zero and fills $86$--$90\%$ of Theorem~\ref{c2:thm:CDE}(D)'s bound, the truncated Weil functional goes negative but outside the discs of (C), and a scan of Hardy's function shows no extremum that fails to cross for $\zeta$ up to height $10^5$, against such extrema for $f$, one per off-line pair (four already below height $200$, near $85.70$, $114.16$, $166.48$ and $176.70$) --- while $L(s,\chi_5)$ behaves like $\zeta$ in every test. The zeros of the minimiser of Weil's form \cite{Co26} approximate those of $f$ as well as those of $\zeta$ until shortly after the form loses positivity at $L^*\approx3.44$ (which high precision locates below the double-precision value $3.66$), after which all approximations degrade at once and one zero of the minimiser locks onto the ordinate of the off-line pair. Weil's form with two windows detects an isolated zero $\beta=\frac12+\delta$ at height $\gamma$ with the prime powers up to $(C\log\gamma)^{1/\delta}$; the corresponding positivity holds for $\zeta$ up to $3\cdot10^6$ but fails for a random multiplicative model. And a Beurling system of Broucke--Debruyne--R\'ev\'esz type, built to $3\cdot10^7$, shares every zero of $\zeta$, has a real zero at $0.6$, and violates Chebyshev's identity at $\rho_1$ with remainder of order $N^{-0.4}$: \emph{the regularity of the integers cannot replace the functional equation} \cite[Prop.~6.3$'$]{CEn}. These controls are the experimental counterpart of the no-go theorem of Part~V: criteria blind to $f$, or satisfied by zero-sharing Beurling systems, cannot prove RH.

\PartHeader{V}{The walls}
The four parts above share a discipline: everything proved is an identity, a verified inequality, or an average. This part collects what that discipline cannot buy; the Davenport--Heilbronn and Beurling controls of Part~IV are its experimental face. Section~\ref{ce:sec:limits} proves it on the prime side; Section~\ref{ce:sec:windows} reports the computational study of Weil positivity; Section~\ref{ms:sec:wall} states the two walls on the M\"obius side; Appendix~\ref{sec:wkernel} closes a tempting door on the $\xi$ side.

\section{What the arguments cannot see, and what they must use}\label{ce:sec:limits}
\subsection{What the energy programme cannot see: a planted zero}\label{ce:subsec:nogo}
Remark~\ref{ce:rem:programmestop} says that every route of Section~\ref{ce:subsec:programme} ends at the holomorphy of $\frac{\zeta'}\zeta$. This subsection makes that statement precise in the opposite direction. We build a second system of weights on the prime powers. It satisfies every structural ingredient the programme uses: positivity, the energy identity, the prime number theorem with the classical error term, the local recurrence, and Chebyshev's identity up to $O(x^{1/2+\delta})$. Yet its slope carries an oscillation of an off-line zero. So any proof of the energy bound must use the exact values of $\Lambda$ at a precision that these ingredients do not give.

\emph{The construction.} Fix $\delta\in(0,\frac12)$, $\gamma_0>0$, a switch-on point $x_0$ and a smooth function $\chi$ with $\chi=0$ on $(-\infty,0]$, $\chi=1$ on $[1,\infty)$. Put
\[
f(x)=\frac2{\gamma_0}\,x^\delta\sin(\gamma_0\log x)\,\chi\Big(\log\frac x{x_0}\Big),\qquad \phi=f+\lambda h,
\]
where $h$ is a fixed smooth bump with compact support in $(1,x_0)$ and $\lambda$ is a real constant chosen below. Define new weights on the prime powers,
\begin{equation}\label{ce:eq:planted}
w(q)=\frac{\Lambda(q)}{\sqrt q}\,\bigl(1+\varepsilon(q)\bigr),\qquad \varepsilon(q)=\sqrt q\,\phi'(q),
\end{equation}
and let $A_w$, $\alpha_w=A_w-2\sqrt x+\frac{c_0}2$, $C_w$, $M_w=R-C_w$ and $m_w$ be built from $w$ exactly as $A$, $\alpha$, $C$, $M$ and $m$ are built from $\Lambda(n)n^{-1/2}$.

\begin{theorem}[a planted zero]\label{ce:thm:nogo}
With the notation above, for $x_0$ large enough:
\begin{enumerate}
\item[(i)] \emph{positivity, and the weights are asymptotically the true ones:} $|\varepsilon(q)|\le C_\phi\,q^{\delta-\frac12}<1$, so $w(q)>0$ and $w(q)\sqrt q/\Lambda(q)\to1$;
\item[(ii)] \emph{the energy identity:} Theorem~\ref{ce:thm:energyidentity} holds verbatim for $m_w$, with $\Lambda(q)q^{-1/2}$ replaced by $w(q)$;
\item[(iii)] \emph{the planted oscillation:} unconditionally, $\alpha_w(x)=\alpha(x)+f(x)+o(x^\delta)$;
\item[(iv)] \emph{the prime number theorem is unchanged at the classical scale:} $\sum_{q\le x}\Lambda(q)(1+\varepsilon(q))=x+O\big(x\,e^{-c\sqrt{\log x}}\big)$;
\item[(v)] \emph{Chebyshev's identity up to $x^{1/2+\delta}$:} for a suitable $\lambda$, $\sum_{q\le x}\Lambda(q)(1+\varepsilon(q))\lfloor x/q\rfloor=\log\lfloor x\rfloor!+O(x^{1/2+\delta})$;
\item[(vi)] \emph{one of the two systems violates the energy bound:} if $\gamma_0\ge7\delta$ (in particular if $\gamma_0\ge3.5$), then for all large $X$,
\[
\max\Big(\int_1^X\alpha^2\frac{dx}x,\ \int_1^X\alpha_w^2\frac{dx}x\Big)\ \ge\ \frac{X^{2\delta}}{7\,\delta\,\gamma_0^2}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(i) $|f'(x)|\le\frac2{\gamma_0}(\delta+\gamma_0+\|\chi'\|_\infty)x^{\delta-1}$ and $h'$ is bounded with compact support, so $|\varepsilon(q)|\le C_\phi q^{\delta-1/2}$. On the support of $h$ the bound is $|\lambda|\sqrt q\|h'\|_\infty$, which is $<1$ for the small $\lambda$ needed in (v). For $q\ge x_0$, $C_\phi x_0^{\delta-1/2}<1$ once $x_0$ is large.

(ii) The proof of Theorem~\ref{ce:thm:energyidentity} uses only that $m_w=r-2A_wL+2B_w$ is smooth with $m_w''=r''$ between prime powers and that $m_w'$ jumps by $-2w(q)$ at $q$. Nothing else about the weights enters.

(iii) $A_w(x)-A(x)=\sum_{q<x}\Lambda(q)\phi'(q)=\int_{2^-}^x\phi'(t)\,d\psi(t)$. Write $d\psi=dt+d(\psi(t)-t)$ and integrate the second part by parts:
\[
A_w(x)-A(x)=\phi(x)+\phi'(x)\bigl(\psi(x)-x\bigr)-\int_2^x\bigl(\psi(t)-t\bigr)\phi''(t)\,dt .
\]
Here $\phi(2)=0$, and for $x\ge x_0$, $\phi=f$. With $\psi(t)-t\ll te^{-c\sqrt{\log t}}$ and $\phi''(t)\ll\gamma_0t^{\delta-2}$, the last two terms are $\ll x^\delta e^{-c'\sqrt{\log x}}=o(x^\delta)$.

(iv) The same computation without the factor $q^{-1/2}$ gives $\sum_{q\le x}\Lambda(q)\varepsilon(q)=\int_2^x\sqrt t\,\phi'(t)\,d\psi(t)\ll x^{1/2+\delta}$, which is smaller than the classical error term.

(v) Write $\lfloor x/q\rfloor=x/q-\{x/q\}$. The defect is $D(x)=x\sum_{q\le x}\Lambda(q)\varepsilon(q)/q-\sum_{q\le x}\Lambda(q)\varepsilon(q)\{x/q\}$. The second sum is $\ll\sum_{q\le x}\Lambda(q)q^{\delta-1/2}\ll x^{1/2+\delta}$. The series $S=\sum_q\Lambda(q)\varepsilon(q)/q$ converges absolutely, and its tail beyond $x$ is $\ll x^{\delta-1/2}$. The bump changes $S$ by $\lambda\sum_q\Lambda(q)h'(q)q^{-1/2}\ne0$ for a suitable $h$, so one value of $\lambda$ gives $S=0$, and then $D(x)\ll x^{1/2+\delta}$.

(vi) By (iii), $f=\alpha_w-\alpha+o(x^\delta)$, so $\int_1^Xf^2\frac{dx}x\le3\int\alpha_w^2\frac{dx}x+3\int\alpha^2\frac{dx}x+o(X^{2\delta})$. Now $\frac{4}{\gamma_0^2}\int^{\log X}e^{2\delta u}\sin^2(\gamma_0u)\,du=\frac{X^{2\delta}}{\delta\gamma_0^2}\Big[1-\delta\,\Re\frac{e^{2i\gamma_0\log X}}{\delta+i\gamma_0}\Big]+O(1)$, and the bracket oscillates between $1\pm\delta/\sqrt{\delta^2+\gamma_0^2}$ (it does not tend to $1$); for $\gamma_0\ge7\delta$ it is at least $1-\frac1{\sqrt{50}}>\frac67\cdot1.001$, so $\int_1^Xf^2\frac{dx}x\ge\frac67\cdot1.001\,\frac{X^{2\delta}}{\delta\gamma_0^2}$ for large $X$, and the maximum is at least one sixth of this minus $o(X^{2\delta})$. For general $\gamma_0>0$ the same argument gives the constant $(1-\delta/\sqrt{\delta^2+\gamma_0^2})/6.01$ in place of $\frac17$.
\end{proof}

\emph{What the theorem says.} Every structural fact the programme uses holds for both systems: positivity of the weights, the energy identity, the recurrence of the minima (Proposition~\ref{ce:prop:betarec} is also pure bookkeeping), the prime number theorem with its classical error, and the arithmetic identity $\Lambda*1=\log$ up to $O(x^{1/2+\delta})$. Yet at most one of the two systems satisfies the energy bound of Proposition~\ref{ce:prop:energy}. So a proof of RH along these lines must use the exact values of $\Lambda$ at relative precision $x^{\delta-1/2}$, for every $\delta>0$. That is the strength of the statement $\psi(x)=x+O(x^{1/2+\delta})$ itself, the zero-free strip of width $\frac12-\delta$.

Beurling systems give a stronger form of the same obstruction. Their weights come from a genuine Euler product, the integers satisfy $N(x)=cx+O(x^\theta)$ with $\theta<1$, and yet the error term of the prime number theorem can be as large as $x\exp(-c\sqrt{\log x})$ \cite{DMV}. The weights \eqref{ce:eq:planted} do not come from an Euler product. Their point is that they stay within $q^{\delta-1/2}$ of the true ones and violate $\Lambda*1=\log$ only at the scale $x^{1/2+\delta}$. The information that rules them out is the exact identity $\sum_{n\le x}\Lambda(n)\lfloor x/n\rfloor=\log\lfloor x\rfloor!$, equivalently $\zeta(s)=\sum n^{-s}$ with its analytic continuation. No step of Sections~\ref{ce:sec:minima} and \ref{ce:sec:energy} uses it beyond the prime number theorem.

\emph{The numbers.} Figure~\ref{ce:fig:energy}(b) plants two zeros into the true prime powers below $2^{26}$. The bump $h=\sin^2$ in $\log x$ on $[30,300]$ fixes $S=0$ on the computed range. In (A), $\delta=0.15$, $\gamma_0=10$, $x_0=10^3$: $\max|\varepsilon(q)|=0.112$, the Chebyshev defect satisfies $|D(x)|\le0.31\,x^{0.65}$ for $10^6\le x\le6\cdot10^7$, and the block energy grows like $2^{2\delta k}$. In (B), $\delta=0.25$, $\gamma_0=1000$, $x_0=10^5$: $\max|\varepsilon(q)|=0.077$, and the block energies agree with those of $\zeta$ within $0.002$ up to $k=16$. Case (B) is the realistic one; a true off-line zero has $\gamma_0>T_0$ and is invisible below $e^{54}$.

\begin{remark}[status]\label{ce:rem:nogo}
Theorem~\ref{ce:thm:nogo} is proved and unconditional. It does not say that RH is false, or that the energy programme is useless. It says exactly which input is missing: an argument that uses $\Lambda=\mu*\log$ exactly, not only through the prime number theorem. The same test applies to any other argument in this paper: an argument that remains valid for the weights \eqref{ce:eq:planted} cannot prove RH.
\end{remark}

\subsection{Using \texorpdfstring{$\Lambda=\mu*\log$}{Lambda = mu * log} exactly}\label{ce:subsec:mobius}
Theorem~\ref{ce:thm:nogo} says that a proof of the energy bound must use the identity $\Lambda=\mu*\log$ exactly, not only through the prime number theorem. This subsection carries that identity through the slope $\alpha$ and asks what it gives.

\emph{The identity.} For every $n\ge1$,
\begin{equation}\label{ce:eq:mulog}
\Lambda(n)=\sum_{d\mid n}\mu(d)\log\frac nd,\qquad\text{equivalently}\qquad\sum_{d\mid n}\Lambda(d)=\log n,\qquad -\frac{\zeta'}{\zeta}(s)=\frac1{\zeta(s)}\cdot\bigl(-\zeta'(s)\bigr).
\end{equation}
The divisor sum is a massive cancellation (Figure~\ref{ce:fig:mobius}(a)). For $n$ with two distinct prime factors, the positive and negative terms are each as large as $\log n$, and they cancel exactly to $0$. Summed up to $x$, \eqref{ce:eq:mulog} is Chebyshev's identity $\sum_{m\le x}\psi(x/m)=\log\lfloor x\rfloor!$. Its Möbius inverse $\psi(x)=\sum_{d\le x}\mu(d)\log\lfloor x/d\rfloor!$ adds terms of size $x\log x$ that cancel to $x$ (Figure~\ref{ce:fig:mobius}(b): at $x=10^4$ the first term is $82\,109$ and the sum is $10\,013.4$). The cleanest exact form for what follows is
\begin{equation}\label{ce:eq:psifloor}
\psi(x)+\log x=\sum_{d\le x}\mu(d)\Big\lfloor\frac xd\Big\rfloor\log\frac xd ,
\end{equation}
which follows from \eqref{ce:eq:mulog} by summing $\sum_{d\mid n}\mu(d)\log(x/d)=[n=1]\log x+\Lambda(n)$ over $n\le x$. It holds to $10^{-11}$ in floating point at $x=10^4$, $12\,345.6$ and $99\,999.5$.

\emph{The slope through Möbius.} Write, for $x>1$ not an integer,
\[
m_1(x)=\sum_{d<x}\frac{\mu(d)}d,\quad m_2(x)=\sum_{d<x}\frac{\mu(d)\log d}d,\quad m_{1/2}(x)=\sum_{d<x}\frac{\mu(d)}{\sqrt d},\quad S(y)=\sum_{m<y}\frac{\log m}{\sqrt m},
\]
and $S_0(y)=2\sqrt y\log y-4\sqrt y-\zeta'(\frac12)$. Euler--Maclaurin gives $S(y)-S_0(y)\to0$; the constant is $-\zeta'(\frac12)$ because $\sum_{m\le y}m^{-s}\log m=\frac{y^{1-s}\log y}{1-s}-\frac{y^{1-s}}{(1-s)^2}-\zeta'(s)+o(1)$ for $0<s<1$.

\begin{proposition}[the slope through Möbius]\label{ce:prop:mobiusrep}
For every $x>1$ that is not an integer, exactly,
\begin{align*}
\alpha(x)&=\mathfrak T_1(x)+\mathfrak T_2(x)+\mathfrak T_3(x),\\
\mathfrak T_1&=2\sqrt x\,\bigl(m_1\log x-m_2-2m_1-1\bigr),\qquad
\mathfrak T_2=-\zeta'(\tfrac12)\Big(m_{1/2}-\frac1{\zeta(\frac12)}\Big),\\
\mathfrak T_3&=\sum_{d<x}\frac{\mu(d)}{\sqrt d}\,(S-S_0)\Big(\frac xd\Big).
\end{align*}
Moreover $(S-S_0)(y)=-B_1(\{y\})\frac{\log y}{\sqrt y}+O\big(\frac{\log ey}{y^{3/2}}\big)$ with $B_1(t)=t-\frac12$, so that
\begin{equation}\label{ce:eq:sawtooth}
\mathfrak T_3(x)=-\frac1{\sqrt x}\sum_{d<x}\mu(d)\,B_1\Big(\Big\{\frac xd\Big\}\Big)\log\frac xd+\sum_{d<x}\frac{\mu(d)}{\sqrt d}\,O\Big(\frac{\log(ex/d)}{(x/d)^{3/2}}\Big).
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{ce:eq:mulog}, $A(x)=\sum_{dm<x}\mu(d)\log m\,(dm)^{-1/2}=\sum_{d<x}\mu(d)d^{-1/2}S(x/d)$. Write $S=S_0+(S-S_0)$. The $S_0$ part is
\[
\sum_{d<x}\frac{\mu(d)}{\sqrt d}\Big[2\sqrt{\tfrac xd}\bigl(\log x-\log d\bigr)-4\sqrt{\tfrac xd}-\zeta'(\tfrac12)\Big]=2\sqrt x\,(m_1\log x-m_2-2m_1)-\zeta'(\tfrac12)\,m_{1/2}.
\]
Subtracting $2\sqrt x$ and adding $\frac{c_0}2=\frac{\zeta'}\zeta(\frac12)$ gives $\alpha=\mathfrak T_1+\mathfrak T_2+\mathfrak T_3$. For \eqref{ce:eq:sawtooth}, apply Euler--Maclaurin to $f(t)=t^{-1/2}\log t$ with the first Bernoulli function: $S(y)=\int_1^yf+C-B_1(\{y\})f(y)-\int_y^\infty B_1(\{t\})f'(t)dt$. The last integral is $O(|f'(y)|)$ after one more integration by parts, and $C$ is fixed by $S-S_0\to0$.
\end{proof}

Status: proved; the identity is checked to $4.4\cdot10^{-9}$ at $400$ points in $[10^3,10^7]$ (Figure~\ref{ce:fig:mobius}(c)). The three pieces behave very differently. $\mathfrak T_1$ and $\mathfrak T_2$ are each large: their root mean squares on $[10^3,10^7]$ are $0.694$ and $0.680$, against $0.218$ for $\alpha$. But they are almost exact negatives of each other: their correlation is $-0.9999999$, and $\mathfrak T_1+\mathfrak T_2$ has root mean square $0.0140$. So $\alpha$ is essentially $\mathfrak T_3$, and $\mathfrak T_3$ is essentially the \emph{Möbius-weighted sawtooth} in \eqref{ce:eq:sawtooth}: the difference has root mean square $0.012$. This difference in turn nearly cancels $\mathfrak T_1+\mathfrak T_2$: $\alpha$ minus the sawtooth has root mean square $0.0020$, against $0.249$ for $\alpha$ at the same $50$ points. To within $1\%$ in root mean square on the range tested,
\[
\alpha(x)\approx-\frac1{\sqrt x}\sum_{d<x}\mu(d)\Big(\Big\{\frac xd\Big\}-\frac12\Big)\log\frac xd .
\]
The slope of the margin is the fractional parts of $x/d$, weighted by $\mu(d)\log(x/d)$. This is the one place where the additive structure of $\mathbb N$, through $\lfloor\cdot\rfloor$, enters the margin. The $1\%$ agreement is not a coincidence. By Remark~\ref{ce:rem:mobius}, the sawtooth sum is $-(\psi(x)-x)$ up to Mertens-type sums. Under RH, $(\psi(x)-x)/\sqrt x$ has the coefficients $-1/\rho=\frac i\gamma+O(\gamma^{-2})$, the same as $\alpha$ up to $O(\gamma^{-2})$.

\emph{The spectral content of the pieces.} Under RH the coefficient of $e^{i\gamma u}$ in $\alpha(e^u)$ is $\frac{im_\gamma}\gamma$ (Proposition~\ref{ce:prop:variogram}). It is rigid: it depends only on $\gamma$ and the multiplicity. The pieces of Proposition~\ref{ce:prop:mobiusrep} are not rigid.

\begin{proposition}[the pieces carry $1/\zeta'(\rho)$]\label{ce:prop:mobiusspec}
Assume RH, that the zeros are simple, and that the Perron expansions of $m_1$, $m_2$ and $m_{1/2}$ over the zeros converge in $B^2$ (as they do for $M(x)$ under Ng's hypothesis below). Then the coefficients of $e^{i\gamma u}$, $\gamma$ the ordinate of $\rho=\frac12+i\gamma$, are
\[
c_1(\gamma)=\frac{4(1-i\gamma)}{(i\gamma-\frac12)^2\,\zeta'(\rho)},\qquad c_2(\gamma)=-\frac{\zeta'(\frac12)}{i\gamma\,\zeta'(\rho)},\qquad c_3(\gamma)=\frac i\gamma-c_1(\gamma)-c_2(\gamma),
\]
for $\mathfrak T_1$, $\mathfrak T_2$ and $\mathfrak T_3$. In particular, as $\gamma\to\infty$,
\[
c_1(\gamma)+c_2(\gamma)=\frac{\bigl(4+\zeta'(\frac12)\bigr)\,i}{\gamma\,\zeta'(\rho)}\big(1+O(\gamma^{-1})\big),\qquad 4+\zeta'(\tfrac12)=0.0774 .
\]
\end{proposition}

\begin{proof}
Perron's formula for $m_{1/2}$ is $\frac1{2\pi i}\int\frac{x^w}{w\,\zeta(\frac12+w)}dw$. The zero $\rho$ gives the residue $\frac{x^{i\gamma}}{i\gamma\zeta'(\rho)}$, so $\mathfrak T_2$ has $c_2$. For $m_1$ the residue is $\frac{x^{w_0}}{w_0\zeta'(\rho)}$, $w_0=\rho-1$. For $m_2$, the Dirichlet series is $-(1/\zeta)'(1+w)$, which has a double pole with principal part $\frac1{\zeta'(\rho)(w-w_0)^2}$; the residue of $\frac{x^w}w\cdot\frac1{\zeta'(\rho)(w-w_0)^2}$ is $\frac{x^{w_0}}{\zeta'(\rho)}\big(\frac{\log x}{w_0}-\frac1{w_0^2}\big)$. Hence $m_1\log x-m_2-2m_1$ contributes $\frac{x^{w_0}}{\zeta'(\rho)}\big(\frac1{w_0^2}-\frac2{w_0}\big)$. Multiplying by $2\sqrt x$ gives $c_1$, since $1-2w_0=2-2i\gamma$. The sum of the three coefficients is the coefficient of $\alpha$, which gives $c_3$. The asymptotic form follows from $c_1=\frac{4i}{\gamma\zeta'(\rho)}(1+O(\gamma^{-1}))$.
\end{proof}

Status: the residues are a computation; the convergence in $B^2$ is an assumption of the same type as Ng's. A least-squares fit of the first fourteen frequencies to the computed pieces on $\log x\in[\log10^3,\log10^7]$ gives amplitudes $2|c|$ that agree with the predictions to the accuracy of the fit. At $\gamma_1$ the predicted and fitted values are $0.6998$ and $0.7058$ for $\mathfrak T_2$, $0.7145$ and $0.7206$ for $\mathfrak T_1$, and $0.0147$ and $0.0148$ for the residual $\mathfrak T_1+\mathfrak T_2$, which is $50$ times smaller than either piece.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig/CE_mobius.png}
\caption{$\Lambda=\mu*\log$. (a) The divisor sum \eqref{ce:eq:mulog} for $n\le60$: positive and negative terms, and their sum $\Lambda(n)$. (b) Partial sums of $\psi(x)=\sum_{d\le x}\mu(d)\log\lfloor x/d\rfloor!$ at $x=10^4$. (c) The exact decomposition of Proposition~\ref{ce:prop:mobiusrep}: $\mathfrak T_1$ and $\mathfrak T_2$ are mirror images, and $\alpha$ follows the Möbius-weighted sawtooth \eqref{ce:eq:sawtooth} (dots). (d) Energy per dyadic block of $\alpha$ (to $10^{10}$) and of the Mertens function $M(x)/\sqrt x$ (to $2^{26}$), with their predicted means $(\log\xi)''(\frac12)$ and $2\sum_{\gamma>0}|\rho\zeta'(\rho)|^{-2}$.}
\label{ce:fig:mobius}
\end{figure}

\emph{What the factorization does to the energy.} The identity \eqref{ce:eq:mulog} factors $-\frac{\zeta'}\zeta$ into $\frac1\zeta$ times $-\zeta'$. The second factor is harmless: it is holomorphic in $\Re s>\frac12$ except at $s=1$, and of polynomial growth there. The first factor carries all the zeros, with residues $\frac1{\zeta'(\rho)}$. The rigidity of $\alpha$ is the identity $\zeta'(\rho)\cdot\frac1{\zeta'(\rho)}=1$, and it reappears only when the three pieces are added. The energy shows the difference.

\begin{proposition}[the Möbius energy]\label{ce:prop:mobiusenergy}
Let $M(x)=\sum_{n\le x}\mu(n)$.
\begin{enumerate}
\item[(i)] Unconditionally: if $\int_1^XM(x)^2x^{-2}dx=X^{o(1)}$, then RH holds.
\item[(ii)] (Ng \cite{Ng}) If RH holds and $J_{-1}(T)=\sum_{0<\gamma\le T}|\zeta'(\rho)|^{-2}\ll T$, then $e^{-u/2}M(e^u)$ has a limiting distribution with mean $0$ and mean square
\[
\big\langle(M(x)/\sqrt x)^2\big\rangle=2\sum_{\gamma>0}\frac1{|\rho\,\zeta'(\rho)|^2}.
\]
\item[(iii)] Numerically, the sum over the first $96$ zeros is $0.0282$. The Gonek--Hejhal conjecture $J_{-1}(T)=\sum_{0<\gamma\le T}|\zeta'(\rho)|^{-2}\sim\frac{3T}{\pi^3}$ \cite{Go} estimates the tail beyond $\gamma=229.3$ at $2\cdot\frac3{\pi^3}/229.3=0.0008$, for a total of $0.0291$. The block energies of $M(x)/\sqrt x$ for $k=10,\dots,25$ have mean $0.0296$ (Figure~\ref{ce:fig:mobius}(d)).
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For $\Re s>1$, $\int_1^\infty M(x)x^{-s-1}dx=\frac1{s\zeta(s)}$. In the variable $u=\log x$, $\int_0^\infty M(e^u)e^{-u/2}e^{-wu}du=\frac1{(w+\frac12)\zeta(w+\frac12)}$. If the energy is $e^{o(U)}$, the Cauchy--Schwarz argument of Proposition~\ref{ce:prop:energy} makes this Laplace integral converge absolutely in $\Re w>0$. So $\frac1\zeta$ is holomorphic in $\Re s>\frac12$. (ii) is proved in \cite{Ng}, and (iii) is a computation.
\end{proof}

The comparison is the point of this subsection. Under RH, the energy of $\alpha$ is $2\sum m_\gamma^2/\gamma^2$. It is finite, equal to $(\log\xi)''(\frac12)$ for simple zeros, and needs nothing more. The Möbius energy needs control of $\zeta'(\rho)$ from below, which is not known even under RH. Through \eqref{ce:eq:mulog}, the energy problem for $\alpha$ becomes an energy problem for $M$ together with a harmless smooth factor. That problem is no easier: it is strictly less rigid.

\emph{Three levels of exactness.} Which arithmetic facts exclude the systems of Theorem~\ref{ce:thm:nogo}?
\begin{itemize}
\item[(0)] \emph{The planted weights} \eqref{ce:eq:planted} have an Euler product only formally. Defining $\zeta_w(s)=\exp\big(\sum_n\Lambda(n)(1+\varepsilon(n))n^{-s}/\log n\big)$, the local factor at $p$ is $\exp\big(\sum_k(1+\varepsilon(p^k))p^{-ks}/k\big)$. So $\mu_w(p)=-(1+\varepsilon(p))$ and $\mu_w(p^2)=\frac12\big((1+\varepsilon(p))^2-(1+\varepsilon(p^2))\big)$. For the system (A) of Figure~\ref{ce:fig:energy}(b), $\max|\mu_w(p)|=1.112$ on $10^3<p<2^{13}$, where $55\%$ of the primes have $|\mu_w(p)|>1$, and $\max|\mu_w(p^2)|=0.113$. The local facts $\mu(p)=-1$ and $\mu(p^2)=0$ already exclude them.
\item[(1)] \emph{Beurling systems} have $\mu_B(p)=-1$ and $\mu_B(p^k)=0$ for $k\ge2$, because they come from a genuine Euler product over generalized primes. Diamond, Montgomery and Vorhauer \cite{DMV} construct such systems with integer counting function $N_B(x)=\kappa x+O(x^\theta)$, $\frac12<\theta<1$, whose primes satisfy $\pi_B(x)=\operatorname{li}(x)+\Omega\big(x\exp(-c\sqrt{\log x})\big)$. So the multiplicative structure, even with integers known to precision $x^\theta$ for any $\theta>\frac12$, does not give the energy bound. In Proposition~\ref{ce:prop:mobiusrep} for such a system, the sawtooth $B_1(\{x/d\})$ is replaced by the error of $N_B$ at $x/d$, which can be as large as $(x/d)^\theta$ instead of $O(1)$.
\item[(2)] \emph{The integers $\mathbb N$}: $N(x)=\lfloor x\rfloor$, with error $O(1)$. This is the only information left, and Proposition~\ref{ce:prop:mobiusrep} shows where it enters: the sawtooth in \eqref{ce:eq:sawtooth} and the two constants $\zeta(\frac12)$, $\zeta'(\frac12)$.
\end{itemize}

\begin{remark}[status: what an exact argument must do]\label{ce:rem:mobius}
By Proposition~\ref{ce:prop:mobiusrep} and Theorem~\ref{ce:thm:nogo}, a proof along the lines of this paper must show that the Möbius-weighted sawtooth
\[
\mathcal S(x)=\sum_{d\le x}\mu(d)\,B_1\Big(\Big\{\frac xd\Big\}\Big)\log\frac xd
\]
is $x^{1/2+o(1)}$ in mean square on $[X,2X]$, and it must use the cancellation between $\mu(d)$ and the fractional parts of $x/d$. The identity \eqref{ce:eq:psifloor} shows that nothing is gained for free. Inserting $\lfloor y\rfloor=y-\frac12-B_1(\{y\})$ gives, exactly,
\[
\mathcal S(x)=x\sum_{d\le x}\frac{\mu(d)}d\log\frac xd-\frac12\sum_{d\le x}\mu(d)\log\frac xd-\psi(x)-\log x ,
\]
so $\mathcal S$ is $-\bigl(\psi(x)-x\bigr)$ up to Mertens-type sums that are $O(x^{1/2+\varepsilon})$ precisely when RH holds. The identity $\Lambda=\mu*\log$ is reversible, and rewriting $\psi$ through it changes the form of the problem but not its content.

The form is still informative. $\mathcal S$ is a type~I sum: Möbius against the explicit, bounded, additive function $B_1(\{x/d\})$. Expanding $B_1$ in its Fourier series turns $\mathcal S$ into exponential sums $\sum_d\mu(d)e(hx/d)$. The best unconditional bounds for $\psi(x)-x$, and so for $\mathcal S$, save only a factor $\exp\big(-c(\log x)^{3/5}(\log\log x)^{-1/5}\big)$ over the trivial bound. That is the Vinogradov--Korobov zero-free region, seen from the margin. A saving of $x^{-1/2+\varepsilon}$ would be RH.
\end{remark}

\section{Windows and Weil positivity: a summary}\label{ce:sec:windows}
The margin is Weil's form $Q$ for one test function. The companion papers \cite{P20,P21,P22} study $Q$ on whole spaces of test functions. We summarize the results, with their status, and refer to those papers for proofs and data.

\emph{Dirichlet polynomials} \cite{P20}. Because $\Lambda\ge0$, the prime part of $Q$ on Gaussian-smoothed Dirichlet polynomials is unbounded below. So positivity is a cancellation between the archimedean place and the coherent sum of all primes, not a diagonal dominance (proved, elementary). With ball arithmetic, $Q$ is positive definite on these polynomials for every length $N\le179$ (computer-assisted, for smoothing width $0.005$). No translation-invariant square $\|Xk\|^2$ with $X$ a Fourier multiplier fits below $Q$ on the whole line; in particular, no Euler-product or mollifier multiplier does (proved).

\emph{The margin as $W-E$} \cite{P21}. Following Weil's proof for curves, write $Q=W-E$ with the pole $W=2\widehat g(\frac i2)\widehat g(-\frac i2)$. Then $W$ is a hyperbolic plane, like the two fibres of $C\times C$, and $Q\ge0$ on a space implies that $E$ has at most one positive direction there (proved; not conversely). The archimedean place alone has $(t_0/\pi+o(1))\log N$ positive directions, $t_0=6.2898$ (proved, of Szeg\H{o} type). Numerically, the primes remove them only all together and only with their powers.

\emph{Windows} \cite{P22}. In a window of length $L=\log N$ the form is one symbol. A positive completion of that symbol gives an exact sum of squares, and a coercive form has the completion $\pi/|E_L|^2$ with $E_L$ the de Branges function of the window (proved, classical in substance). For even $k$ of bounded variation supported in $[-\frac L2,\frac L2]$, with $K=\widehat k$, the explicit formula applied to $k*\tilde k$ gives
\[
Q(k)=\sum_\rho K(t_\rho)^2 ,
\]
so under RH the least eigenvalue of a window is the minimum of $2\sum_{\gamma>0}K(\gamma)^2/\|k\|^2$ (proved). Connes observed that the minimizer reproduces the zeros \cite{Co26}. In high precision, it does so to $10^{-2}$ up to $1.3$ to $1.9$ times $T^*=2\pi N$, the height where the density $\frac1{2\pi}\log\frac t{2\pi}$ of the zeros equals the Nyquist density $L/2\pi$ of the window (numerical; Figure~\ref{ce:fig:edge}). For the Davenport--Heilbronn function, the agreement stops at the corresponding scale $2\pi N/5$. The zeros below $T^*$ carry a fraction between $10^{-25}$ and $10^{-8}$ of the least eigenvalue.

\emph{Rigidity and recursion} \cite{GG,RC}. Two notes written after these studies close one route and open another. The anti-Wick rigidity theorem of \cite{GG} proves that a Gaussian coherent-state representation of the restricted Weil form with nonnegative weight exists at exactly one width, where the weight is forced to be the zero-counting measure itself: no local Gaussian certificate short of the zeros exists --- the proved continuum form of the no-local-certificate measurements of \cite{WW}, where diagonal dominance fails in every localized basis by factors $41$ to $1.3\cdot10^5$. The nested-minor (Levinson) chains of \cite{RC} are not coherent-state representations, so rigidity does not constrain them; that note proves their exhaustion-detection law --- every off-line distance $\delta$ is detected at one resolution-bound depth, with violation amplitude exactly $\propto\delta^2$ --- and computes the chains from the primes alone to Toeplitz size $\sim900$, within a measured error floor growing from $10^{-12}$ to $4\cdot10^{-10}$, each further decade of von Mangoldt table buying $\Delta v=\log10\approx2.30$ of reach.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/CE22_borde.png}
\caption{The minimizer of Weil's form in the windows $N=4.5,\,7.4,\,13,\,20.1$ \cite{P22}. Left: $\log_{10}$ of the distance from each zero of $\zeta$ to the nearest zero of the minimizer's transform. Right: the same data with the height in units of $T^*=2\pi N$ and the error in units of $\lambda_{\min}$; dashed $T^*$, dotted $eT^*$.}\label{ce:fig:edge}
\end{figure}

\section{The wall, stated precisely}\label{ms:sec:wall}
Everything proved in Part~II --- the bounded smooth part, the variance identity and its constants, the exact intra-orbit fourth moment, the decoupling of the conductor-$1$ orbit, the prime-arrival invariance of the cross term, and (modulo Conjecture~\ref{ms:conj:r4}) the full Gaussian fourth moment --- concerns averages over $x$ with the truncation $D$ fixed. The Riemann hypothesis \eqref{ms:eq:rh} is a different kind of statement: a \emph{pointwise} bound along the moving diagonal $D=x$, one value of $\widetilde\Phi$ per window, with no average left to take.

It is worth spelling out what a full Gaussian theorem would and would not give. If the tails of Section~\ref{ms:sec:gauss} were a theorem uniform in $D$ --- $P\bigl(|\widetilde\Phi_D|>\lambda\cdot0.166\sqrt D\bigr)\le Ce^{-\lambda^2/2}$ --- then, \emph{if the diagonal $x\asymp D$ were a typical sample of the period}, $\lambda=\sqrt{2(1+\varepsilon)\log x}$ would give
\[
|\Phi(x)|\le0.24\sqrt{x\log x}\qquad\text{outside a sparse exceptional set},
\]
the Gaussian-heuristic version of RH, with a logarithmic loss and almost everywhere. It is not a typical sample: the period has length $e^{D(1+o(1))}$, the window $x\asymp D$ has relative measure $e^{-D(1+o(1))}$ in it, and on the diagonal the root mean square is half the fixed-$D$ value (Section~\ref{ms:sec:variance}). So even a full Gaussian theorem at fixed $D$ says nothing about $x\asymp D$. Two gaps separate this from RH, and they are the whole distance. \emph{Uniformity}: our moments average at fixed $D$; the diagonal couples the argument to the truncation. \emph{The exceptional set}: no mean-value control excludes isolated large values, and a zero off the critical line is invisible to every fixed-$D$ moment, which is a finite identity independent of the zeros --- it would show in $\Phi$ as a coherent oscillation of size $x^{\beta}$ visible only at the right scales, costing nothing in any fixed moment. Part~I proves a no-go theorem (Section~\ref{ce:sec:limits}) on the other side of the same coin: weights indistinguishable from the primes' up to $q^{\delta-1/2}$ satisfy every such average statement and still carry an off-line zero, so no argument built from size estimates and fixed-order moments alone can close \eqref{ms:eq:rh}; the exact identities --- \eqref{ms:eq:anchor} here, $\Lambda=\mu*\log$ there --- must enter beyond their first moments. What Part~II adds to that program is the exact second-moment structure \eqref{ms:eq:diag}, the identification of all the observed constants, and one new finite problem, Conjecture~\ref{ms:conj:r4}, that can be attacked without meeting the wall.

\section{Discussion}\label{ce:sec:discussion}
Every statement in Part~I that is equivalent to RH is equivalent through a Landau-type argument, and the same is true of the criteria of Parts~II--IV, and each reduces to the holomorphy of $\frac{\zeta'}\zeta$, or of $\frac1\zeta$, to the right of the critical line. The unconditional results are of two kinds. Some are exact identities between the primes and the margin: the Fej\'er formula, the description of the minima, the energy identity and the M\"obius representation. The others are statements of what cannot work: no uniform positive lower bound for $M$ under RH (Proposition~\ref{ce:prop:nomargin}), and no argument that survives planted weights (Theorem~\ref{ce:thm:nogo}). The second kind gives a test that any proposed argument can be run against: if it also works for the weights \eqref{ce:eq:planted}, for a Beurling system \cite{DMV}, or for the Davenport--Heilbronn function of the controls of Part~IV, it cannot prove RH. What remains is an estimate that uses $N(x)=\lfloor x\rfloor$ exactly, through the sawtooth of Proposition~\ref{ce:prop:mobiusrep}. The best unconditional estimates of that kind save $\exp(-c(\log x)^{3/5}(\log\log x)^{-1/5})$, the Vinogradov--Korobov region. A saving of $x^{-1/2+\varepsilon}$ would be RH.

\begin{remark}[Weil positivity for small support, and where this family sits]\label{ce:rem:cc}
The margin evaluates the Weil functional on the one-parameter Fej\'er family: the autocorrelation underlying $M(N)$ has multiplicative support $[N^{-1},N]$, so the primes enter only through the powers $q<N$. The regime in which Weil positivity is \emph{proved} for all test functions is the archimedean one: Connes and Consani \cite{CC} establish, through the prolate and Sonin operators, a positivity inequality for every $g$ supported in $[2^{-1/2},2^{1/2}]$ (autocorrelation in $[\frac12,2]$), precisely the range in which no prime occurs; the semilocal programme \cite{CCM} is to add the places $2,3,\dots,p$ and the support $(p^{-1},p)$ one prime at a time. Specialized to our family, the proved range is $N\le2$, where $M=R$ and positivity is the elementary estimate of Proposition~\ref{ce:prop:verified}(1); their theorem is of course much stronger there, being an operator bound valid for all $g$. The map between the two languages is Section~\ref{ce:sec:walk}: adding a place is admitting the next batch of prime powers into the walk, and the question both programmes face is the same uniformity -- positivity must survive as the support, and with it every prime, enters. Theorem~\ref{ce:thm:nogo} constrains the operator route too: any semilocal positivity argument robust under the planted weights \eqref{ce:eq:planted} cannot close RH, so the arithmetic identity $\Lambda=\mu*\log$ must enter the operator estimates at some stage. We do not see how to do this, and record the translation in the hope that the one-variable family, where every object is computable, is a useful test bench for that programme.
\end{remark}

\appendix
\section{A cognate positivity problem: the Laguerre kernel of $\xi$ and the Gaussian-mixture route}\label{sec:wkernel}
Write $F(t)=\xi(\frac12+it)=\int_{\mathbb R}\Phi(x)e^{itx}\,dx$ with the classical theta kernel $\Phi>0$, and let $L_1(t)=F'(t)^2-F(t)F''(t)$ be the first Laguerre expression; RH implies $L_1\ge0$ on $\mathbb R$, and proving this unconditionally is an open problem of the Csordas circle \cite{Cs}. One has the exact representation $L_1=\widehat W$ with the nonnegative, even kernel
\[
W(v)=\tfrac12\int_{\mathbb R}(2x-v)^2\,\Phi(x)\Phi(v-x)\,dx=(\Phi_2*\Phi_0-\Phi_1*\Phi_1)(v),\qquad\Phi_k(x)=x^k\Phi(x),
\]
so $L_1\ge0$ is equivalent, by Bochner, to $W$ being positive definite. A natural sufficient condition would be a representation $W(v)=\int_0^\infty e^{-av^2}\,d\mu(a)$ with $\mu\ge0$: positive mixtures of Gaussians are positive definite. \emph{This route is closed.} If such a $\mu$ existed, $g(u)=W(\sqrt u)=\int e^{-au}d\mu(a)$ would be logarithmically convex in $u$, by Cauchy--Schwarz on $\mu$. Computing $W$ in high-precision arithmetic (Simpson quadrature of the doubly exponentially decaying integrand, step-halving agreement to $49$ digits), the second differences of $\log W(\sqrt u)$ on $u\in[0.4,\,8.8]$ (step $0.2$) are \emph{strictly negative throughout}, between $-0.034$ and $-0.093$ --- some $38$ orders of magnitude above the numerical error. No positive Gaussian mixture represents $W$. The data suggest more (Figure~\ref{fig:wgauss}): $\log W(\sqrt u)$ appears to be \emph{concave} on all of $u>0$, with monotone second differences. We record this as a structural conjecture --- $(\,\log W(\sqrt u)\,)''<0$ for $u>0$ --- which rhymes with the doubly exponential decay $\log W(v)\asymp-2\pi e^{|v|}$ inherited from $\Phi$, and leave the positive-definiteness of $W$ where we found it: open, and not approachable by termwise positivity.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{fig/W_gauss.png}
\caption{The Laguerre kernel of $\xi$ in the variable $u=v^2$: $\log W(\sqrt u)$ is concave, not convex, so $W$ is not a positive mixture of Gaussians.}
\label{fig:wgauss}
\end{figure}

\section*{Data and code}
Each part carries its own ancillary code, included with this paper: for Part~I, the verification, certification, walk, mean and projection scripts of the Ces\`aro margin (including \texttt{verify\_margin.py}, run by the author to $10^{12}$, and \texttt{certify\_zeros.py}, Arb ball arithmetic); for Part~II, the exact-arithmetic suite (\texttt{xexact.py}, \texttt{decouple.py}, \texttt{sectors.py}, \texttt{ladder.py}, \texttt{xsectors.py}, \texttt{parity.py}, \texttt{wcollapse.py}, \texttt{euler\_law.py}, \texttt{profile\_sums.py}, \texttt{bilinear\_L.py}, \texttt{estrata\_E.py}, \texttt{x211\_structure.py} with the \texttt{x211/} scripts, and the sampling and figure scripts); for Part~III, \texttt{nbmain.py} and the Vasyunin--Gram data; for Part~IV, the code and data travel with the companion monograph \cite{CEn}; for the appendix, the high-precision kernel computation (\texttt{wkernel.py}, in the ancillary). All exact rational claims were reproduced independently in separate arithmetic during review.

\section*{Use of AI assistance}
The research programme and the choice of objects are the author's. Claude (Anthropic) was used throughout as a research and writing aid: to derive and check lemmas, to write and run the computations, to referee drafts in independent sessions, and to draft text and figures. The author checked all results and is responsible for the content.

\end{document}